\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype,enumitem,booktabs}
\usepackage[a4paper,textwidth=158mm,textheight=246mm,centering,headsep=13pt]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue,linktoc=all,bookmarksnumbered=true]{hyperref}
\newcommand{\ghfile}[2]{\href{https://github.com/sebastienpalcoux/quantum-permutation-algebras/blob/34dbcb90613c857a683d129956b36c33a8a88eab/#1}{#2}}
\hypersetup{pdftitle={Permutation algebras in fusion categories and weak group-theoreticity},pdfauthor={Sébastien Palcoux},pdfsubject={Permutation algebras and orbit indices}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\newcommand{\CC}{\mathbb C}
\newcommand{\one}{\mathbf1}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathcal E}
\newcommand{\M}{\mathcal M}
\newcommand{\N}{\mathcal N}
\newcommand{\V}{\mathcal V}
\providecommand{\Vec}{}\renewcommand{\Vec}{\mathrm{Vec}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Inv}{\operatorname{Inv}}
\newcommand{\Fun}{\operatorname{Fun}}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\Bimod}{\operatorname{Bimod}}
\newcommand{\FPdim}{\operatorname{FPdim}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\ad}{\mathrm{ad}}

\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\setlist[enumerate,1]{label=\textup{(\arabic*)}}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{1.4ex plus .5ex minus .2ex}{-1em}{\normalfont\bfseries}}
\makeatother
\title[Permutation algebras in fusion categories]{Permutation algebras in fusion categories\\ and weak group-theoreticity}
\author{S\'ebastien Palcoux}
\date{}
\begin{document}

\begin{abstract}
Let $F:\C\to\Vec$ be a fiber functor on a complex fusion category. Suppose that an algebra object $A$ tensor-generates $\C$ and that $F(A)$ is the function algebra of a finite set. Must $\C$ be weakly group-theoretical? A connected summand of $A$ of dimension $m$ yields a module category with $m$ points for the category dual to $F$. The internal end of each point has dimension $q=\FPdim(\C)/m$, and its dimension after restriction to any fusion subcategory divides $q$. We prove weak group-theoreticity when a tensor-generating summand has $q\le7$. For $q\in\{1,2,3,5,7\}$ an arbitrary summand gives group-theoreticity, and at $q=4$ it gives weak group-theoreticity. At arbitrary index the point stabilizers of any jointly tensor-generating family of summands generate a subcategory containing the adjoint subcategory of the dual. We also give a reduction in dimension for doubly transitive permutation algebras. The unrestricted question remains open. For a finite intermediate $S_n\subsetneq K\subsetneq S_n^+$ with $n\ge5$, we exclude braidings on $\Rep(K)$, show that if it is a simple fusion category then it cannot be weakly group-theoretical, and derive divisibility conditions on $|K|$ in the weakly group-theoretical case. At $n=7$ we prove agreement with the noncrossing partition invariants through degree eight and obtain $|K|\ge3{,}361{,}680$ without a weak group-theoreticity assumption.
\end{abstract}
\maketitle
\begin{center}
\begin{minipage}{0.88\textwidth}
\small
GPT-6.2 Astra assisted with the research. Complete human verification is pending, and the results should be treated with caution.
\end{minipage}
\end{center}
\tableofcontents

\section*{Introduction}
Let $\C$ be a fusion category over $\CC$, let $F:\C\to\Vec$ be a fiber functor, and let $A$ be a unital algebra object. We call $A$ a \emph{permutation algebra} for $F$ if $F(A)\simeq \CC^S$ as an algebra for some nonempty finite set $S$. We ask whether a tensor-generating permutation algebra forces $\C$ to be weakly group-theoretical. Etingof, Nikshych and Ostrik ask whether every weakly integral fusion category is weakly group-theoretical \cite[Question~2]{ENO}. The categories considered here are integral because their fiber dimensions are integers. In dimension less than $120$ the result already follows from the classification of weakly integral categories \cite{Dong}. Weak group-theoreticity (WGT) means categorical Morita equivalence to a nilpotent fusion category, one obtained from $\Vec$ by successive finite group extensions. Group-theoreticity (GT) means Morita equivalence to a pointed one.

The question originates in Wang's compact quantum automorphism group $S_n^+$ of a set with $n$ points \cite{Wang}. Historically a finite quantum permutation group is a finite compact quantum subgroup of $S_n^+$. Its representation category and its forgetful functor are unitary, and its action supplies a permutation algebra. Bichon's algebraic universality theorem identifies the coefficient relations for cosemisimple coactions on $\CC^S$ \cite[Theorem~3.8]{Bichon}. It allows us to start directly from $(\C,F,A)$. Ordinary permutation actions, gradings by finite groups, cocycle twists and bicrossed products give examples. Banica, Bichon and Natale constructed a semisimple Hopf algebra of dimension $24$ that admits no faithful action on a finite set \cite[Theorem~7.4]{BBN}. Thus the permutation algebra supplies information in addition to the fiber functor.

Throughout, $A$ tensor-generates $\C$. Set $D=\FPdim(\C)$ and let $\E$ be the fusion category of $\C$-module endofunctors of $\Vec_F$. A connected summand $B$ of $A$ corresponds to an orbit $O\subset S$ of size $m$. The simple functors from $\Mod_\C(B)$ to $\Vec_F$ are its points $x_i$, indexed by $i\in O$. Postcomposition gives an action of $\E$ on these points. For simple $Y\in\E$ write $d_Y=\FPdim(Y)$ and $(N_Y)_{ij}=[Yx_j:x_i]$.

\begin{theoremA}
The regular object acts by the constant matrix
\[
       \sum_{Y\in\Irr(\E)}d_YN_Y=qJ_m,\qquad q=D/m,
\]
where every entry of $J_m$ is one. In particular $q$ is an integer, each $d_Y\le q$, and the internal end $B_i=[x_i,x_i]$ has dimension $q$. For a fusion subcategory $\mathcal L\subseteq\E$, the internal end of $x_i$ in the restricted module category has dimension dividing $q$.
\end{theoremA}

For an ordinary transitive group action $q$ is the order of a point stabilizer. The algebra $B_i$ serves as its categorical replacement. The divisibility assertion follows by viewing $B_i$ as a bimodule over its restricted internal end (Proposition~\ref{prop:hereditary-index}). We call $q$ the \emph{orbit index}. It can differ from both the size of the finite set and the order of the subgroup of $\Inv(\E)$ fixing a point.

\begin{theoremB}
If one orbit has index $q\in\{1,2,3,4,5,7\}$, then $\C$ is weakly group-theoretical. For $q\in\{1,2,3,5,7\}$ it is group-theoretical. If an orbit of index six tensor-generates $\C$, then $\C$ is weakly group-theoretical as well.
\end{theoremB}

At indices five and seven the proof determines the possible degrees in $\E$. For instance at index seven they belong to $\{1,r\}$ for one $r\in\{2,3,6,7\}$ (Theorem~\ref{thm:seven}). At arbitrary $q\ge5$, a simple of degree $q-1$ forces $q$ to be a prime power and identifies $\E_{\ad}$ with the representation category of the affine group of $\mathbb F_q$ (Theorem~\ref{thm:second-degree}). Theorem~\ref{thm:six-generating} treats a generating orbit of index six by classifying the possible point algebras under the action of the invertible objects. For an arbitrary orbit of that index a kernel in the permutation action of $\Inv(\E)$, or a single point with trivial stabilizer, already suffices for weak group-theoreticity (Theorem~\ref{thm:six-kernel} and Corollary~\ref{cor:six-free-global}).

\begin{theoremC}
For any family of orbits whose algebras jointly tensor-generate $\C$, the fusion subcategory generated by their $B_i$ contains $\E_{\ad}$. If $\C$ is a counterexample of least dimension, every proper fusion subcategory of $\E$ is weakly group-theoretical and $\E=\E_{\ad}$. In particular the $B_i$ for each such family must generate $\E$.
\end{theoremC}

This gives a test for induction on $D$, and it identifies where that induction can stop. In the four-point example $S_4^\tau$, a single point algebra already generates all of $\E$ (Proposition~\ref{prop:one-end} and the example following it). For an orbit of prime index the divisibility in Theorem~A gives a different restriction: every nonpointed fusion subcategory contains all its point algebras.

Orbit index and permutation degree lead to different classification problems. Every permutation algebra of degree at most four yields a group-theoretical category. For a connected algebra of degree five we identify the eight possibilities in the group-theoretical case (Theorem~\ref{thm:five-list}). An additional connected degree-five example would have $A=\one\oplus V$ with $V$ simple and $[V^2:V]=1$ (Proposition~\ref{prop:degree-five-orbitals} and Corollary~\ref{cor:no-five-middle}). For a doubly transitive algebra of arbitrary degree $n$, meaning that $\dim\End_\C(A)=2$, we prove $D\ge n(n-1)$. Equality yields a pointed Morita partner and a sharply doubly transitive group of degree $n$ (Theorem~\ref{thm:double}). Section~\ref{sec:joins} treats permutation algebras with several orbits.

A finite quantum group $S_n\subsetneq K\subsetneq S_n^+$ would give a restriction functor $\Rep(K)\to\Rep(S_n)$. Section~\ref{sec:hex} considers any fiber-compatible tensor functor $R:\C\to\Rep(S_n)$ that carries $A$ to the ordinary permutation algebra and is not an equivalence. For $n\ge5$, $\C$ admits no braiding, and if $\C$ is simple it cannot be weakly group-theoretical. For $n\ge6$, the partition calculations of Claude and Teo \cite{Hex} apply to the tensor invariants of $A$ through degree seven (Proposition~\ref{prop:hex-planar-agreement}). They give explicit divisibility conditions under weak group-theoreticity. For instance, at $n=6$ one obtains $6{,}798{,}960\mid D$, where $D=|K|$ in the quantum group example. Adapting their partition-contraction method at $n=7$, we prove agreement through degree eight and deduce $I=D/7!\ge667$, hence $D\ge3{,}361{,}680$, without WGT (Proposition~\ref{prop:seven-eight}). The proof lifts emptiness of an entire homogeneous projective zero locus from a finite field. Section~\ref{sec:simplicity} also distinguishes the impossible objectwise converse to the simple-case construction from its open existential converse.

\emph{Acknowledgements.} I thank Teo Banica and Claude for their contributions to earlier versions.

The code, subgroup-enumeration results, computation logs and
\ghfile{audit/README.txt}{independent verification scripts} are available on
\href{https://github.com/sebastienpalcoux/quantum-permutation-algebras}{GitHub},
together with \ghfile{code/README.md}{reproduction instructions} and a
\ghfile{audit/round21/reproduction_summary.json}{fresh reproduction record}.
The computational links refer to a fixed revision of the repository.

\section{The permutation algebra}\label{sec:permutation}
All categories are over $\CC$, and $\Vec$ denotes finite-dimensional vector spaces. A fiber functor is a faithful exact $\CC$-linear strong tensor functor to $\Vec$. The ordinary dimensions of fibers give a positive dimension function, hence agree with Frobenius--Perron dimensions. We write $d_X=\FPdim(X)$ and $D=\sum_{X\in\Irr(\C)}d_X^2$. Fix an identification $F(A)=\CC^S$ as unital algebras. We impose commutativity on this fiber; no braiding on $\C$ is part of the data.

Reconstruct the finite-dimensional Hopf algebra $H$ so that $\C=\mathrm{Comod}(H)$ with its ordinary fiber functor \cite[Theorem~5.3.12]{EGNO}. It is cosemisimple, hence semisimple in characteristic zero \cite[Theorem~3.3]{LR2}, and $S_H^2=\id$ \cite{LR}; we denote its antipode by $S_H$. Write $e_j$ for the primitive idempotents of the fiber algebra. Bichon's algebraic universality theorem \cite[Theorem~3.8]{Bichon} gives
\begin{equation}\label{eq:magic}
 \alpha(e_j)=\sum_i e_i\otimes u_{ij},\qquad
 \Delta(u_{ij})=\sum_k u_{ik}\otimes u_{kj},\qquad
 \varepsilon(u_{ij})=\delta_{ij},\qquad S_H(u_{ij})=u_{ji}.
\end{equation}
Each row and each column consists of idempotents with pairwise zero products and sum one. We call such a matrix magic. These relations make the counting functional $e_i\mapsto1$ and the diagonal map $\Delta_A:e_i\mapsto e_i\otimes e_i$ morphisms of comodules. In particular $\Delta_A$ is an $A$-bimodule section of multiplication, so $A$ is separable. The counting pairing identifies $A$ with $A^*$. Products of the coefficients of $A$ span the coefficient spaces of its tensor powers. Thus tensor generation of $\C$ is equivalent to generation of $H$ as an algebra by the $u_{ij}$. Conversely an algebraically magic coefficient matrix generating a finite-dimensional cosemisimple Hopf algebra yields such a triple. The dimension of $H$ is $D$.

Banica, Bichon and Natale characterize the resulting Hopf algebras by generation by the coefficients of commutative one-sided coideal subalgebras \cite[Theorem~2.3]{BBN}. Their $24$-dimensional counterexample to existence of a permutation algebra has a comodule category with a unique fiber functor (Remark~\ref{rem:scope}). Another distinction is visible on $A^{\otimes2}$: the ordinary flip of the two fibers is a morphism exactly when all $u_{ij}$ commute, in which case $H$ is the function algebra of a finite group.

\paragraph{Passing to an orbit.}
Define $i\sim j$ by $u_{ij}\ne0$. The counit and antipode give reflexivity and symmetry. If $u_{ij}$ and $u_{jk}$ are nonzero, left multiplication of $\Delta(u_{ik})$ by $u_{ij}\otimes1$ gives the nonzero elementary tensor $u_{ij}\otimes u_{jk}$. Thus $i\sim k$. The fixed algebra consists of the functions constant on these orbits, since invariance means $(a_i-a_j)u_{ij}=0$ for every $i,j$. The indicators split $A$ into connected separable algebras $B=C(O)$, where connected means $\Hom(\one,B)=\CC$. The coefficients of $B$ generate a Hopf subalgebra $H_O\subset H$, and $\langle B\rangle=\mathrm{Comod}(H_O)$. We form $\Mod_\C(B)$ in the full category.

\section{The module category of point functors}\label{sec:point}
Let $\V=\Vec_F$ be the rank-one left $\C$-module category defined by $F$. Set
\[
 \E=\Fun_\C(\V,\V),\qquad
 \M=\Mod_\C(B),\qquad \N=\Fun_\C(\M,\V).
\]
We use composition as tensor product in $\E$ and postcomposition for its left action on $\N$. With the convention of \cite[Definition~7.12.17]{EGNO}, $\E^{\rev}$ is Morita equivalent to $\C$. Reversing the tensor product preserves GT and WGT, since one can reverse the bimodule categories and all gradings in their definitions. Evaluation at $\CC$ gives $\E$ a fiber functor: each ordinary linear endofunctor of $\Vec$ is tensoring by its value at $\CC$. Thus $\E$ is integral and has dimension $D$ by \cite[Corollary~7.16.7]{EGNO}. The simple degrees are the matrix-block sizes of $H$, as follows also from \cite[Example~7.12.26, with the authors' correction]{EGNO}.

\begin{proposition}\label{prop:points}
The category $\N$ is an indecomposable $\E$-module category with $m$ simple objects $x_i$, indexed by $O$. Each $x_i(B)$ is one-dimensional.
\end{proposition}
\begin{proof}
A module functor from $\M$ to $\V$ is specified by its value $W$ on the free module $B$, endowed with the induced left $F(B)$-action. The inverse construction sends a right $B$-module $M$ to $F(M)\otimes_{F(B)} W$. Indeed the two functors agree on free modules by the module constraint and on their summands by separability. This is the module-functor/bimodule correspondence \cite[Proposition~7.11.1]{EGNO}. The algebra $F(B)=\CC^m$ has exactly $m$ irreducible modules, all one-dimensional. They give the point functors $x_i$.

The identity bimodule of $B$ has endomorphism algebra $\CC$, since evaluation at the unit identifies its endomorphisms with the invariant central elements of $B$, and $F(B)$ is commutative. Thus $\M$ is indecomposable by \cite[Remark~7.12.5 and Lemma~7.12.6]{EGNO}. The Morita equivalence of module 2-categories \cite[Theorem~7.12.16]{EGNO} preserves indecomposability. In our variance, it first identifies $\Fun_\C(\V,\M)$ as an indecomposable right $\E$-module. Passing to adjoint module functors gives $\N$ with its left action, and preserves the decomposition into indecomposable summands. Exactness here follows from semisimplicity.
\end{proof}

Thus an orbit gives more than a module category and a fiber functor separately. It gives $m$ simple module functors whose values on the distinguished generator $B$ are all lines. For nonconnected $A$, its category of modules decomposes according to the invariant idempotents $1_O$, and the orbit construction applies to each summand. There need be no single faithful summand. For example, in a group grading of a function algebra with scalar neutral component, a nonzero homogeneous element has a nonzero scalar power, since the algebra is reduced and the grading group is finite. Thus every nonzero homogeneous element is invertible. Commutativity now implies that all degrees in the support commute. A nonabelian group can nevertheless grade a generating algebra with several orbits, using cyclically graded group algebras on cyclic generators \cite{Bichon}.

\begin{theorem}[The regular action on the points]\label{thm:matrix}
Let $(N_Y)_{ij}=[Y x_j:x_i]$ for a simple $Y$ of $\E$, and write $J_m$ for the all-ones matrix. Then
\begin{equation}\label{eq:matrix}
 N_{Y^*}=N_Y^{\mathsf t},\qquad
 N_Y\mathbf{1}=N_Y^{\mathsf t}\mathbf{1}=d_Y\mathbf{1},\qquad
 \sum_{Y\in\Irr(\E)}d_Y N_Y=q J_m,\qquad q=\frac Dm .
\end{equation}
In particular $m\mid D$ and $d_Y\le q$ for all $Y$. Every internal Hom $[x_i,x_j]$ has dimension $q$.
\end{theorem}
\begin{proof}
Duality gives the transpose identity. Evaluating $Y\circ x_j$ on $B$ gives a vector space of dimension $d_Y$, and each constituent contributes one dimension. This gives the column sums. Duality gives the row sums. The regular class $R=\sum d_Y[Y]$ satisfies $R^2=DR$ by Frobenius reciprocity. The matrix $N_R/D$ is therefore bistochastic and idempotent. It is strictly positive: indecomposability of $\N$ connects every pair by a tensor word, hence by a simple constituent. Any real vector fixed by a strictly positive stochastic matrix is constant, by the maximum principle. The columns of this idempotent are fixed and have sum one, which proves the formula. Each $Y$ occurs in some entry, giving $d_Y\le q$. Finally $[x_i,x_j]$ represents $Y\mapsto\Hom(Yx_i,x_j)$, so its simple multiplicities give exactly the corresponding entry of $N_R$.
\end{proof}

Throughout, write $B_i=[x_i,x_i]$ for the internal endomorphism algebra of a point in $\N$, formed in $\E$. The equal-entry identity is also the regular-object internal-Hom identity of \cite[Exercise~7.16.8]{EGNO} for a constant dimension vector. In Hopf language it expresses freeness over a row coideal \cite[Theorem~6.1]{Skryabin}. We use it with the permutation matrices of $G=\Inv(\E)$. For the historical examples $\C=\Rep(K)$ these are the ordinary points of $K$ acting on $O$: an invertible module endofunctor of $\Vec_F$ is the identity ordinary functor with a tensor automorphism of $F$, equivalently a character of $H$. Thus the $G$-orbits can refine $O$. At a pair $(i,j)$ in one $G$-orbit the invertibles contribute exactly $|G_i|$ to \eqref{eq:matrix}, where $G_i$ is the stabilizer. At a pair in different $G$-orbits their contribution is zero. In particular $q$ can differ from the order of the universal quantum stabilizer. For the four-point cocycle twist $A_5^\tau$, the classical subgroup is $A_4$ \cite[Lemmas~6.4 and~6.8]{BB}. Fixing a point gives a subgroup of $S_3^+=S_3$, hence exactly its classical stabilizer of order three, whereas $q=60/4=15$.

\subsection{Rank matrices}\label{sec:rank}
Write $H=\bigoplus_Y\End(W_Y)$ as a semisimple algebra, and let $\pi_Y$ be its simple modules. With our right-comodule convention and postcomposition action, $\E$ identifies with $\Rep(H^{\mathrm{cop}})$, or equivalently with $\Rep(H)$ with reversed tensor product. Explicitly, $W$ acts on $\Vec$ by $W\otimes -$, with module constraint $w\otimes v\mapsto\sum v_{(0)}\otimes \pi_W(S_H(v_{(1)}))w$. The antipode reverses products, as required by the module constraint; composing two such functors uses the opposite coproduct on the $W$-factors. Both tensor orders have the same fusion subcategories and the same adjoint subcategory. When referring to a Hopf quotient for a fusion subcategory of $\E$ we take the quotient of $H$ with this convention understood.

\begin{definition}\label{def:rank}
The rank matrix of $Y$ has entries $(R_Y)_{ij}=\operatorname{rank}\pi_Y(u_{ij})$ on $S\times S$.
\end{definition}

\begin{proposition}\label{prop:rank}
The matrices $R_Y$ vanish between distinct orbits, and $N_Y=R_Y^{\mathsf t}$ on each orbit. For the tensor product in $\Rep(H)$ one has $R_{X\otimes Y}=R_XR_Y$, and $R_{Y^*}=R_Y^{\mathsf t}$. For the normalized integral $h\in H^*$ one has
\[
 \sum_Y d_Y (R_Y)_{ij}=D h(u_{ij})=\begin{cases}D/|O|&i,j\in O,\\0&i,j\text{ in distinct orbits}.\end{cases}
\]
\end{proposition}
\begin{proof}
The point $x_j$ evaluates the fiber of a right $B$-module at $e_j$. To compute the action of $F(B)$ on $(Y\circ x_j)(B)$ one applies the inverse module constraint to $F(B)\otimes W_Y$. Thus $e_i$ acts by $\pi_Y(u_{ji})$. Its rank is precisely the multiplicity of $x_i$ in $Yx_j$. The two identities for products and duals follow from composition and rigidity. Equivalently, in $\Delta(u_{ik})$ the idempotent summands have pairwise zero products and their images form a direct sum. The integral is the normalized regular trace \cite{LR}. The trace of an idempotent is its rank, so Theorem~\ref{thm:matrix} gives the displayed equality.
\end{proof}

\begin{remark}[Stabilizers]\label{rem:stab}
For each $i\in O$ the map $e_j\mapsto u_{ij}$ identifies $F(B)$ with a commutative right coideal subalgebra $H_i\subset H$. Its augmentation ideal generates the right ideal $(1-u_{ii})H$. The quotient coalgebra $H/(1-u_{ii})H$ has dimension $D h(u_{ii})=q$. For a classical group the idempotent $u_{ii}$ is the characteristic function of the stabilizer, and the internal end $B_i$ is its group algebra, graded by the group. In general $B_i$ is a connected separable algebra in $\E$. Its invertible constituents are the objects fixing $x_i$ and can contribute only part of its dimension.
\end{remark}

\begin{proposition}[The adjoint subcategory]\label{prop:adjoint}
Let $\mathcal S$ be a family of orbits for which the corresponding summands of $A$ jointly tensor-generate $\C$. Let $\mathcal L$ be the fusion subcategory of $\E$ generated by the algebras $B_i$ for their points. Then $\E_{\ad}\subseteq\mathcal L$, and $\C$ is WGT if and only if $\mathcal L$ is WGT. If these $B_i$ are sums of invertible objects, $\E$ is nilpotent of class at most two.
\end{proposition}
\begin{proof}
Let $p:H\to J$ be the Hopf quotient corresponding to the simple blocks of $\mathcal L$, obtained by dualizing the inclusion into $H^*$ of the coefficient Hopf algebra of $\mathcal L$. Its kernel consists of the matrix blocks outside $\mathcal L$. In every such block $u_{ii}$ has rank $[B_i:Y]=0$ for $i$ in the chosen orbits. Thus $\ker p\subset(1-u_{ii})H$ for each of those points.

Put $T={}^{\mathrm{co}J}H=\{a:(p\otimes\id)\Delta(a)=1\otimes a\}$. The finite-dimensional coideal correspondence identifies $\ker p=T^+H$ and identifies the coinvariants of $H\to H/H_i^+H$ with $H_i$ \cite[Theorem~6.1]{Skryabin}. Indeed $H$ is faithfully flat over the coideal subalgebras here by finite-dimensional freeness. Since each of the latter coalgebra quotients factors through $p$, we have $T\subseteq H_i$ for every chosen $i$. Thus $T$ commutes with each chosen row, and the rows together generate $H$. In particular $T$ is central.

If $W$ is a simple $H$-module, identify $W^*\otimes W$ with $\End(W)$. An element $a\in T$ acts by $f\mapsto\sum\pi(a_2)f\pi(S_H(a_1))$. Since $\Delta(T)\subset T\otimes H$, each $\pi(S_H(a_1))$ may be taken scalar by centrality and Schur's lemma. The antipode identities and $S_H^2=\id$ give $\sum a_2S_H(a_1)=\varepsilon(a)1$. Thus $T^+$ annihilates $W^*\otimes W$, which factors through $J$. These objects generate $\E_{\ad}$. WGT is closed under fusion subcategories, graded extensions and Morita equivalence \cite[Proposition~4.1]{ENO}. Applying this to the universal grading yields the equivalence. If $\mathcal L$ is pointed, the adjoint series reaches $\Vec$ in at most two steps.
\end{proof}

For a family that does not generate, the inclusion can fail. In the grading of the $3+2$ point algebra by $S_3$ in Section~\ref{sec:examples}, the internal ends from the three-point orbit are $\one\oplus s$ for the sign character $s$, whereas $\E_{\ad}=\Rep(S_3)$. The program \ghfile{code/adjoint_subcategory.py}{\texttt{adjoint\_subcategory.py}} checks the inclusion in the transitive examples below. For $K(S_5,S_4,C_5)$ it finds $\FPdim(\E_{\ad})=60$ and $\mathcal L=\E$.

\begin{corollary}[Reduction to a minimal counterexample]\label{cor:minimal-permutation}
Suppose that $\C$ is a counterexample of least Frobenius--Perron dimension among categories admitting a fiber functor and a tensor-generating permutation algebra. Then
\begin{enumerate}
\item every proper fusion subcategory of $\E$ is weakly group-theoretical, and $\E=\E_{\ad}$;
\item the internal ends of the points of any jointly tensor-generating family of orbits generate $\E$;
\item the coefficient Hopf algebra $H$ has no nontrivial normal Hopf subalgebra that is commutative or cocommutative.
\end{enumerate}
\end{corollary}
\begin{proof}
A fusion subcategory $\mathcal D\subseteq\Rep(H)$ determines a Hopf quotient $p:H\twoheadrightarrow J$. Indeed, the matrix coefficients of the modules in $\mathcal D$ span a subcoalgebra of $H^*$ closed under multiplication and antipode by tensor products and duals. Dualizing this inclusion gives $p$, and $\mathcal D=\Rep(J)$. Corestricting $A$ along $p$ leaves its fiber algebra unchanged. The resulting algebra tensor-generates $\mathrm{Comod}(J)$ because its coefficients $p(u_{ij})$ generate $J$. If $\mathcal D$ is proper, $\dim J=\FPdim(\mathcal D)<D$, so minimality gives WGT for $\mathrm{Comod}(J)$ and hence for its fiber dual $\Rep(J)$, up to tensor reversal. This proves the first assertion about proper subcategories. If $\E_{\ad}$ were proper, the universal grading and \cite[Proposition~4.1]{ENO} would give WGT for $\E$ and $\C$. The second assertion now follows from Proposition~\ref{prop:adjoint}.

Suppose $L\subset H$ is a nontrivial normal Hopf subalgebra of the indicated kind and put $J=H/HL^+$, where $L^+=\ker(\varepsilon|_L)$. The dual Hopf exact sequence is $J^*\hookrightarrow H^*\twoheadrightarrow L^*$. Its quotient $L^*$ is cocommutative or commutative, respectively. Applying \cite[Section~8, Remark~8.1]{NataleExt} to this sequence gives WGT for $\Rep(H^*)$ if and only if $\Rep(J^*)$ is WGT. But $\mathrm{Comod}(J)$ again has the generating permutation algebra and $\dim J=\dim H/\dim L<D$, which contradicts minimality.
\end{proof}

\begin{proposition}[Restriction of the orbit index]\label{prop:hereditary-index}
Let $O$ have index $q$, and let $\mathcal D\subseteq\E$ be a fusion subcategory. If $O'$ is the set of points in an indecomposable $\mathcal D$-summand of $\N|_{\mathcal D}$, then
\[
                 t=\frac{\FPdim(\mathcal D)}{|O'|}\quad\text{divides }q .
\]
If $q$ is prime and $\mathcal D$ is nonpointed, then $B_i\in\mathcal D$ for every $i\in O$.
\end{proposition}
\begin{proof}
Fix $i\in O'$ and form the internal end $T=[x_i,x_i]_{\mathcal D}$. Its representing property identifies $T$ with the sum of the isotypical components of $B_i$ belonging to $\mathcal D$. Composition makes this inclusion an algebra map. The proof of Theorem~\ref{thm:matrix} restricted to $O'$ gives $\FPdim(T)=t\in\mathbb Z$ and bounds the dimensions of all simple objects of $\mathcal D$ by $t$. The algebra $T$ is connected and separable, since it is an internal end in the indecomposable semisimple module category on $O'$ \cite[Proposition~2.7]{DMNO}. Its separability morphism also belongs to $\E$. Regard $B_i$ as a $T$-bimodule by multiplication. Its Frobenius--Perron dimension in the fusion category of $T$-bimodules in $\E$ is $\FPdim(B_i)/\FPdim(T)=q/t$ by \cite[Exercise~7.16.9(i)]{EGNO}. This rational number is an algebraic integer. If $q$ is prime and $\mathcal D$ is nonpointed, the bound on its simple dimensions excludes $t=1$. Thus $t=q$, and the inclusion $T\subseteq B_i$ is equality.
\end{proof}

\begin{corollary}[Prime index and degree two]\label{cor:prime-two}
Suppose that a tensor-generating orbit has odd prime index and $\E$ contains a two-dimensional simple object $X$. Then $\C$ is group-theoretical. In fact $\E_{\ad}=\langle XX^*\rangle$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:hereditary-index} to the pointed subcategory. The restricted index at $i$ is $|G_i|$, so $|G_i|$ is odd. If $XX^*$ were pointed, its four summands would be the distinct elements of the left stabilizer of $X$. At every $i$ only the identity among them could fix $x_i$. This would give $(N_XN_X^{\mathsf t})_{ii}=1$, whereas the nonnegative integers in row $i$ have sum two and sum of squares at least two. Thus $\mathcal D=\langle XX^*\rangle$ is nonpointed. Applied to the coefficient coalgebra of $X$ for the fiber functor on $\E$, the theorem of Bichon and Natale identifies $\mathcal D$ with $\Rep(P)$ for a finite subgroup $P$ of $\mathrm{PSL}_2(\CC)$ \cite[Theorem~1.1]{BNbinary}. Proposition~\ref{prop:hereditary-index} places every $B_i$ in $\mathcal D$, so Proposition~\ref{prop:adjoint} places $\E_{\ad}$ in $\mathcal D$. Conversely $XX^*$ belongs to $\E_{\ad}$, giving equality. The identification of $\mathcal D$ above is compatible with the fiber functor: its coefficient Hopf algebra is the function algebra of $P$. Thus the quotient of $H$ corresponding to the neutral component is $\CC P$. The universal grading gives a central Hopf subalgebra $C(U(\Rep(H)))$ of $H$: its characteristic idempotents are the sums of the block idempotents in each grade, and tensor multiplication of grades computes their coproduct. The resulting exact sequence $C(U(\Rep(H)))\hookrightarrow H\twoheadrightarrow\CC P$ is an abelian Hopf extension. The group-theoreticity theorem for these extensions \cite[Theorem~1.3(i)]{Natale} gives the result.
\end{proof}

\subsection{Examples}\label{sec:examples}
We describe three families of examples, which serve as tests for the statements of the next sections. Their invariants are collected in the table at the end of the section. Except for the two rows quoted from \cite{BB}, the table was produced by \ghfile{code/rank_matrices.py}{\texttt{rank\_matrices.py}}. This program constructs the examples from their structure constants and numerically checks the magic relations, coefficient generation, block decomposition, row and column sums, regular-matrix identity and linear-span closure of the rank matrices. These checks use floating-point tolerances; some algebra identities are sampled. They supplement the constructions below and do not certify integral fusion coefficients. The separate program \ghfile{code/adjoint_subcategory.py}{\texttt{adjoint\_subcategory.py}} numerically computes the fusion multiplicities. The \ghfile{code/rank_matrices.log}{table output} and \ghfile{code/adjoint_subcategory.log}{fusion and subcategory calculations} are recorded with the sources. The block degrees of the three twists and three bicrossed products are independently checked in exact finite-set arithmetic by \ghfile{audit/check_example_blocks.py}{\texttt{check\_example\_blocks.py}}, with the \ghfile{audit/check_example_blocks.log}{complete orbit and double-coset output}.

\paragraph{Group duals.}
Let $K=\widehat\Gamma$ be the dual of a finite group, so that $H=\CC\Gamma$, $\C=\Vec_\Gamma$ is pointed and $\E=\Rep(\Gamma)$. By Bichon \cite[Proposition~5.2 and Corollary~5.3]{Bichon} the orbits correspond to abelian subgroups $\Lambda_1,\ldots,\Lambda_k$ generating $\Gamma$. The orbit of $\Lambda$ is the dual group $\widehat\Lambda$, of orbit index $|\Gamma|/|\Lambda|$, with
\[
 u_{\chi\psi}=\frac1{|\Lambda|}\sum_{g\in\Lambda}\chi(g)\overline{\psi(g)}\,g ,\qquad
 (R_\tau)_{\chi\psi}=\big[\tau|_\Lambda:\bar\chi\psi\big]
\]
for an irreducible representation $\tau$ of $\Gamma$. The group $G$ consists of the one-dimensional representations of $\Gamma$, and the stabilizer of any point of $\widehat\Lambda$ is formed by those which are trivial on $\Lambda$. Thus the rank matrices are the tables of multiplicities of the restrictions to the subgroups $\Lambda_i$, and they need not have entries in $\{0,1\}$, as shown by $\widehat{A_5}$ in the table.

\paragraph{Bicrossed products.}
Let $P=LZ$ be an exact factorization of a finite group, with $Z$ abelian. For $x\in Z$ and $s\in L$ write $xs=(x\triangleright s)(x\triangleleft s)$ with $x\triangleright s\in L$ and $x\triangleleft s\in Z$. The bicrossed product $H=C(L)\rtimes Z$ is the crossed product by the action $\triangleright$ of $Z$ on $L\simeq P/Z$. With $e_s$ the Dirac masses of $C(L)$, it has basis $e_sx$, relations $xe_sx^{-1}=e_{x\triangleright s}$, and
\[
 \Delta(e_wx)=\sum_{pq=w}e_px\otimes e_q\,(x^{-1}\triangleleft p)^{-1}.
\]
It is an abelian extension of $\CC Z$ by $C(L)$, see \cite[Section~3]{BBN}. We denote by $K(P,L,Z)$ the finite quantum group with $C(K)=H$. For the factorizations $S_n=S_{n-1}C_n$ and $A_5=A_4C_5$ these are the duals of the quantum groups of \cite[Section~7]{BBN}, which themselves are not quantum permutation groups for $n=4,5$.

\begin{proposition}\label{prop:bicrossed}
Let $P=LZ$ be as above, and assume that $L$ contains no nontrivial normal subgroup of $P$. Then $K=K(P,L,Z)$ acts faithfully and transitively on the $|Z|$ points of $\widehat Z$, with $D=|P|$ and orbit index $|L|$. Each orbit $\Omega$ of $Z$ on $P/Z$, with stabilizer $Z_\Omega$, gives $|Z_\Omega|$ simple objects of $\E$ of degree $|\Omega|$. In particular $|G|=|N_P(Z)|$, and $K$ is classical precisely when $Z$ is normal in $P$. Moreover $\Rep(K)\simeq\Bimod_{\Rep(P)}(C(P/L))$.
\end{proposition}
\begin{proof}
The formula for $\Delta$ gives $\Delta(x)=\sum_pe_px\otimes(x^{-1}\triangleleft p)^{-1}$. Thus $\CC Z=C(\widehat Z)$ is a commutative left coideal $*$-subalgebra. In its minimal projections write $\Delta(e_i)=\sum_j u_{ij}\otimes e_j$. The restricted Haar state is uniform, so $u$ is magic; coassociativity gives $\Delta(u_{ij})=\sum_k u_{ik}\otimes u_{kj}$. The same matrix therefore defines the right coaction $e_j\mapsto\sum_i e_i\otimes u_{ij}$ of \eqref{eq:magic}. They span the same space as the elements $a_{x,y}=\sum e_px$, summed over the $p\in L$ with $x^{-1}\triangleleft p=y^{-1}$. Now $\sum_ya_{x,y}=x$, and $a_{x,y}x^{-1}$ is the indicator function of the set of such $p$. The map $(z,p)\mapsto z\triangleleft p$ is the action of $L$ on $L\backslash P\simeq Z$ by right multiplication, whose kernel is the largest normal subgroup of $P$ contained in $L$. It is trivial, so these indicator functions separate the points of $L$, and the coefficients generate $H$. A fixed element $\sum_xc_xx$ has $c_x=0$ for $x\ne1$, by looking at the first leg of its coproduct, so the action is transitive. The summand $C(\Omega)\rtimes Z$ of the crossed product is $M_{|\Omega|}(\CC)\otimes\CC Z_\Omega$, and the fixed points of $Z$ on $P/Z$ are the cosets $sZ$ with $s\in N_P(Z)$. Finally $\Rep(K)$ is the category of modules over the dual bicrossed product $C(Z)\rtimes L$, that is, of $L$-equivariant bundles on $P/L\simeq Z$, see \cite{Natale}.
\end{proof}

For $n=4$ the quantum group $K(S_4,S_3,C_4)$ is the twist $S_4^\tau$ of \cite{BB}. Indeed $S_4=C_2^2\rtimes S_3$ gives $\Bimod_{\Rep(S_4)}(C(S_4/S_3))\simeq\Rep(\widehat{C_2^2}\rtimes S_3)=\Rep(S_4)$, so it is a non-classical cocycle twist of $S_4$, and $S_4$ has only one such twist, the twist along its normal Klein subgroup being classical. For $n\ge5$ the two families differ.

\paragraph{Twists.}
Let $P\subset S_n$ be a permutation group, $M\le P$ an abelian subgroup, and $\psi$ a $2$-cocycle on $\widehat M$. The twist $P^\psi$ has the function algebra $C(P)$ with its product twisted by $\psi$ along the left and right translations by $M$. The Hopf cocycle supplies a tensor equivalence $\Rep(P^\psi)\simeq\Rep(P)$, so this category is group-theoretical. The function algebra of the $n$ points is twisted accordingly. Separability is preserved, so $P^\psi$ is a quantum permutation group whenever this twisted algebra is commutative. This holds when $\psi$ is symmetric on the character subgroup occurring in each $M$-orbit; a magic matrix is then obtained in the primitive idempotents of the twisted algebra, which need not be the original ones. For $M=\langle(12),(34)\rangle\subset S_n$, identify $\widehat M$ with $\mathbb F_2^2$ in the dual coordinates and choose $\psi((a,b),(c,d))=(-1)^{ad}$. Its restriction to each coordinate axis is trivial, so the original point algebra and magic coefficients are unchanged. We obtain a finite quantum permutation group $S_n^\sigma$ of order $n!$ for every $n\ge4$, as in \cite[Proposition~8.1 and Example~8.2]{BBN}. At $n=4$ it is $S_4^\tau$. At $n=5$ it is transitive and non-classical, and it differs from $K(S_5,S_4,C_5)$, as shown by the table below. The twist $A_5^\tau$ of \cite{BB} is of a different nature: there $A_5\subset SO_3$ acts on $M_2(\CC)$, and the twist along the Klein subgroup turns this algebra into $\CC^4$.

\begin{center}
\small
\begin{tabular}{@{}llrrlrlrl@{}}
\toprule
$K$ & orbits $\Lambda_i$ & $n$ & $D$ & orbit sizes & $q$ & degrees in $\E$ & $|G|$ & orbit statement\\
\midrule
$\widehat{S_3}$ & $C_2,C_2$ & 4 & 6 & $2+2$ & 3 & $1^2\,2$ & 2 & Corollary~\ref{cor:gt3}\\
$\widehat{S_3}$ & $C_3,C_2$ & 5 & 6 & $3+2$ & $2,3$ & $1^2\,2$ & 2 & Lemma~\ref{lem:prime}\\
$\widehat{Q_8}$ & $C_4,C_4$ & 8 & 8 & $4+4$ & 2 & $1^4\,2$ & 4 & Lemma~\ref{lem:prime}\\
$\widehat{D_8}$ & $C_2,C_2$ & 4 & 8 & $2+2$ & 4 & $1^4\,2$ & 4 & Theorem~\ref{thm:fourfull}\\
$\widehat{A_4}$ & $C_3,C_3$ & 6 & 12 & $3+3$ & 4 & $1^3\,3$ & 3 & Theorem~\ref{thm:fourthree}\\
$\widehat{A_4}$ & $C_3,C_2^2$ & 7 & 12 & $3+4$ & $4,3$ & $1^3\,3$ & 3 & Lemma~\ref{lem:prime}\\
$\widehat{D_{10}}$ & $C_2,C_2$ & 4 & 10 & $2+2$ & 5 & $1^2\,2^2$ & 2 & Theorem~\ref{thm:five}\\
$\widehat{C_5\rtimes C_4}$ & $C_4,C_4$ & 8 & 20 & $4+4$ & 5 & $1^4\,4$ & 4 & Theorem~\ref{thm:five}\\
$\widehat{A_5}$ & $C_3,C_3$ & 6 & 60 & $3+3$ & 20 & $1\,3^2\,4\,5$ & 1 & --\\
\midrule
Kac--Paljutkin \cite{BB} & & 4 & 8 & 4 & 2 & $1^4\,2$ & 4 & Lemma~\ref{lem:prime}\\
$S_4^\tau=K(S_4,S_3,C_4)$ & & 4 & 24 & 4 & 6 & $1^8\,4$ & 8 & --\\
$A_5^\tau$ \cite{BB} & & 4 & 60 & 4 & 15 & $1^{12}\,4^3$ & 12 & --\\
$K(A_5,A_4,C_5)$ & & 5 & 60 & 5 & 12 & $1^{10}\,5^2$ & 10 & --\\
$K(S_5,S_4,C_5)$ & & 5 & 120 & 5 & 24 & $1^{20}\,5^4$ & 20 & --\\
$S_5^\sigma$ & & 5 & 120 & 5 & 24 & $1^8\,2^8\,4^5$ & 8 & --\\
\bottomrule
\end{tabular}
\end{center}

Here $D_{2k}$ is the dihedral group of order $2k$ (denoted $D_k$ in the example programs). The degrees are written with their multiplicities, and the last column gives the statement of Sections~\ref{sec:three}, \ref{sec:indexfour} and~\ref{sec:five} which applies to an orbit of smallest index, a dash meaning that none applies. Several of the cases distinguished in their proofs occur. For $\widehat{S_3}$ on $2+2$ points the group $G$ acts freely on each orbit and $\E=\Rep(S_3)$, as in the last case of Corollary~\ref{cor:gt3}. For $\widehat{A_4}$ on $3+3$ points, $\E=\Rep(A_4)$ is the category of dimension $12$ in Theorem~\ref{thm:fourthree}. On the four-point orbit of $\widehat{A_4}$, and on the three-point orbit of $\widehat{S_3}$, all the stabilizers coincide with $G$, which is the last case in the proof of Lemma~\ref{lem:prime}, while for the Kac--Paljutkin quantum group there are two distinct stabilizers of order two. The duals of $D_{10}$ and of $C_5\rtimes C_4$ have orbit index five, and illustrate the last two cases of Theorem~\ref{thm:five}. The four-point examples fall under Proposition~\ref{prop:degree-four-gt}, and the connected five-point examples appear in Theorem~\ref{thm:five-list}. For $S_4^\tau$ and for the two bicrossed products in degree five, every block of degree $n$ has rank matrix $J_n$, while $S_5^\sigma$ has rank matrices with entries up to four. In all the rows $\C$ is group-theoretical: it is pointed for the group duals, equivalent to the representation category of a group for the twists, and given by an abelian extension otherwise.

\begin{proposition}[A single point stabilizer]\label{prop:one-end}
Suppose that $G=\Inv(\E)$ acts transitively on an orbit $O$, and fix $i\in O$. If $S_i$ is the set of simple constituents of $B_i=[x_i,x_i]$, then
\[
   \Irr(\E)=\{gZ:g\in G,\ Z\in S_i\}\quad\text{up to isomorphism},
   \qquad
   \E_{\ad}=\langle Z^*Z:Z\in S_i\rangle .
\]
Consequently $\C$ is WGT if and only if $\langle B_i\rangle$ is WGT. In a counterexample of least dimension, every individual $B_i$ on such an orbit tensor-generates $\E$.
\end{proposition}
\begin{proof}
For $Y\in\Irr(\E)$ take a constituent $x_j$ of $Yx_i$ and choose $g\in G$ with $gx_i\simeq x_j$. Then $[g^{-1}Yx_i:x_i]>0$, so the simple $Z=g^{-1}Y$ occurs in $B_i$. Now $Y^*Y\simeq Z^*Z$. These products generate $\E_{\ad}$ as $Y$ varies, which proves the equality. Use closure of WGT under fusion subcategories, graded extensions and Morita equivalence for the first consequence. For the last, a proper fusion subcategory of $\E$ corresponds to a Hopf quotient of $H$ of smaller dimension, whose comodule category again has a tensor-generating permutation algebra by corestriction. Minimality would thus give WGT for $\langle B_i\rangle$.
\end{proof}

Equality $\langle B_i\rangle=\E$ can occur for every point of a tensor-generating orbit. In the four-point example $S_4^\tau$ of Section~\ref{sec:examples}, $\E$ has eight invertibles and one simple $Y$ of degree four, with rank matrix $J_4$. Hence $Y$ occurs in every $B_i$. Every invertible fixes $Y$, so each occurs in $YY^*$; the remaining dimension gives two copies of $Y$. Thus $\langle B_i\rangle=\E_{\ad}=\E$ for each of the four points.

\begin{question}\label{q:gt}
Can a fusion category generated by a permutation algebra fail to be group-theoretical? In particular, are the non-group-theoretical Hopf algebras of dimension $4p^2$ of \cite{Nik}, or their duals, quantum permutation algebras?
\end{question}

By Corollary~\ref{cor:gt3} and Theorems~\ref{thm:five} and~\ref{thm:seven}, every orbit in such an example has index four, six, or at least eight.

\section{An orbit of index at most three}\label{sec:three}
Call $q=D/m$ the orbit index in this section. All arguments involving the points use \eqref{eq:matrix}. We will use the fact that a fusion category is faithfully graded by its universal grading group, with neutral subcategory generated by the $YY^*$ for simple $Y$ \cite[Theorem~3.6.4 and Definition~3.6.5]{EGNO}. In particular a WGT adjoint subcategory implies WGT by \cite[Proposition~4.1]{ENO}.

\begin{lemma}[The prime case with two degrees]\label{lem:prime}
Suppose $q=p$ is prime and the simple degrees in $\E$ belong to $\{1,p\}$. Then $\E$ is GT or nilpotent of class at most two. This holds for any integral fusion category acting indecomposably on a semisimple module category with matrices satisfying \eqref{eq:matrix}.
\end{lemma}
\begin{proof}
A pointed category already satisfies the conclusion. For each $i$, the diagonal entry of the regular matrix receives a contribution from the unit. Thus it receives no contribution of degree $p$, and $|G_i|=p$. Write $B_i=[x_i,x_i]$. The representing property gives, as an object,
\[
                         B_i=\bigoplus_{g\in G_i}g .
\]
The multiplication between its $g$- and $h$-summands is nonzero: it composes isomorphisms $g x_i\simeq x_i$ and $h x_i\simeq x_i$. Every degree-$p$ simple $Y$ has a zero-one matrix, and its entries equal to one are occupied by no other simple. In every column and row there are $p$ such entries. Thus $N_{YY^*}(i,i)=p$. Only the invertibles in $G_i$ can contribute there. By rigidity an invertible occurs in $YY^*$ at most once, occurring precisely when $gY\simeq Y$. It follows that every $G_i$ fixes $Y$ on the left.

Let $L$ be the subgroup generated by the $G_i$. All its elements occur in $YY^*$, so $|L|\le p^2$. If two of the $G_i$ are distinct, $|L|=p^2$. Indeed if $p^2\nmid |L|$ these subgroups are Sylow and there are at least $p+1$ of them. Their number divides $|L|/p\le p$, a contradiction. In this case $YY^*=\bigoplus_{g\in L}g$ for every noninvertible $Y$. The adjoint subcategory is pointed, so $\E$ is nilpotent of class at most two.

It remains to treat $G_i=L\cong C_p$ for all $i$. Fix one $i$ and identify $\N\simeq\Mod_\E(B_i)$, using $x_i$ as generator \cite[Theorem~7.10.1]{EGNO}. The algebra $B_i$ is the regular subgroup algebra on $L$ for a choice of bases and associator trivialization. Indeed its nonzero structure constants trivialize the associator on $L$. A $B_i$-bimodule is a right $B_i$-module equipped with isomorphisms for left tensoring by $L$, coherent with these structure constants. Every element of $L$ fixes each simple right module by hypothesis. On each such simple, choices of coherent isomorphisms amount to a projective representation on its multiplicity space. This follows by writing a right module as a sum of its isotypic components and applying Schur's lemma to the left action. Every irreducible projective representation of $C_p$ is one-dimensional: rescale a generator so its $p$th power is one, and diagonalize it. Hence a simple bimodule is simple upon forgetting its left action.

The underlying object in $\E$ of a simple right module $x_j$ is $[x_i,x_j]$ of dimension $p$. Therefore each simple bimodule has dimension $p/\FPdim(B_i)=1$ in the dual category. The dimension formula is \cite[Exercise~7.16.9(i)]{EGNO}, applicable because the algebra is indecomposable and its module category is semisimple. Consequently $\Bimod_\E(B_i)$ is pointed and $\E$ is GT.
\end{proof}

\begin{theorem}\label{thm:three}
If a connected summand of the permutation algebra has $m>D/4$ points, then $\C$ is WGT. More precisely, when $D=3m$, the category dual to the fiber functor cannot have simple objects of both dimensions two and three.
\end{theorem}
\begin{proof}
The positive integer $q=D/m$ is at most three. For $q=1$ the dual category is pointed. For $q=2$ apply Lemma~\ref{lem:prime}. Suppose $q=3$ and that a simple of degree two occurs. Its matrix has a nonzero entry in every row, and an occupied entry needs one invertible to reach three. Thus in every row the stabilizer of the output point is trivial. The group $G=\Inv(\E)$ acts freely, and every entry within a $G$-orbit belongs to one invertible and one degree-two simple, each with coefficient one. An entry between $G$-orbits is occupied by exactly one degree-three simple. In particular the degree-one and degree-two objects span a fusion subcategory. Indeed their matrices preserve the blocks, a property stable under products and summands, while every degree-three simple is supported entirely across blocks.

Assume a simple $Y$ of degree three also occurs. Its matrix has exactly three ones in each row, so $(N_{YY^*})_{ii}=3$. Fix a point $i$. At the diagonal only $\one$ and one simple $V_i$ of degree two can contribute, and both matrix entries equal one. The unit occurs once in $YY^*$, so $V_i$ occurs twice. By rigidity and dimensions,
\[
                        V_iY\simeq 2Y .
\]
The object $V_i$ is self-dual since the diagonal entry is invariant under transpose. Its square has dimension four and has only degree-one and degree-two constituents. The number of its invertible constituents, each with multiplicity one, is consequently even and positive. They form the stabilizer of $V_i$, so it contains an involution $a$. From $aV_i=V_i$ and $V_iY=2Y$ we get $aY=Y$. Left multiplication by the permutation matrix $N_a$ thus preserves the three-element support of every column of $N_Y$. This contradicts freeness of $a$ on the points. The degrees two and three cannot coexist.

If degree two occurs, all simples of $\E$ consequently have degree at most two. Since $\E$ has a fiber functor, the degree-two theorem of Natale--Plavnik gives WGT \cite[Theorem~6.4]{NP}. If degree two is absent, Lemma~\ref{lem:prime} with $p=3$ applies. Morita invariance and reversal give the result for $\C$.
\end{proof}

\begin{lemma}\label{lem:fiber-neutral}
Let $\mathcal T$ be a faithfully graded fusion category with a fiber functor.
Suppose that its neutral component, with the restricted fiber functor, is tensor
equivalent to $\Rep(P)$ with its usual forgetful functor for a finite group $P$.
Then $\mathcal T$ is group-theoretical.
\end{lemma}
\begin{proof}
The rank-one module $\Vec$ over $\Rep(P)$ has pointed dual $\Vec_P$.
Its action extends to $\mathcal T$ via the given fiber functor. Thus
$\mathcal T_g\boxtimes_{\Rep(P)}\Vec\simeq\Vec$ as module categories
for each degree $g$, by the restriction lemma of Meir--Musicantov.
Their criterion for group-theoretical graded extensions now applies
\cite{MM}.
\end{proof}

\begin{corollary}\label{cor:gt3}
If $q\le3$, then $\C$ is group-theoretical.
\end{corollary}
\begin{proof}
For the prime case of Lemma~\ref{lem:prime}, it remains to consider
$|L|=p^2$. The neutral component of the universal grading of $\E$
is then pointed on the abelian group $L$. The fiber functor identifies
it with $\Vec_L$ with its ordinary fiber functor: its tensor constraints
supply the required trivialization on the one-dimensional fibers.
Fourier duality identifies this pair with $\Rep(\widehat L)$ with
its forgetful functor. Lemma~\ref{lem:fiber-neutral} gives GT.
This argument works for every prime $p$.

The remaining case is $q=3$ with a degree-two simple. By
Theorem~\ref{thm:three} every entry has exactly one invertible and one
degree-two constituent. Thus $G$ acts freely transitively on the points.
Fix $i$. We have $B_i=\one\oplus V$ for a simple $V$ of dimension two.
The bimodule category of $B_i$ is the dual of $\E$ on the indecomposable
semisimple module category $\N$, hence is semisimple. It follows that
$B_i$ is separable \cite[Proposition~2.7]{DMNO}, and its fiber, being a
three-dimensional semisimple algebra, is $\CC^3$.
The tensor subcategory $\mathcal B=\langle V\rangle$ therefore has a
fiber functor under which $B_i$ is a generating three-point algebra.
By the algebraic three-point computation \cite[Proposition~3.4 and
Theorem~3.8]{Bichon}, this identifies $\mathcal B$ and its fiber
functor with $\Rep(P)$ and its forgetful functor for a subgroup
$P\le S_3$. Connectedness gives transitivity, and the degree-two
simple excludes $C_3$. Hence $P=S_3$.

Every degree-two simple is a right translate $Vg$. Indeed, fix a row
and transport a column in the support of $N_V$ to one occupied by the
given simple in that row. The nonlinear simple at each entry is unique.
Thus $YY^*=V^2$ for every nonlinear $Y$, and $\E_{\ad}=\mathcal B$,
since $V^2=\one\oplus s\oplus V$ with $s$ the sign representation.
Lemma~\ref{lem:fiber-neutral}, applied to the universal grading,
gives the result.
\end{proof}

The same matrix formula gives a criterion involving $G=\Inv(\E)$. If $G$ acts transitively on $O$, write $h=|G|/m$. Subtracting the invertible action matrices in \eqref{eq:matrix} leaves the constant integer $s=q-h=(D-|G|)/m$ in every entry. For $s\le2$ this gives WGT by the degree-two theorem. There is a further case which we record separately.
\begin{proposition}\label{prop:defect}
If $G$ acts transitively on the chosen orbit and $(D-|G|)/m=3$, then $\C$ is WGT.
\end{proposition}
\begin{proof}
Every residual entry is occupied by exactly one degree-three simple with coefficient one. For any given input point, transitivity of $G$ on the outputs shows it acts transitively by left tensor product on the set of degree-three simples. Indeed, move an output in the support of one simple to an output in the support of another and use uniqueness. The same proof with rows gives right transitivity. There are $m/3$ such simples, counted by one column, so the left stabilizer $P_Y$ of each has order $3h$. Its elements are precisely the invertibles in $YY^*$, each once. This leaves $3-h$ degree-three constituents counted with multiplicity.

For each $i$ let $V_i$ be the unique nonlinear simple at $(i,i)$. Since $(N_{YY^*})_{ii}=3$, its multiplicity in $YY^*$ is $3-|P_Y\cap G_i|\ge3-h$. If $h=3$ this category has pointed adjoint. Otherwise all $V_i$ are a single self-dual object $V$, and all the nonlinear constituents of every $YY^*$ equal $V$. By right transitivity $Y=Vg$ for some $g$, so $YY^*=V^2$ and all $P_Y$ coincide with $P=P_V$. Thus the adjoint category is spanned by $P$ and $V$, since $PV=VP=V$ and $V^2=\sum_{g\in P}g+(3-h)V$ in the Grothendieck ring. Its dimension is $3h+9$. When $h=1$ or $2$, its dimension is respectively $12$ or $15$, so the categorical Burnside theorem gives solvability \cite[Theorem~1.6]{ENO}. A graded extension of it is WGT as well.
\end{proof}

\section{Bounds at arbitrary orbit index}\label{sec:arbitrary}
\begin{proposition}\label{prop:max-degree}
For an orbit of arbitrary index $q$, put
$\mathcal L=\langle B_i:i\in O\rangle$ and $b=\FPdim(\mathcal L)$.
If some simple $X$ of $\E$ has dimension $q$, then
\[
            b=q e,\qquad e\mid q.
\]
Every indecomposable component of $\N$ restricted to $\mathcal L$ has
$e$ simple objects. If the orbit algebra generates $\C$ and $q$ has at
most two distinct prime divisors, then $\C$ is WGT.
\end{proposition}
\begin{proof}
In \eqref{eq:matrix} each nonzero entry of $qN_X$ exhausts the
corresponding entry of the regular matrix. Thus $N_X$ is a zero-one
matrix with $q$ ones in every column and every row. At each point,
\[
 \dim\Hom_{\E}(X,XB_i)=\dim\End_{\N}(Xx_i)=q.
\]
Since $d_{B_i}=q$, it follows that $XB_i\simeq qX$. For every simple
constituent $W$ of $B_i$ we have $XW\simeq d_W X$. This property
passes to products, direct summands and duals, the last by rigidity
and equality of dimensions. Hence it holds for every $W\in\Irr(\mathcal L)$.
In particular $X^*X$ contains the regular object $R_{\mathcal L}$
of $\mathcal L$, since $[X^*X:W]=[XW:X]=d_W$.

On an indecomposable $\mathcal L$-component the restricted action
matrices retain their constant row and column sums. On a component
of size $e$, the regular matrix of $\mathcal L$ is therefore
$(b/e)J_e$, by the proof of Theorem~\ref{thm:matrix}. Its diagonal
entry is $q$, since every constituent of the internal end $B_i$
already lies in $\mathcal L$. Thus every component has the same size
$e=b/q$. Now $N_XN_{R_{\mathcal L}}=bN_X$ says that, on each
component, every entry in a given row of $N_X$ equals the average
of that row on the component. Its $q$ ones are consequently a union
of entire components, proving $e\mid q$.

Consequently $b$ divides $q^2$. If $q$ has at most two distinct prime divisors,
$\mathcal L$ is solvable by \cite[Theorem~1.6]{ENO} (with
$\mathcal L=\Vec$ if $q=1$). For a generating orbit
Proposition~\ref{prop:adjoint} now gives the conclusion.
\end{proof}

\begin{proposition}[Equality in the degree bound]\label{prop:saturated}
Suppose that an orbit of size $m$ tensor-generates $\C$, and put $q=D/m$.
If $\E$ contains a simple $X$ of degree $q$, then its adjoint subcategory has dimension $q^2$, its universal grading group has order $m/q$, and $X$ is the sole simple object in its homogeneous component. The stabilizer algebras $B_i$ of the orbit generate $\E_{\ad}$. For $q>1$ this is a proper fusion subcategory. In particular $\C$ is WGT whenever $q$ has at most two distinct prime divisors.

The same conclusions hold for a family of orbits of the same size $m$ whose orbit algebras jointly tensor-generate $\C$, using the stabilizer algebras of all the orbits in the family.
\end{proposition}
\begin{proof}
Consider the full additive subcategory $\mathcal T_X$ spanned by the simples $W$ for which $XW\simeq d_W X$. This condition amounts to $[XW:X]=d_W$. It is preserved by duality since $[XW:X]=[XW^*:X]$, and closure under products and summands follows from the definition. Hence $\mathcal T_X$ is a fusion subcategory.
For each such $W$, rigidity gives $W\subset X^*X$, so $\mathcal T_X\subset\E_{\ad}$.

The bound $d_X(N_X)_{ji}\le q$ in \eqref{eq:matrix} makes column $i$ a zero-one vector with $q$ ones. Therefore
\[
 q=\dim\End_{\N}(Xx_i)=\dim\Hom_{\E}(X^*X,B_i)=[XB_i:X].
\]
Since $d_{B_i}=q$, these copies exhaust $XB_i$. Every constituent of $B_i$ thus belongs to $\mathcal T_X$. Proposition~\ref{prop:adjoint} for the jointly generating family gives
\[
 \E_{\ad}\ \subset\ \langle B_i\rangle\ \subset\ \mathcal T_X\ \subset\ \E_{\ad}.
\]
If $Y$ is simple in the same universal grading component as $X$, then $X^*Y$ belongs to $\mathcal T_X$. The object $X(X^*Y)$ is isotypic of type $X$ and contains $Y$, so $Y\simeq X$. The component containing $X$ has dimension $q^2$. Every component of a faithful grading has the dimension of its neutral component \cite[Theorem~3.5.2]{EGNO}. Hence $\FPdim(\E_{\ad})=q^2$ and the number of components is $D/q^2=m/q$. When $q>1$ the component of $X$ cannot be neutral since the neutral component contains the unit. Finally, if the prime divisors of $q$ number at most two, $\E_{\ad}$ is solvable by \cite[Theorem~1.6]{ENO}, and its graded extension $\E$ is WGT. The assertion for $\C$ follows by Morita invariance.
\end{proof}

\begin{corollary}\label{cor:prime-max}
Suppose that an orbit has prime index $p$. The following are equivalent:
\begin{enumerate}
\item $\E$ is pointed or has a simple object of dimension $p$.
\item At least one point $i$ satisfies $|G_i|=p$.
\item Every simple object of $\E$ has dimension $1$ or $p$.
\end{enumerate}
Under these conditions $|G_j|=p$ at every point and $\C$ is
group-theoretical.
\end{corollary}
\begin{proof}
If $\E$ is pointed, the diagonal regular identity gives $|G_i|=p$
for every $i$. If a simple has dimension $p$, Proposition~\ref{prop:max-degree}
gives $\FPdim(\mathcal L)\in\{p,p^2\}$. The integral category
$\mathcal L$ is solvable and has the Frobenius property
\cite[Theorems~1.5--1.6]{ENO}. Every simple dimension divides $p^2$,
and the square of any nontrivial simple dimension is strictly less than
$p^2$. Thus $\mathcal L$ is pointed and again $|G_i|=p$ at every point.

For the implication from (2) to (3), fix such an $i$. Then
$B_i=\bigoplus_{g\in G_i}g$. For a simple $Y$, write $a_j=(N_Y)_{ij}$.
Rigidity and the description of $B_i$ give
\[
 \sum_j a_j^2=(N_{YY^*})_{ii}
   =\bigl|\{g\in G_i:gY\simeq Y\}\bigr|\ \in\{1,p\}.
\]
In the first case $d_Y=\sum_j a_j=1$. In the second,
$a_j\le p/d_Y$ by \eqref{eq:matrix}, so equality holds in
$\sum_j a_j^2\le(p/d_Y)\sum_j a_j=p$. Every nonzero $a_j$ is
therefore $p/d_Y$, whence $d_Y\mid p$. Condition (3) gives (1)
immediately. The prime case of Lemma~\ref{lem:prime} and the first
paragraph of the proof of Corollary~\ref{cor:gt3} give GT.
\end{proof}

\begin{theorem}\label{thm:second-degree}
Suppose an orbit of index $q\ge5$ has a simple of $\E$ of dimension
$q-1$. Then $q$ is a prime power, $G$ acts freely transitively on the
orbit, every simple degree is $1$ or $q-1$, and
\[
            \E_{\ad}\simeq\Rep(\mathbb F_q\rtimes\mathbb F_q^\times).
\]
Under this equivalence the restricted fiber functor is the ordinary
forgetful functor. In particular $\C$ is group-theoretical.
\end{theorem}
\begin{proof}
Write $k=q-1$. At an entry of a degree-$k$ simple the remaining
contribution to the regular matrix is one invertible. Every column
contains such an entry, so $G$ acts freely. Moving the output point
back to the input by an invertible gives, at each $i$, an internal end
$B_i=\one\oplus T_i$, where $T_i$ is self-dual of degree $k$. For a
noninvertible simple $Y$ of degree $d$, the squared norm of row $i$
of $N_Y$ is $1+[YY^*:T_i]$ and is at least its row sum $d$. Hence
\[
             d^2\ge 1+(d-1)k,\qquad d\ge k-1.
\]
At a pair of points in one $G$-orbit, one invertible leaves exactly
$k$ to be filled. Since $2(k-1)>k$ and a second invertible is
impossible, there is exactly one degree-$k$ simple there. Conversely
all degree-$k$ matrices are supported within the $G$-orbits. Thus the
simples of degrees one and $k$ span a fusion subcategory: their matrices
preserve the orbit blocks, and no other simple has any entry in these
blocks.

Fix $i$, and write $T=T_i$. Every degree-$k$ simple $Y$ is a right
translate $Tg$: choose a column in row $i$ of $N_Y$ with entry one,
and use $g$ carrying that column's point to $x_i$. This gives
$YY^*=T^2$. Row $i$ of $N_T$ has $k$ ones, so
$[T^2:T]=k-1$. The remaining dimension $k$ includes the unit and must
consist entirely of invertibles, each with multiplicity one. They form
the stabilizer $P$ of $T$ of order $k$, on both sides by self-duality.
Thus
\[
        T^2=\bigoplus_{h\in P}h\ \oplus\ (k-1)T .
\]

If $d_X=q$, the $q$ distinct constituents of $Xx_i$ give
$XB_i\simeq qX$, as in Proposition~\ref{prop:max-degree}. Hence
$XT\simeq kX$. Multiplying the displayed formula by $X$ on the left
then gives $Xh\simeq X$ for every $h\in P$. The rows of $N_X$ are
therefore constant on free $P$-orbits, contrary to $k\nmid q$. An
entry between two distinct $G$-orbits would now have to be filled to
$q$ with degrees $q-2$ and $q-1$ alone. Neither one term nor two terms
can do this, since $2(q-2)>q$. Thus $G$ is transitive, and all
noninvertibles have degree $k$.

It follows that $\mathcal L=\E_{\ad}=\langle P,T\rangle$ has precisely one
noninvertible simple, with the displayed near-group rule. Theorem~A.14(ii)
of Nikshych--Ostrik \cite{OstrikRankThree} shows that $P$ is cyclic.
The categorical classification of Etingof--Gelaki--Ostrik
\cite[Theorem~7.1]{EGO} realizes $\mathcal L$ as the category of
bimodules over a twisted group algebra of $P$ in $\Vec_\Gamma^\omega$, where
$\Gamma=N\rtimes P$, $|N|=q$, and $P$ acts freely on $N\setminus\{1\}$.
This action is transitive there,
so all nonidentity elements of $N$ have the same prime order $p$.
Cauchy's theorem makes $N$ a $p$-group. Its nontrivial center is
characteristic and hence equals $N$ by transitivity. Thus $N$ is elementary abelian.

The point algebra $B_i=\one\oplus T$ removes both possible twists.
Apply the marked internal-end dimension formula proved in
Lemma~\ref{lem:five-class}. After conjugating a subgroup $M\le\Gamma$,
it gives
\[
 q=[P:I]\,[M:I]t^2,\qquad I=P\cap M,
\]
where $t$ is an irreducible projective degree of $I$. Since $I$ is
cyclic, $t=1$. The factor $[P:I]$ divides both $q$ and $q-1$, so
$I=P$ and $M=\Gamma$. The cochain on $M$ trivializes $\omega$, and
$H^2(P,\CC^\times)=0$ removes the residual cocycle on $P$.
The marking is a character of $P$; it extends along $\Gamma\to P$
and can be absorbed without changing its internal end. Thus the pair
$(\mathcal L,B_i)$ is the category of $P$-equivariant $N$-graded
vector spaces with its regularly graded algebra $\CC[N]$.

By Lemma~\ref{lem:fiber}, a fiber functor on this category is specified
by $(M',\psi)$ with $PM'=\Gamma$ and $\psi$ nondegenerate on
$P\cap M'$. This intersection is cyclic, hence trivial. Therefore
$|M'|=q$, and uniqueness of the Sylow $p$-subgroup gives $M'=N$.
The fiber of $B_i$ is then the twisted group algebra $\CC_\psi[N]$.
On the other hand, evaluating the internal action $B_i x_i\to x_i$
at the original orbit algebra $B$ gives a character of its fiber,
since $x_i(B)$ is a line by Proposition~\ref{prop:points}.
A character $\lambda$ of $\CC_\psi[N]$ is nonzero on every basis
unit $u_n$, and
\[
 \psi(n,m)=\frac{\lambda(u_n)\lambda(u_m)}{\lambda(u_{nm})}.
\]
Thus $\psi$ is a coboundary and the given fiber functor is ordinary.
Fourier duality identifies the resulting category with
$\Rep(\widehat N\rtimes P)$. The cyclic group $P$ acts irreducibly
on $\widehat N$ and has order $q-1$, identifying this group with the
affine group of $\mathbb F_q$. Apply Lemma~\ref{lem:fiber-neutral}
to the universal grading to conclude.
\end{proof}

\begin{proposition}[Morita reduction along an orbit]\label{prop:module-descent}
Let $\mathcal L\subseteq\E$ contain the point algebras $B_i$ of an orbit $O$. Suppose that the indecomposable summands of $\N|_{\mathcal L}$ are equivalent to one another as $\mathcal L$-module categories. Fix $i$ and put $B=B_i$. Then
\[
 \bigl(\Bimod_{\E}(B)\bigr)_{\ad}
       =\bigl(\Bimod_{\mathcal L}(B)\bigr)_{\ad}.
\]
In particular WGT of $\mathcal L$ implies WGT of $\C$.
\end{proposition}
\begin{proof}
Identify $\N$ with $\Mod_{\E}(B)$ using $x_i$ as generator. Under this equivalence $x_i$ corresponds to $B$, and $x_j$ to $[x_i,x_j]$, of dimension $q$ in $\E$. The $\mathcal L$-summand of $x_i$ is $\Mod_{\mathcal L}(B)$ since its internal end is $B$. Put $\mathcal L'=\Bimod_{\mathcal L}(B)$ and $\E'=\Bimod_{\E}(B)$. A left $B$-module in $\N$ is an object of $\E'$. Forming left $B$-modules in the individual $\mathcal L$-summands therefore decomposes $\E'$ into $\mathcal L'$-module categories. Each of them is equivalent to the regular $\mathcal L'$-module: an $\mathcal L$-module equivalence from $\Mod_{\mathcal L}(B)$ to the summand transports left $B$-actions and commutes with the relative tensor product by a $B$-bimodule in $\mathcal L$.
    
In each summand transport the regular $B$-bimodule through such an equivalence. As a right $B$-module it is a single point, the image of the simple $B$. Its dimension in $\E'$ is consequently $q/d_B=1$ by \cite[Exercise~7.16.9(i)]{EGNO}. Denote this invertible bimodule by $g$. The simples of its $\mathcal L'$-summand have the form $Wg$ with $W$ simple in $\mathcal L'$. Since $(Wg)(Wg)^*=WW^*$, the claimed equality of adjoint subcategories follows. The WGT assertion follows by Morita invariance, closure under fusion subcategories and extensions.
\end{proof}

\begin{corollary}\label{cor:prime-two-all}
If an orbit has prime index and $\E$ contains a simple of degree two, then $\C$ is group-theoretical.
\end{corollary}
\begin{proof}
The indices at most five are covered by Corollary~\ref{cor:gt3} and Theorem~\ref{thm:five}. Let $p\ge7$. If some stabilizer is pointed, Corollary~\ref{cor:prime-max} applies. Otherwise $G$ acts freely. For a degree-two simple $X$, the argument of Corollary~\ref{cor:prime-two} puts all $B_i$ in $\langle XX^*\rangle=\Rep(P)$ with its ordinary fiber functor, where $P$ is a nonabelian finite subgroup of $\mathrm{PSL}_2(\CC)$. The matrix summands of the separable algebra $B_i$ are permuted transitively by $P$ since $B_i$ is connected. Their common size $a$ satisfies $a^2\mid p$, hence $a=1$. Thus $B_i$ is the function algebra of a transitive $P$-set of size $p$. The polyhedral groups have order divisible only by $2,3,5$, so $P$ is dihedral. Its cyclic rotation subgroup is transitive because its index is two and $p$ is odd. Its image on the $p$ points is therefore cyclic of order $p$, and a reflection acts by inversion. It follows that $\langle B_i\rangle=\Rep(D_{2p})$ with its ordinary fiber functor. Each of these nonpointed subcategories contains every $B_j$ by Proposition~\ref{prop:hereditary-index}, so they coincide; call the common subcategory $\mathcal L$.

In $\mathcal L$ each $B_j$ is the function algebra of a transitive $D_{2p}$-set of size $p$. Its stabilizer is a reflection subgroup and these are all conjugate. The $B_j$ are therefore isomorphic in $\mathcal L$. Apply Proposition~\ref{prop:module-descent}, writing $B=B_i$ and $\mathcal L'=\Bimod_{\mathcal L}(B)$. Its simples are parametrized by a double coset of a reflection subgroup $C_2$ in $D_{2p}$ and an irreducible representation of the corresponding intersection of conjugates. The identity double coset gives two invertibles, and all other double cosets have trivial intersection and give simples of degree two. The exact factorization $D_{2p}=C_2 C_p$ gives $\mathcal L'$ a fiber functor by Lemma~\ref{lem:fiber}. The classification of semisimple Hopf algebras of dimension $2p$ now gives $\mathcal L'\simeq\Rep(D_{2p})$ \cite{Masuoka2p}. Its adjoint subcategory is itself, since $D_{2p}$ has trivial center. Consequently $\mathcal L'$ is the neutral component of the universal grading of $\E'=\Bimod_\E(B)$, and the proof of Proposition~\ref{prop:module-descent} supplies an invertible object in every component.

Let $s$ be the unique nonidentity invertible in $\mathcal L'$. Conjugation by any invertible of $\E'$ preserves the neutral component and hence preserves $P_0=\one\oplus s=C(D_{2p}/C_p)$ as an algebra up to isomorphism. The neutral $P_0$-bimodule category in $\mathcal L'$ is pointed: both double cosets of the normal abelian subgroup $C_p$ have stabilizer $C_p$, and the simples supported there all have dimension one. An algebra isomorphism $gP_0g^{-1}\simeq P_0$ gives an invertible $P_0$-bimodule $P_0g$ in the component of $g$. Translating each component by one of these bimodules shows that $\Bimod_{\E'}(P_0)$ is pointed. This gives GT by Morita equivalence.
\end{proof}

\section{Index four and the adjoint subcategory}
\label{sec:indexfour}

Retain the notation $G=\operatorname{Inv}(\E)$ and write $g=|G|$.
All matrices below concern the chosen connected summand. Their columns
are indexed by source points, so that $N_XN_Y=N_{X\otimes Y}$.
The regular object gives the entrywise identity
\[
                  \sum_{X\in\operatorname{Irr}(\E)} d_XN_X=4J ,
\]
where $J$ is the all-ones matrix. For a simple object $X$,
$N_{X^*}=N_X^{\mathsf t}$ and every column and row sums to $d_X$.

\begin{theorem}\label{thm:fourthree}
Suppose $D/m=4$ and $\E$ has a simple object of dimension three.
Then $\C$ is weakly group-theoretical. More precisely,
$\E_{\mathrm{ad}}$ is contained in a fusion subcategory with
Frobenius--Perron dimension $12$ and the fusion rules of
$\operatorname{Rep}(A_4)$.
\end{theorem}

\begin{proof}
The stabilizer $G_i$ of $x_i$ contributes exactly $|G_i|$ to every
entry in column $i$ whose row belongs to $Gx_i$, and zero elsewhere.
A positive entry of a degree-three simple contributes three. The
remaining one must come from an invertible object. Such an entry
exists in every column, so $|G_i|=1$ for every $i$. On each $G$-orbit the residual contribution at any pair of points is therefore
three. It comes from a unique degree-three simple, with multiplicity
one. Conversely all degree-three matrices are supported within
the $G$-orbits. The other noninvertible simples, of degrees two
and four, are supported between distinct $G$-orbits.
Consequently the simples of degrees one and three span a fusion
subcategory $\mathcal L$: objects with matrices supported within
the $G$-orbit blocks are closed under tensor products,
summands and duals.

Every $G$-orbit has size $g$. Summing the regular identity for
$\mathcal L$ over the rows of any one column gives
$\operatorname{FPdim}(\mathcal L)=4g$, so there are $g/3$ simples
of degree three. For such a simple $Y$, let
$G[Y]=\{h\in G:hY\simeq Y\}$. Each of these invertibles occurs once
in $YY^*$, by rigidity, and these are all its invertible summands.
Thus $|G[Y]|\equiv 0\pmod{3}$, since the other possible degrees in
$YY^*$ are three. The free action of $G[Y]$ preserves the three
points in any column of $N_Y$, so $|G[Y]|=3$. Thus left
multiplication by $G$ acts transitively on the degree-three simples.
Duality gives the same conclusion for right multiplication. A
left stabilizer is invariant under right translation of the object.
It follows that all the left stabilizers are a single normal
subgroup $P$ of order three. Taking duals shows that all right
stabilizers are also $P$.

The equalities $hY\simeq Y\simeq Yh$ for $h\in P$ show that
$N_Y$ is constant on each pair of $P$-orbits. Its entries are zero
or one and its row and column sums are three, so it permutes the
$P$-orbits by all-ones $3\times3$ blocks. In particular, if
$S=\sum_{h\in P}N_h$, then $N_YN_Y^{\mathsf t}=3S$.
The invertible part of $YY^*$ accounts for $S$. The remaining
two degree-three summands, counted with multiplicity, have support
within the $P$-orbits. Each such summand has positive diagonal at
every point: on each orbit its block must be the all-ones matrix.
At a fixed diagonal entry there is only one possible degree-three
simple. We conclude that a single self-dual simple $T$ satisfies
\[
               YY^*\simeq \bigoplus_{h\in P}h\ \oplus\ 2T
               \qquad(d_Y=3).
\]
It is independent of $Y$, since the diagonal determines it. In
particular $T^2\simeq\bigoplus_{h\in P}h\oplus 2T$. Thus $P$ and
$T$ span the asserted subcategory of dimension $3+9=12$.

The internal end $B_i$ is $\mathbf1\oplus T$ at every point, by the
diagonal entries. If $X$ has degree four, $Xx_i$ has four distinct
simple summands. Adjunction gives
\[
  4=\dim\operatorname{End}_{\N}(Xx_i)
   =\dim\operatorname{Hom}_{\E}(X,X\otimes B_i).
\]
It follows that $XT\simeq 3X$. If $X$ has degree two and $Xx_i$
has a summand of multiplicity two for some $i$, the same computation
again gives $XT\simeq 3X$. Either circumstance is impossible.
Indeed $XT^2\simeq9X$ then forces $Xh\simeq X$ for every $h\in P$.
Every row of $N_X$ is consequently constant on free $P$-orbits,
so its sum $d_X$ is divisible by three.

Hence there are no degree-four simples, and for every degree-two
simple $X$, the object $Xx_i$ has two distinct simple summands.
The displayed adjunction now gives
$\dim\operatorname{Hom}_{\E}(X,XT)=1$. By rigidity and dimensions,
$X^*X\simeq\mathbf1\oplus T$. These decompositions place every
adjoint generator inside the dimension-$12$ subcategory above.
That subcategory is solvable by the categorical Burnside theorem
\cite[Theorem~1.6]{ENO}; weak group-theoreticity passes to fusion
subcategories and to extensions \cite[Proposition~4.1]{ENO}.
Apply these facts to the universal grading of $\E$ and then pass
to $\C$ by reversal and Morita equivalence.
\end{proof}

\paragraph{A reduction at a common involution.}
Suppose the pointed stabilizers $G_i$ have an involution $s$ in
common. The algebra $A=\mathbf1\oplus s$ with group multiplication
exists in $\E$, since its pointed subcategory has the ordinary
fiber functor. More generally one may use the multiplication
obtained by restricting an internal end $B_i$ to the stabilizer.
Pass to the Morita dual $\mathcal D={}_A\E_A$, acting on
$\mathcal P={}_A\N$. This module category is indecomposable by
Morita equivalence. A left $A$-module in $\N$ is an object with an
action of $s$ satisfying the cyclic relation. Since $s$ fixes each
simple, there are two simple lifts of every $x_i$, each with
underlying object $x_i$. Indeed, on the $x_i$-isotypic component
one can rescale a chosen isomorphism $sx_i\simeq x_i$ to square to
the identity, leaving an ordinary involution on the multiplicity
space. Thus $\mathcal P$ has rank $2m$ and constant
Frobenius--Perron weights. To see constancy directly, let $R$ be
the regular object of $\E$. The $A$-bimodule $A\otimes R\otimes A$
acts, after forgetting the left module structure, by
$M\mapsto A\otimes R\otimes M$. Hence the all-ones row is a
positive left eigenvector of its action matrix. This matrix
contains the action of every simple bimodule, since every bimodule
is a summand of the free bimodule on its underlying object.
Indecomposability and Perron--Frobenius uniqueness identify the
all-ones vector with the module dimension vector.

The new ratio is $D/(2m)=2$. Constancy of the module dimension vector and duality give all row and column sums equal to the simple Frobenius--Perron dimension. These dimensions are therefore positive integers. The proof of Theorem~\ref{thm:matrix} gives the regular identity with constant entry two. The resulting category is pointed or satisfies the abstract prime lemma (Lemma~\ref{lem:prime}, $p=2$), so it is WGT even if it has no fiber functor. Morita invariance gives WGT before the reduction.

\begin{theorem}\label{thm:fourfull}
If $D/m=4$, then $\C$ is weakly group-theoretical.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:fourthree} handles the case of a degree-three
simple. The degree-at-most-two theorem handles the case with no
degree-four simple either. We may assume the degrees belong to
$\{1,2,4\}$ and fix a degree-four simple $X$. Its action has four
distinct successors at every point. Hence
\[
 \dim\operatorname{Hom}_{\E}(X,XB_i)=4 .
\]
Since $d_{B_i}=4$, this means $XB_i\simeq4X$. In particular, for
every simple constituent $W$ of $B_i$, $XW\simeq d_W X$.
At each point $|G_i|$ is two or four, by parity of its diagonal
entry in the regular identity. Accordingly $B_i$ is the sum of
four invertibles or of two invertibles and one degree-two simple,
all with multiplicity one.

By Proposition~\ref{prop:max-degree}, the category $\mathcal L$
generated by the $B_i$ has dimension $b=4e$, and all its components on
the points have size $e\in\{1,2,4\}$. Moreover the regular object
$R_{\mathcal L}$ is a summand of $X^*X$ for every simple $X$ of
dimension four.
If $e=1$, every $G_i$ is contained in $\mathcal L$ and fixes all
points. The common-involution reduction applies.

Suppose $e=2$, so $b=8$. Denote the fiber functor on $\E$ by $F$.
Let $Q$ be the $\mathcal L$-isotypic part of the internal matrix
algebra $X^*X$. It is closed under multiplication. To see that it is
separable, consider the right $\mathcal L$-module category generated
by $X$ under right tensor product in $\E$. It has just one simple
object, since $XW\simeq d_W X$ for every $W\in\Irr(\mathcal L)$.
The algebra representing $W\mapsto\Hom_{\E}(XW,X)$ on $\mathcal L$
is precisely $Q$, with composition as multiplication. Thus $Q$ is an
internal end in a semisimple indecomposable module category. Its
bimodule category is the corresponding dual fusion category, so $Q$
is separable by \cite[Proposition~2.7]{DMNO}. In particular $F(Q)$
is a semisimple algebra of dimension eight, embedded in
$M_4(\CC)$ or its opposite. Of the three semisimple algebras of this
dimension, only $M_2(\CC)\oplus M_2(\CC)$ has a faithful module of
dimension four: the minimal faithful dimensions for $\CC^8$ and
$M_2(\CC)\oplus\CC^4$ are eight and six, respectively.

Each $F(B_i)$ is $\mathbb C^4$. Indeed $B_i$ is separable by \cite[Proposition~2.7]{DMNO}, so its fiber is
semisimple, and it has a character. Apply the module functor
$\N\to\mathrm{Vec}$ given by evaluation on the orbit algebra $B$ to the
evaluation $B_i x_i\to x_i$, using that $x_i$ has one-dimensional
image. We claim that $B_i$ embeds as an algebra object in $Q$.
Under $\N\simeq\E_{B_i}$, the free module $XB_i$ has four distinct
simple summands because $Xx_i$ does. Its underlying object is $4X$,
so each summand has underlying object $X$. Choose one, giving
a right $B_i$-action on $X$ and hence an algebra map $B_i\to X^*X$
with image in $Q$. The map is injective. Its kernel is a right ideal of $B_i$ in $\E$, whereas the regular right module $B_i$ is simple since $\End_{B_i}(B_i)=\Hom(\one,B_i)=\CC$ and the module category is semisimple.

In $F(Q)$ each image is a maximal commutative subalgebra. Indeed
four distinct, nonzero mutually annihilating idempotents cannot
be refined in $M_2\oplus M_2$. Consequently all the images contain
the two-dimensional center of $F(Q)$. Their intersection $T$ is an
equivariant unital subalgebra of dimension at least two. It is
commutative and semisimple, as a subalgebra of $\mathbb C^4$, and
is connected because $X$ is simple. If the $G_i$ have no nontrivial
element in common, the only invertible constituent of $T$ is the
unit. The list of possible constituents of each $B_i$ then forces
$T=\mathbf1\oplus U$ for a simple $U$ of degree two. This gives a
connected three-dimensional commutative semisimple algebra in
$\mathcal L$. Such an algebra cannot occur when
$\operatorname{FPdim}(\mathcal L)=8$. Indeed $T$ is a connected algebra with split three-point fiber.
By \cite[Theorem~3.8]{Bichon} its finite-set Frobenius maps are
equivariant, in particular $T$ is separable. The proofs of
Proposition~\ref{prop:points} and Theorem~\ref{thm:matrix} apply
inside $\mathcal L$ irrespective of whether $T$ generates it. They
give $3\mid8$. Thus there is a
common nontrivial element of the $G_i$. Its order is a power of
two, so there is a common involution, and the reduction applies.

It remains to consider $e=4$. Now $b=16$, so every degree-four
adjoint $X^*X$ equals $R_{\mathcal L}$. Write $\mathcal H$ for
the subcategory generated by $\mathcal L$ and $G$.
It is a group extension of $\mathcal L$: conjugation by $h\in G$
sends $B_i$ to the internal end at $hx_i$, hence normalizes
$\mathcal L$. Thus the subcategories $h\mathcal L$ have disjoint
simple supports indexed by $G/\operatorname{Inv}(\mathcal L)$
and multiply according to that group. Indeed a common simple in
$h\mathcal L$ and $k\mathcal L$ implies
$k^{-1}h\in\mathcal L$ by rigidity. As $\mathcal L$ has dimension
$16$, it is solvable by \cite[Theorem~1.6]{ENO}, and $\mathcal H$
is weakly group-theoretical by \cite[Proposition~4.1]{ENO}.

For a degree-two simple $Y$, the product $Y^*Y$ either consists
of four invertibles or is $\mathbf1\oplus f\oplus Z$, with $f$ the
nonidentity element of the right stabilizer of $Y$ and $d_Z=2$.
This follows from dimensions and multiplicity one for invertible
constituents. If $Z\notin\mathcal L$, then at each point
\[
  2\ \le\ \dim\operatorname{End}_{\N}(Yx_i)
    =\dim\operatorname{Hom}_{\E}(Y^*Y,B_i)
    =1+\boldsymbol{1}_{\{f\in G_i\}} .
\]
Hence $f$ is a common involution. Otherwise $Y^*Y$ belongs to
$\mathcal H$. Thus in the absence of a common involution every
adjoint generator belongs to $\mathcal H$. Closure under fusion
subcategories and extensions applies to $\E_{\mathrm{ad}}$ and
its universal grading, and Morita invariance gives the conclusion.
\end{proof}

\section{Stabilizer algebras at index five}\label{sec:five}
For a simple $Z\in\E$, duality gives the identity
\begin{equation}\label{eq:squares}
 \sum_j(N_Z)_{ij}^2=(N_{ZZ^*})_{ii}
       =\sum_W[ZZ^*:W]\,[B_i:W].
\end{equation}
By Proposition~\ref{prop:hereditary-index}, the dimension of the part of $B_i$ in any fusion subcategory divides $q$. For the pointed subcategory this dimension is $|G_i|$.
 
\begin{theorem}\label{thm:five}
If $q=5$, then $\C$ is group-theoretical and precisely one of the following holds.
\begin{enumerate}
\item[\textup{(P)}] Each $B_i$ is the sum of its five invertible constituents and the simple degrees of $\E$ belong to $\{1,5\}$.
\item[\textup{(D)}] $G$ acts simply transitively on the points. There are two self-dual simples $U,U'$ of degree two with $B_i=\one\oplus U\oplus U'$ for all $i$. The simples of $\E$ are the objects $g,Ug,U'g$, for $g\in G$, and $\E_{\ad}\simeq\Rep(D_{10})$.
\item[\textup{(T)}] $G$ acts simply transitively on the points. There is a self-dual simple $T$ of degree four with $B_i=\one\oplus T$ for all $i$. The simples of $\E$ are the objects $g,Tg$, for $g\in G$, and $\E_{\ad}\simeq\Rep(C_5\rtimes C_4)$ for the faithful action.
\end{enumerate}
\end{theorem}
\begin{proof}
We have $|G_i|=1$ or $5$. Corollary~\ref{cor:prime-max} gives \textup{(P)} and group-theoreticity if any stabilizer has order five or any simple has degree five. Otherwise $G$ acts freely and each $B_i$ consists of the unit and either one degree-four constituent or two degree-two constituents counted with multiplicity.

A degree-four constituent now gives \textup{(T)} by Theorem~\ref{thm:second-degree}. In the notation of its proof every degree-four simple is $Tg$. Each point constituent $T_j$ is self-dual, so $T_j^2=T_jT_j^*=T^2$. Since $T_j$ occurs three times in $T_j^2$, the fusion rule there gives $T_j=T$.

It remains to treat the case where each $B_i$ has two degree-two constituents. They are distinct. Otherwise for a degree-two simple $Z$ the right side of \eqref{eq:squares} at that point would be odd, whereas any row of sum two has even squared norm. For each such $Z$ and every $i$ the right side is now at most two by $d_{ZZ^*}=4$. Thus every row has two ones and $ZZ^*$ contains exactly one of the two constituents of $B_i$. We obtain
\[
 ZZ^*=\one+s_Z+W_Z
\]
where $s_Z$ is the unique nonidentity invertible fixing $Z$, and $W_Z$ is a self-dual degree-two simple occurring in every $B_i$.

Choose such a common constituent $U=W_Z$, and write $U^2=\one+s+U'$. If $U'=U$, the subcategory generated by $U$ has just the simples $\one,s,U$, since $sU=Us=U$ and $s^2=\one$. Its part of $B_i$ is then $\one\oplus U$, of dimension three, contradicting Proposition~\ref{prop:hereditary-index}. Thus $U'$ is a different self-dual common constituent. It follows that $B_i=\one\oplus U\oplus U'$ for all $i$. The same argument applied to $U'$ gives $(U')^2=\one+s'+U$. Since $sU=U$ we have $sU^2=U^2$, hence $sU'=U'$ and $s'=s$. Reciprocity gives $UU'=U'U=U+U'$. These four simples therefore form a subcategory $\mathcal L$ of dimension ten. The dimension-$2p$ classification of semisimple Hopf algebras \cite{Masuoka2p} identifies it, with its fiber functor, with $\Rep(D_{10})$.

The involution $s$ acts freely, and $sU=U$, $sU'=U'$ show that $Ux_i=U'x_i=x_i\oplus sx_i$. Thus the entry $(gx_i,x_i)$ is filled by $g,Ug,U'g$. A degree-four simple would require an invertible at each of its entries, so no such simple occurs. If there were two $G$-orbits, an entry between them would require degrees two and three. For such a degree-three $Y$, its matrix has three ones in each row. Equation~\eqref{eq:squares} gives $[YY^*:U]+[YY^*:U']=2$, so rows $si$ and $i$ of $N_Y$ have at least two columns in common, using $(N_U)_{si,i}=(N_{U'})_{si,i}=1$. Since row $si$ of $N_Y$ is row $i$ of $N_{sY}$, a common column would receive weight six unless $sY=Y$. In the latter case the free involution $s$ preserves the three-element support of every column, also impossible. Hence $G$ is transitive. Its translates exhaust all the simples as asserted, and $UU^*$ and $U'(U')^*$ generate $\mathcal L=\E_{\ad}$.

Finally, the equivalence of $\mathcal L$ with $\Rep(D_{10})$ above identifies their fiber functors. Apply Lemma~\ref{lem:fiber-neutral} to the universal grading to obtain GT for $\E$ and hence for $\C$ in \textup{(D)}.
\end{proof}

A transitive permutation representation of a finite group with a point stabilizer of order five realizes \textup{(P)}. The cyclic-subgroup gradings of the dihedral group $D_{10}$ and of $C_5\rtimes C_4$ described in Section~\ref{sec:examples} realize \textup{(D)} and \textup{(T)}, respectively.

\section{Stabilizer algebras at index six}\label{sec:six}

Fix an orbit of size $m$ with $D/m=6$. We use the group $G=\Inv(\E)$ and its action on the point functors. The constant regular matrix and the decomposition of the internal end $B_i=[x_i,x_i]$ give the following reductions.
 
\begin{lemma}\label{lem:abstract}
Let $\D$ be an integral fusion category acting indecomposably on a semisimple module category, with matrices satisfying \eqref{eq:matrix} with constant $r\le3$. Then $\D$ is weakly group-theoretical.
\end{lemma}
\begin{proof}
For $r=1$ the category is pointed, and for $r=2$ this is Lemma~\ref{lem:prime}. Let $r=3$. The first two paragraphs of the proof of Theorem~\ref{thm:three} use only the matrices, and show that the degrees two and three do not coexist. If there is no simple object of degree two, Lemma~\ref{lem:prime} applies with $p=3$. Otherwise, as shown there, the group $G$ of invertible objects acts freely, and every entry inside an orbit of $G$ consists of an invertible and of a simple object of degree two. An entry between two orbits would need a simple object of degree three, so $G$ is transitive. Let $V$ be the simple object of degree two at the entry $(i,i)$, which is self-dual. Its row $i$ consists of two ones, so \eqref{eq:squares} gives $2=1+[V^2:V]$, and $V^2\simeq\one\oplus s\oplus V$ with $s$ invertible. As in the proof of Corollary~\ref{cor:gt3}, every simple object $Y$ of degree two is a right translate $Vg$, so $YY^*\simeq V^2$. Thus $\D_{\ad}$ is the category with simple objects $\one,s,V$, of dimension $6$, which is solvable by \cite[Theorem~1.6]{ENO}, and $\D$ is WGT by \cite[Proposition~4.1]{ENO}.
\end{proof}

The reduction at a common involution of Section~\ref{sec:indexfour} extends as follows.

\begin{proposition}[Reduction]\label{prop:reduction}
Let $p$ be a prime, and suppose that an element $g\in G$ of order $p$ fixes every point of $O$. Then $\E$ is Morita equivalent to an integral fusion category acting indecomposably on a semisimple module category of rank $pm$, with matrices satisfying \eqref{eq:matrix} with constant $q/p$. In particular $\C$ is weakly group-theoretical when $q\le3p$.
\end{proposition}
\begin{proof}
The algebra $A=\bigoplus_{k<p}g^k$ with group multiplication exists in $\E$, since the pointed subcategory of $\E$ has the ordinary fiber functor. Let $\D={}_A\E_A$, acting on $\mathcal P={}_A\N$. A left $A$-module in $\N$ is an object with an action of $g$ satisfying the cyclic relation. Since $g$ fixes each simple, on the $x_i$-isotypic component one can rescale a chosen isomorphism $gx_i\simeq x_i$ so that its $p$-th power is the identity, leaving an operator of order $p$ on the multiplicity space. Thus every $x_i$ has $p$ simple lifts, each with underlying object $x_i$, and $\mathcal P$ has rank $pm$. The rest of the common-involution argument in Section~\ref{sec:indexfour} applies: the module dimension vector is constant, the simple objects of $\D$ have integer dimensions, and the regular identity holds with constant $D/(pm)=q/p$. The last assertion follows from Lemma~\ref{lem:abstract} and Morita invariance.
\end{proof}

At index six this applies to $p=2$ and to $p=3$, the constant $q/p$ being an integer. Any nontrivial kernel contains an element of prime order $p$, and $p$ divides six by Proposition~\ref{prop:reduction}. Thus we obtain the following statement.

\begin{theorem}\label{thm:six-kernel}
If $D/m=6$ and $G$ does not act faithfully on $O$, then $\C$ is weakly group-theoretical.
\end{theorem}

We will use the following observation about subalgebras of $B_i$. Its fiber is a semisimple algebra, since $B_i$ is separable. In the pivotal structure induced by the ordinary fiber functor, the regular trace pairing of $B_i$ is a morphism, and its fiber is the nondegenerate form $(a,b)\mapsto\operatorname{Tr}(L_{ab})$. Here $L_c$ denotes left multiplication by $c$. If $B_i=\one\oplus Z\oplus Y$ with $Z,Y$ distinct self-dual simples, this form is nondegenerate on each summand by Schur's lemma. Hence, if $P=\one\oplus Y$ is closed under multiplication, its fiber is semisimple: every element $a$ of its Jacobson radical satisfies $ab$ nilpotent for all $b\in F(P)$, and the restricted trace pairing therefore annihilates $a$. Such a subalgebra $P$ is separable in $\E$. Indeed the inverse of its own regular trace pairing gives an invariant separability element: on each matrix block $M_d(\CC)$ it is $d^{-1}\sum_{r,t}e_{rt}\otimes e_{tr}$. Since $P$ is connected, $B_i$ as a $P$-bimodule has Frobenius--Perron dimension $d_{B_i}/d_P$ in the fusion category of $P$-bimodules \cite[Exercise~7.16.9(i)]{EGNO}. In particular $d_P$ divides $d_{B_i}$. The same argument applies to $\one\oplus Z$.

\begin{proposition}[Stabilizers at index six]\label{prop:six-types}
Suppose $D/m=6$. For every point $i$ exactly one of the following holds.
\begin{enumerate}
\item $|G_i|=6$ and $B_i=\bigoplus_{g\in G_i}g$.
\item $|G_i|=3$ and $B_i=\bigoplus_{g\in G_i}g\oplus Y$, with $Y$ self-dual of degree three, and $gY\simeq Y\simeq Yg$ for $g\in G_i$. Either $Y^2$ does not contain $Y$, or $Y^2\simeq\bigoplus_{g\in G_i}g\oplus2Y$.
\item $|G_i|=2$ and $B_i=\one\oplus s\oplus X$ with $X$ of degree four, or $B_i=\one\oplus s\oplus Z\oplus Z'$ with $Z\not\simeq Z'$ of degree two, or $B_i=\one\oplus s\oplus2Z$ with $Z$ of degree two. In the last case $Z^2\simeq\one\oplus s\oplus Z$, and $Zx_i\simeq2x_i$.
\item $|G_i|=1$ and $B_i=\one\oplus Z\oplus Y$, with $Z$ of degree two and $Y$ of degree three. Moreover $Z^2\simeq\one\oplus s\oplus Z$ with $s$ invertible, and $Zx_i\simeq x_i\oplus sx_i$.
\end{enumerate}
In particular $B_i$ has a subalgebra of dimension two or three, namely $\bigoplus_{g\in G_i}g$ or one of its subalgebras in the first three cases, and $\one\oplus Z$ in the last case.
\end{proposition}
\begin{proof}
The diagonal entry of the regular matrix is $6=|G_i|+\sum_Wd_W[B_i:W]$, the sum being over the simple objects of degree at least two. Thus $|G_i|\ne5$, and the possibilities are those of the statement, together with $|G_i|=4$ and $B_i=\bigoplus_{g\in G_i}g\oplus Z$ with $d_Z=2$, and $|G_i|=1$ and $B_i=\one\oplus T$ with $d_T=5$. We will use the following remark: if $W$ is the only simple object of its degree in $B_i$, and has multiplicity one, then $gW\simeq W\simeq Wg$ for $g\in G_i$, since $gW$ and $Wg$ have the same entry at $(i,i)$ as $W$. Moreover $W$ is self-dual.

Suppose $|G_i|=4$. Then $ZZ^*$ contains the four elements of $G_i$, so the right side of \eqref{eq:squares} is at least $4$. But the row $i$ of $N_Z$ has sum two and contains $(N_Z)_{ii}=1$, so the left side is $2$.

The possibility $B_i=\one\oplus T$ is excluded by Theorem~\ref{thm:second-degree}, since six is not a prime power.

In case (2) the remark applies to $Y$, and \eqref{eq:squares} reads $r=3+[Y^2:Y]$, where $r$ is $3$ or $5$, according to whether the row $i$ of $N_Y$ is $(1,1,1)$ or $(1,2)$. In the last case of (3) we have $(N_Z)_{ii}=2$, so \eqref{eq:squares} reads $4=1+[ZZ^*:s]+2[ZZ^*:Z]$, and $Z$ is self-dual, as $B_i$ is, which gives $Z^2\simeq\one\oplus s\oplus Z$.

In case (4) the remark applies to $Z$ and to $Y$. The row $i$ of $N_Z$ is $(1,1)$, so \eqref{eq:squares} reads $2=1+[Z^2:Z]+[Z^2:Y]$, and either $Z^2\simeq\one\oplus s\oplus Z$ with $s$ invertible, or $Z^2\simeq\one\oplus Y$. In the latter alternative put $\mathcal D=\langle ZZ^*\rangle=\langle Y\rangle$. The Bichon--Natale theorem for a two-dimensional simple identifies $\mathcal D$ with $\Rep(P)$ for a finite subgroup $P\subset\mathrm{PSL}_2(\CC)$ \cite[Theorem~1.1]{BNbinary}. If $Z\notin\mathcal D$, the restricted internal end at $x_i$ has dimension $1+d_Y=4$, contradicting Proposition~\ref{prop:hereditary-index}. Thus $Z$ is in $\Rep(P)$. The cyclic and dihedral groups have no three-dimensional irreducible, and $A_4,A_5$ have no two-dimensional irreducible. The unique two-dimensional simple of $\Rep(S_4)$ factors through $S_3$ and its square has constituents of dimensions $1,1,2$. This excludes $Z^2=\one\oplus Y$ in every case. In the remaining alternative $\one\oplus Z$ is closed under multiplication since $Z^2$ has no $Y$-constituent. Finally $sZ\simeq Z$, so $s$ permutes the two points of $Zx_i$, and $sx_i\ne x_i$ since $|G_i|=1$. Thus $Zx_i\simeq x_i\oplus sx_i$.
\end{proof}

All the cases occur. The first one is that of a classical group, and the others occur for instance for the dual of a finite group $\Gamma$ and an orbit given by an abelian subgroup $\Lambda$ of index six, where $B_i$ is the permutation representation of $\Gamma$ on $\Gamma/\Lambda$: we obtain (2) for $(\Gamma,\Lambda)=(A_4,C_2)$, the middle case of (3) for $(D_{12},C_2)$ with $C_2$ not central, the last case of (3) for $(S_3,1)$, and (4) for $(S_4,C_4)$. The twist $S_4^\tau$ acting on four points has index six as well. Its algebras $B_i$ are of the first kind in (3), its group $G$ is the dihedral group of order eight acting faithfully on the four points, and its stabilizers $G_i$ have no common nonidentity element, so that Theorem~\ref{thm:six-kernel} does not apply to it.

\subsection{A point with trivial stabilizer}
Call $i$ free when $G_i=1$. A single free point determines the fusion rules of the subcategory generated by all the stabilizer algebras.

\begin{proposition}\label{prop:six-free}
Suppose $q=6$ and some point is free. There are an involution $s$ and simples $Z,Y$ of degrees two and three such that the $B_i$ generate a subcategory $\mathcal L$ with the fusion rules of $\Rep(S_4)$, on $\one,s,Z,Y,sY$. At a free point $i$,
\[
 B_i=\one\oplus Z\oplus Y_i,\qquad Y_i\in\{Y,sY\};
\]
at every nonfree point $B_i=\one\oplus s\oplus2Z$. At $(gi,i)$ for free $i$, the regular matrix consists of $g,gZ,gY_i$. The two points of $Y_ix_i$ other than $x_i$ lie outside $Gx_i$.
\end{proposition}
\begin{proof}
Fix a free point $i$, write $B_i=\one\oplus Z\oplus Y$, and take $s$ from Proposition~\ref{prop:six-types}(4). For $a=[Y^2:Z]$ and $b=[Y^2:Y]$, the row norm at $i$ gives $1+a+b=3$ or $5$. If $a=0$, the summand $\one\oplus Y$ is a subalgebra of dimension four, contradicting the divisibility proved above. Also $a=[YZ:Y]\le2$. If $a=2$, then $YZ=2Y$ and $YZ^2=4Y=3Y+Ys$, so $Ys=Y$. This is impossible because the simple stabilizer satisfies $|G[Y]|\mid d_Y^2=9$ \cite[Section~2C]{NP}. The row norm and $1+2a+3b\le9$ now give $(a,b)=(1,1)$. Write
\[
      Y^2=\one\oplus Z\oplus Y\oplus V .
\]
The remaining three-dimensional object $V$ has zero, one or three invertible constituents. Since one plus this number is $|G[Y]|$ and divides nine, $G[Y]=1$ and $V$ is a further three-dimensional simple. The product $YZ$ contains $Y$ and, since $Zs=Z$, also $Ys\ne Y$. Thus $YZ=Y\oplus Ys$.

At any free point $j$ the diagonal of $N_Z^2$ is at least two, so $Z$ is the degree-two summand of $B_j$. The diagonal of $N_Y^2$ is at least three, so the degree-three summand $Y_j$ is $Y$ or $V$. At a nonfree point $j$, the invertibles of $B_j$ contribute only the unit to this second diagonal since $G[Y]=1$. For an order-three stabilizer, $B_j$ could contribute at most one further constituent, namely $Y$ or $V$; an order-six stabilizer contributes none. In the three remaining shapes for order two, only $B_j=\one\oplus s_j\oplus2Z$ contributes the required two further copies. Its involution equals $s$ by $Z^2=\one\oplus s\oplus Z$. We now have $N_Z=I+N_s$ on the whole orbit and the diagonal of $N_Y^2$ equals three everywhere. Thus $N_Y$ is symmetric with three ones in every row.

For free $j$, the entry $(gj,j)$ contains $g,gZ,gY_j$, exhausting its dimension six. In particular $Y_jx_j$ contains $gx_j$ only when $gY_j=Y_j$, hence only for $g=1$. Conjugation sends $Y_j$ to the corresponding object at $gj$.

Suppose both $Y$ and $V$ occur at free points. Applying the calculation to both gives $Y^2=V^2=\one\oplus Z\oplus Y\oplus V$. By rigidity $[YV:Y]=[YV:V]=1$ and $\dim\End(YV)=\dim\Hom(Y^2,V^2)=4$. The remaining three dimensions of $YV$ are two distinct simples, so exactly one invertible $t$ occurs. Then $V=Yt=t^{-1}Y$, and $t^{-1}Y^2t=V^2$ shows that conjugation by $t$ permutes $Y,V$. If $t^{-1}Yt=V$, then $Vt=V$ contrary to $G[V]=1$. Thus $t$ commutes with $Y$ and $t^2=1$. If $t\ne s$, it acts freely on every point by the stabilizer list above. At $(ti,i)$ the diagonal-type description of the regular matrix gives $(N_Y^2)_{ti,i}=1$: the constituent $tY$ contributes there and $\one,Z,Y$ do not. Yet this entry is the scalar product of rows $ti$ and $i$ of $N_Y$, in which columns $j,tj$ contribute equally since $tY=Yt$. This contradiction gives $t=s$.

Suppose only $Y$ occurs at the free points. Conjugation at $si$ gives $sY=Ys$. If $V\ne sY$, at any free $j$ the $(sj,j)$ entry of $N_Y^2$ equals one, since only $Z$ contributes. In the graph of $N_Y$, the vertices $j$ and $sj$ have a unique common neighbor. It is fixed by $s$ and is the only fixed neighbor of $j$, since any fixed neighbor also neighbors $sj$. Denote it by $v$. The three neighbors of $v$ are $j,sj,w$ with $w$ fixed by $s$. Fixed points have zero diagonal in $N_Y$, so $w\ne v$. Vertices $v,w$ have no common neighbor: neither $j$ nor $sj$ neighbors $w$, and $w$ has no loop. This contradicts $N_Y^2\ge N_Y$ and $(N_Y)_{vw}=1$. Hence $V=sY$.

In both cases $V=sY=Ys$, and the products for $Z^2,YZ,Y^2$ give the fusion rules of $\Rep(S_4)$. All $B_i$ belong to this subcategory, and a single free $B_i$ generates it.
\end{proof}

\begin{corollary}\label{cor:six-transitive}
If the index-six orbit generates $\C$ and every $B_i$ is a sum of invertibles, then $\C$ is WGT.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:adjoint} places $\E_{\ad}$ in the pointed subcategory of $\E$.
\end{proof}

For the dual of $S_4$, the orbit determined by $C_4$ gives $\mathcal L=\E=\Rep(S_4)$ and $G$ has two orbits. For the dual of $GL_2(3)$, a cyclic subgroup of order eight gives $G$ of order two with four orbits. In this case $\E_{\ad}=\mathcal L$ and $\mathcal L\subsetneq\E=\Rep(GL_2(3))$. Both examples are computed in \ghfile{code/adjoint_subcategory.py}{\texttt{adjoint\_subcategory.py}}.

\begin{corollary}\label{cor:six-free-global}
Any orbit of index six containing a point with trivial stabilizer gives a weakly group-theoretical category $\C$.
\end{corollary}
\begin{proof}
Choose a free point $i$. By Proposition~\ref{prop:six-free} its algebra $B_i=\one\oplus Z\oplus Y$ generates a fusion subcategory $\mathcal L$ of dimension $24$, where $d_Z=2$, $d_Y=3$ and $Z^2=\one\oplus s\oplus Z$.

For a simple $W$ of degree $d$, restrict the regular $\E$-module to $\mathcal L$ and form $T=[W,W]_{\mathcal L}$. This algebra is the part of $WW^*$ supported in $\mathcal L$. It is a connected separable subalgebra of $WW^*$ by its internal-end construction. As in Proposition~\ref{prop:hereditary-index}, the dimension of $WW^*$ as a $T$-bimodule shows that $t=\FPdim(T)$ divides $d^2$. Write $c=[WW^*:Z]$ and $b=[WW^*:Y]$. At $i$ the squared row norm is $1+c+b\ge d$, so $t\ge1+2c+3b$.
    
If $d=2$ or $3$, this gives $t\ge2d-1$, greater than any proper divisor of $d^2$. If $d=4$, rigidity gives $c=[ZW:W]\le2$. For $c\le1$ one has $t\ge1+3(c+b)-c\ge9$. If $c=2$, then $ZW=2W$ and $Z^2W=4W=3W+sW$ gives $sW=W$. Thus $s$ also occurs in $T$, and $b\ge1$ gives $t\ge2+4+3=9$. In each case $t=d^2$.
    
Degree five is excluded by Theorem~\ref{thm:second-degree}. A degree-six simple $X$ gives $XB_i\simeq6X$ by the column calculation in Proposition~\ref{prop:saturated}. Consequently every $V\in\mathcal L$ acts on $X$ on the right by $d_V$ copies of $X$. Each simple $V$ of $\mathcal L$ occurs in $X^*X$ with multiplicity $d_V$, so its $\mathcal L$-part has dimension $24$. Applying the divisibility above to $W=X^*$ would give $24\mid36$. We conclude that every $WW^*$ lies in $\mathcal L$. Its dimension $24=2^3\cdot3$ gives solvability by \cite[Theorem~1.6]{ENO}, and $\E_{\ad}\subseteq\mathcal L$ gives WGT for $\E$ and for $\C$.
\end{proof}

\subsection{Stabilizers of order three}
The shapes of Proposition~\ref{prop:six-types} cannot be mixed freely. At a point as in (2) there, write $B_j=\bigoplus_{g\in G_j}g\oplus Y_j$.
\begin{proposition}\label{prop:six-three}
Suppose $D/m=6$ and that some point $j$ is as in (2) of Proposition~\ref{prop:six-types}.
\begin{enumerate}
\item Every point is as in (1) or (2), so that all the stabilizers $G_i$ have order three or six.
\item Every simple object $W$ of degree two satisfies $WW^*\simeq\one\oplus Y_j$.
\item If $Y_j^2\simeq\bigoplus_{g\in G_j}g\oplus2Y_j$, then $G_j$ fixes every point of $O$, and $\C$ is weakly group-theoretical.
\end{enumerate}
\end{proposition}
\begin{proof}
(2) For $d_W=2$ the left side of \eqref{eq:squares} at $j$ is $2$ or $4$, and the right side is $|G_j\cap G[W]|+[WW^*:Y_j]$, where $G[W]$ is the group of the invertible constituents of $WW^*$. If $G_j\subset G[W]$ then $WW^*$ contains three invertibles, hence not $Y_j$, and the right side is $3$. So $G_j\cap G[W]=1$ and $WW^*$ contains $Y_j$, which gives the result by dimensions.

(1) Let $i$ be a point. In the last two cases of (3) and in (4) of Proposition~\ref{prop:six-types}, the algebra $B_i$ contains a simple object $Z$ of degree two with $Z^2\simeq\one\oplus s\oplus Z$, or two simple objects $Z,Z'$ of degree two, with $ZZ^*\simeq\one\oplus Y_j$ by (2). The first situation contradicts (2), and in the second one the right side of \eqref{eq:squares} for $Z$ at $i$ would be $1$. In the first case of (3) we have $B_i=\one\oplus s\oplus X$ with $d_X=4$, and the right side of \eqref{eq:squares} for $Y_j$ at $i$ is at most $3$, with equality only if $Y_j^2$ contains both $s$ and $X$. But then the group $G[Y_j]$, which contains $G_j$ and $s$, has order at least six, and $6+4>9$.

(3) Here $G[Y_j]=G_j$. At a point $i$ as in (1), the right side of \eqref{eq:squares} for $Y_j$ is $|G_i\cap G_j|$, and the left side is $3$ or $5$, so $G_j\subset G_i$. At a point $i$ as in (2), the right side is $|G_i\cap G_j|+[Y_j^2:Y_i]$, where the last term is $2$ or $0$, according to whether $Y_i\simeq Y_j$ or not. If $G_i\ne G_j$ this forces $Y_i\simeq Y_j$, and then $Y_j^2$ contains the invertibles of $G_i$ as well, which is not the case. So $G_i=G_j$. Thus $G_j$ fixes every point, and Theorem~\ref{thm:six-kernel} applies.
\end{proof}

The dual of $A_4$, with the orbit of size two given by a subgroup of order two, is an example for (3), with $\E=\Rep(A_4)$ and with $G$ of order three fixing both points.

\begin{corollary}\label{cor:six-threefaithful}
Suppose the orbit algebra tensor-generates $\C$ and some $G_i$ has order three. Then $\C$ is weakly group-theoretical.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:six-kernel} we may take the action of $G$ on $O$ to be faithful. By Proposition~\ref{prop:six-three}, each $G_j$ has order three or six; write $P_j$ for its unique subgroup of order three. At a point with $|G_i|=3$, put $L_i=G[Y_i]$. The stabilizer divisibility for the ordinary fiber functor gives $|L_i|\mid d_{Y_i}^2=9$ \cite[Section~2C]{NP}. Since $P_i\subset L_i$, its order is three or nine.

Suppose first $L_i=P_i$. Faithfulness supplies $j$ with $P_j\ne P_i$. If $|G_j|=6$, the diagonal identity for $Y_i$ at $j$ has right side $|P_i\cap G_j|=1$, whereas the left side is at least three. Thus $|G_j|=3$ and the same identity forces $[Y_i^2:Y_j]\ge2$. Counting dimensions yields
\[
             Y_i^2=\bigoplus_{g\in P_i}g\ \oplus\ 2Y_j .
\]
Left tensoring by $P_i$ preserves this expression and fixes $Y_j$. Consequently $L_j$ contains both $P_i$ and $P_j$, so $|L_j|=9$ and $Y_j^2=\bigoplus_{g\in L_j}g$. Rigidity gives $\dim\End(Y_iY_j)=\dim\Hom(Y_i^2,Y_j^2)=3$. But $[Y_iY_j:Y_i]=[Y_i^2:Y_j]=2$, giving an endomorphism space of dimension at least four. This contradiction proves $|L_i|=9$ at every point with $|G_i|=3$.

Now $Y_i^2=\bigoplus_{g\in L_i}g$. For every $j$ the diagonal identity has right side $|L_i\cap G_j|\ge3$, which must equal three by Lagrange's theorem. Thus $P_j\subset L_i$ for all $j$. At least two of the $P_j$ differ by faithfulness. Their span inside any group $L_i$ of order nine is the whole group, so all $L_i$ equal $L=\langle P_j:j\in O\rangle$. Conjugation by $G$ permutes the $P_j$, hence $L$ is normal in $G$.

Let $\mathcal D$ be the pointed subcategory on $L$. For every $Y_i$ and every $h\in L$, self-duality gives $Y_i hY_i^*\simeq Y_i^2\in\mathcal D$. For $g\in G$ we also have $ghg^{-1}\in L$. Induction on the length of a tensor word $W$ in the objects $g,Y_i$ shows $W\mathcal D W^*\subset\mathcal D$, with this inclusion understood for every simple constituent. Thus the subcategory generated by $G$ and the $Y_i$ has pointed adjoint, is nilpotent of class at most two, and contains every $B_j$. Proposition~\ref{prop:adjoint} proves the assertion.
\end{proof}

\begin{corollary}\label{cor:six-threenongenerating}
Let $q=6$ and suppose a point has stabilizer of order three. If $\C$ is not weakly group-theoretical, every point stabilizer has order three, the group they generate is $L\cong C_3^2$, and all $B_i$ have the form $\bigoplus_{g\in G_i}g\oplus Y$ for a single self-dual object $Y$ with $Y^2=\bigoplus_{g\in L}g$. The simple dimensions of $\E$ are $1,3,6$, and all three occur.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:six-kernel} gives faithfulness. The proof of Corollary~\ref{cor:six-threefaithful} constructs the group $L$ and the formulas for $Y_i^2$ before using tensor generation. Two distinct subgroups $P_j$ generate $L$, so $L=C_3^2$.

For a degree-three simple $W$, suppose $P_j\not\subset G[W]$ for some $j$. If $|G_j|=6$, formula~\eqref{eq:squares} gives $|G_j\cap G[W]|\ge3$, which forces $P_j\subset G[W]$ since $|G[W]|$ divides nine. Thus $|G_j|=3$ and $[WW^*:Y_j]\ge2$. But $\dim\End(Y_jW)=\dim\Hom(Y_j^2,WW^*)=|L\cap G[W]|\le3$, incompatible with $[Y_jW:W]\ge2$. It follows that $WW^*=\bigoplus_{g\in L}g$. A two-dimensional simple would have $WW^*=\one\oplus Y_i$ by Proposition~\ref{prop:six-three}. The Bichon--Natale theorem would then make $\langle Y_i\rangle$ a representation category of a finite subgroup of $\mathrm{PSL}_2(\CC)$ \cite[Theorem~1.1]{BNbinary}. This subgroup would have order 18 and a three-dimensional irreducible, whereas its only possibilities are cyclic or dihedral. Degree four cannot occur: within a $G$-orbit the invertibles already contribute at least three to each entry, while between orbits there is no way to fill the two remaining units. Theorem~\ref{thm:second-degree} excludes degree five. If no degree-six simple occurs then $\E_{\ad}$ is pointed.

Let $X$ have degree six and put $\mathcal L=\langle B_i:i\in O\rangle$. Since $XB_i=6X$, each simple $V\in\mathcal L$ satisfies $XV=d_V X$, as in the proof of Proposition~\ref{prop:saturated}. The isotypical part of $X^*X$ lying in $\mathcal L$ is the regular object of $\mathcal L$. Its dimension divides 36: this part is the internal end of $X$ in the restriction of the regular module category to $\mathcal L$ (using right tensoring), and the full internal end is a bimodule over it, as in Proposition~\ref{prop:hereditary-index}. The subcategory $\langle Y_i\rangle$ has dimension 18. If $\FPdim(\mathcal L)=36$, every degree-six simple has its entire right adjoint product in $\mathcal L$, and all the others have pointed adjoints. Thus $\E$ is an extension of a subcategory of the solvable category $\mathcal L$. The only remaining possibility is $\FPdim(\mathcal L)=18$, hence $\mathcal L=\langle Y_i\rangle$ has the simples of $L$ and a single $Y$. An order-six stabilizer would lie in the group $L$ of order nine, which is impossible.
\end{proof}

\begin{corollary}\label{cor:six-residue}
Suppose $q=6$ and the orbit algebra tensor-generates $\C$. If $\C$ is not weakly group-theoretical, every point stabilizer has order two or six and at least one has order two.
\end{corollary}
\begin{proof}
Apply Corollaries~\ref{cor:six-free-global}, \ref{cor:six-transitive} and~\ref{cor:six-threefaithful} to the four cases of Proposition~\ref{prop:six-types}.
\end{proof}

\begin{proposition}\label{prop:six-fourdim}
Suppose $q=6$ and the orbit algebra tensor-generates $\C$. If every $B_i$ is of the form $\one\oplus s_i\oplus X_i$ with $d_{X_i}=4$, then $\C$ is weakly group-theoretical.
\end{proposition}
\begin{proof}
We may assume the action of $G$ faithful by Theorem~\ref{thm:six-kernel}. Fix $X=X_i$. Its matrix is symmetric and has four ones in every row. At an arbitrary point $j$, formula~\eqref{eq:squares} reads
\[
      4=1+\boldsymbol{1}_{\{s_jX\simeq X\}}+[X^2:X_j].
\]
It gives $[X^2:X_i]=2$ since $s_iX=X$. Every $X_j$ occurs at least twice, and $d_{X^2}=16$ leaves no room for two distinct such objects as well as the unit. Thus all $X_j=X$, and all $s_j$ fix $X$ on both sides. Put $P=\langle s_j:j\in O\rangle$. Each $P$-orbit has size $e=|P|/2$ because its point stabilizer is $\{1,s_j\}$. At least two $s_j$ differ by faithfulness. The matrix $N_X$ is constant on each rectangle formed by two $P$-orbits and has row sum four, so $e$ divides four and is either two or four. Each diagonal rectangle consists of ones. If $e=4$, these exhaust the matrix. If $e=2$, each $P$-orbit is joined to just one other by a rectangle of ones, and symmetry pairs the orbits. Thus every indecomposable module component for $\mathcal L=\langle P,X\rangle$ has four points. The internal ends in $\mathcal L$ are the original $B_i$; its regular matrix on each component therefore has constant entry six. Hence $\FPdim(\mathcal L)=24$, so $\mathcal L$ is solvable and Proposition~\ref{prop:adjoint} applies.
\end{proof}

\begin{corollary}\label{cor:six-degrees}
At a tensor-generating orbit of index six, any counterexample requires both a four-dimensional simple of $\E$ and a two-dimensional simple constituent of some $B_i$.
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:six-residue} all $G_i$ have order two or six and some $G_j$ has order two. For any two-dimensional simple $W$, the decomposition $WW^*=\one\oplus Y$ with $d_Y=3$ is impossible: the diagonal of $N_WN_W^{\mathsf t}$ at $j$ would be one since $B_j$ has no three-dimensional constituent. If there are no four-dimensional simples, the product of two degree-two simples has only constituents of dimension at most two. Indeed a constituent of dimension three would require an invertible summand, making the product a translate of $WW^*$, which we just excluded. Degrees at most two then span a fusion subcategory containing all $B_i$. This subcategory is weakly group-theoretical by \cite[Theorem~6.4]{NP}; Proposition~\ref{prop:adjoint} applies.

If no $B_i$ contains a degree-two simple, each is pointed or of the form $\one\oplus s_i\oplus X_i$ with $d_{X_i}=4$. The two shapes cannot coexist: at a pointed $B_j$ the diagonal of $N_{X_i}^2$ is four and would equal $|G[X_i]\cap G_j|$, a divisor of six. The pure cases follow from Corollary~\ref{cor:six-transitive} and Proposition~\ref{prop:six-fourdim}.
\end{proof}

\begin{samepage}
\subsection{Stabilizers of order two}
\begin{lemma}\label{lem:six-doubled}
If a point of an index-six orbit has $B_i=\one\oplus s\oplus2Z$ with $d_Z=2$, then $\E$ has no simple of dimension four.
\end{lemma}
\end{samepage}
\begin{proof}
Proposition~\ref{prop:six-types} gives $Z^2=\one\oplus s\oplus Z$ and $Zx_i=2x_i$. Thus $\mathcal L=\langle Z\rangle$ has dimension six and, with its fiber functor, is $\Rep(S_3)$ by the dimension-$2p$ classification \cite{Masuoka2p}. Suppose $d_W=4$. The row of $N_W$ at $i$ has four ones. The multiplicities in $B_i$ equal the dimensions of the simples of $\mathcal L$, so \eqref{eq:squares} identifies its squared norm with the dimension of $T=[W,W]_{\mathcal L}$ in the regular module. Thus $T$ is a connected separable $S_3$-algebra of dimension four. Its matrix summands are transitively permuted. Since $4$ does not divide $6$, its fiber is $M_2(\CC)$. Its action is conjugation by an irreducible projective representation of dimension two. The Schur multiplier of $S_3$ is trivial, so $T\simeq ZZ^*$ with its usual matrix-algebra structure. The canonical left $T$-action on $W$ then identifies $W$ with $ZV$ for some $V\in\E$: the category of left $ZZ^*$-modules is equivalent to $\E$ by $V\mapsto ZV$, with inverse $W\mapsto Z^*\otimes_{ZZ^*}W$. The $i$-th row of $N_Z$ has its only entry $2$ at $i$ by self-duality and $Zx_i=2x_i$. Hence the $i$-th row of $N_W=N_ZN_V$ has even entries, a contradiction.
\end{proof}

\begin{proposition}\label{prop:six-mixed}
Let $O$ be a tensor-generating orbit of index six, with every $G_i$ of order two. If a stabilizer algebra contains a simple of degree four, then $\C$ is weakly group-theoretical.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:six-kernel} permits us to assume that $G$ acts faithfully. Proposition~\ref{prop:six-fourdim} treats the case in which every $B_i$ contains a degree-four simple. Lemma~\ref{lem:six-doubled} excludes a repeated degree-two constituent. Thus there are points of both forms
\[
       B_i=\one\oplus s_i\oplus X_i,\qquad
       B_j=\one\oplus s_j\oplus U_j\oplus V_j,
       \qquad d_{X_i}=4,\quad d_{U_j}=d_{V_j}=2 .
\]
Every matrix of a degree-four simple has four ones in each row. At a point of the first form, \eqref{eq:squares} shows that $X_i^2$ contains each $X_{i'}$ at least twice. It cannot contain two distinct such simples as well as the unit. Write $X$ for their common value. All the associated $s_i$ fix $X$ by left multiplication.

At a point $j$ of the second form, the same row calculation for any degree-four simple $W$ gives
\[
  4=1+[WW^*:s_j]+[WW^*:U_j]+[WW^*:V_j].
\]
If $s_jW\ne W$, the last two multiplicities must be two and one, since both are at most two. Say $U_jW=2W$. The element $s_j$ permutes $U_j,V_j$ by left multiplication in the internal end, with inverse given by the same involution. If it fixes $U_j$, we get $s_jW=W$. If it exchanges them, $V_jW=2s_jW$ has multiplicity zero at $W$. Both conclusions contradict the equation. Thus $s_j$ fixes $W$.

Let $P=\langle s_i:i\in O\rangle$. Every element of $P$ fixes $X$ on both sides by self-duality. Every $P$-orbit has size $e=|P|/2$. Its size divides four, since each column of $N_X$ has four ones and is $P$-invariant. Faithfulness implies $|P|>2$. At a point of the first form $[X^2:X]=2$, and at a point of the second form the degree-two terms of $X^2$ have total multiplicity at least two. Counting $P$ in $X^2$ thus gives $16\ge |P|+8+4$, so $|P|=4$ and $e=2$.

Set $\mathcal H=\langle P,X\rangle$. At a point of the second form the part of $B_j$ supported in $\mathcal H$ contains $\one,s_j$ and at least one of $U_j,V_j$. Its dimension divides six by Proposition~\ref{prop:hereditary-index}, hence equals six. All $B_i$ therefore belong to $\mathcal H$. On the pairs of points constituting the $P$-orbits, $N_X$ consists of blocks $A_{kl}J_2$, where $A$ is symmetric, has entries zero or one, and has two ones per row. The inequality $N_X^2\ge2N_X$ gives $A^2\ge A$. A component of $A$ containing a diagonal entry one is a path with a loop at each end: starting at a loop each nonterminal vertex has exactly one new neighbor. Two adjacent interior vertices would have no common neighbor, contrary to $A^2\ge A$. Such a component therefore contains two or three pairs. It is a component for $\mathcal H$ since $P,X$ generate $\mathcal H$. The first form of $B_i$ provides a loop and its restricted index is six. Thus $\FPdim(\mathcal H)$ is $24$ or $36$. It is solvable by \cite[Theorem~1.6]{ENO}, and Proposition~\ref{prop:adjoint} gives the result.
\end{proof}

\begin{theorem}\label{thm:six-distinct}
Suppose $q=6$, the orbit algebra tensor-generates $\C$, and every stabilizer algebra has the form
\[
        B_i=\one\oplus s_i\oplus U_i\oplus V_i,
       \qquad d_{U_i}=d_{V_i}=2,\quad U_i\not\simeq V_i .
\]
Then $\C$ is weakly group-theoretical.
\end{theorem}
\begin{proof}
We may assume the action of $G$ faithful and that a simple $X$ of degree four exists, by Theorem~\ref{thm:six-kernel} and Corollary~\ref{cor:six-degrees}. Set $P=\langle s_i:i\in O\rangle$. The argument of Proposition~\ref{prop:six-mixed} at a point of the second form applies to any degree-four simple and its dual: $gX=X=Xg$ for every $g\in P$. Each $P$-orbit has size $e=|P|/2$, and $e$ divides four because the matrix $N_X$ is binary, with four ones per row. Faithfulness implies $e>1$.

Set $\mathcal D=\langle XX^*\rangle$. It contains $P$ and at least one of $U_i,V_i$ for every $i$, since the squared row norm four reads $4=2+[XX^*:U_i]+[XX^*:V_i]$. Hence $B_i\in\mathcal D$ by Proposition~\ref{prop:hereditary-index}. If $e=4$, on $P$-orbits $N_X$ consists of four-by-four blocks of ones along a permutation and zero blocks elsewhere. Thus $N_{XX^*}$ has full support on each diagonal block and none off them. These blocks are the indecomposable components for $\mathcal D$. Their restricted index is six, so $\FPdim(\mathcal D)=24$ and Proposition~\ref{prop:adjoint} applies. Henceforth $e=2$. Because $P$ has order four and contains at least two distinct involutions, $P=C_2^2$.

For a degree-two simple $W$, write $G[W]=\{g\in G:gW\simeq W\}$. At each point the right side of \eqref{eq:squares} is at least two, ruling out $WW^*=\one\oplus Y$ with $d_Y=3$. If $WW^*$ consists of four invertibles, they form $G[W]$, and each $s_i$ belongs to it by the same inequality. Thus $G[W]=P$. The other possibility is
\[
                    WW^*=\one\oplus a\oplus T,
       \qquad G[W]=\{1,a\},\quad d_T=2,\quad T=T^* .
\]
Here $aT=T=Ta$ since left multiplication by $a$ preserves $WW^*$. At every $j$ with $s_j\ne a$, the row inequality forces $T$ to occur in $B_j$. Such a point exists by faithfulness. In fact $G[T]=\langle a\rangle$. Otherwise $T^2$ is pointed on a group of order four, necessarily $P$ by the preceding argument. Then $\langle T\rangle$ has just the four invertibles of $P$ and one degree-two simple $T$. Its part of $B_j$ has dimension four, contrary to Proposition~\ref{prop:hereditary-index}. It follows that the other degree-two constituent of $B_j$ is $s_jT$, distinct from $T$; it is also $Ts_j$ because both summands are self-dual. Thus
\begin{equation}\label{eq:six-pair}
 s_j\ne a\quad\Longrightarrow\quad
           B_j=\one\oplus s_j\oplus T\oplus s_jT,\qquad s_jT=Ts_j .
\end{equation}

If some $a$ arising in this way is different from every $s_j$, then all $B_j$ are in $\langle P,T\rangle$. Since $T$ is self-dual, $\langle T\rangle_{\ad}=\langle T^2\rangle$: each simple in a power $T^r$ has its adjoint product in $T^{2r}$. The latter subcategory is $\Rep(Q)$ for a finite subgroup $Q$ of $\mathrm{PSL}_2(\CC)$ by \cite[Theorem~1.1]{BNbinary}. Thus $\langle T\rangle$ is WGT. Each element of $P$ normalizes it by \eqref{eq:six-pair}, so $\langle P,T\rangle$ is a group extension of $\langle T\rangle$. Proposition~\ref{prop:adjoint} gives the conclusion.

We may therefore assume that each such $a$ is one of the $s_j$. If at most one $a$ occurs, all degree-two simples have a common nonidentity element of $P$ in their left stabilizers. When no $a$ occurs take any nonidentity element of $P$. For degree-two simples $W,Z$ this gives $\dim\End(WZ)=\dim\Hom(W^*W,ZZ^*)\ge2$, by applying the common stabilizer to $W^*$ and $Z$. Hence $WZ$ is not a simple of dimension four. A decomposition into dimensions one and three would make $WZ$ a translate of $WW^*$, which has no three-dimensional constituent. Thus the simples of degrees at most two form a fusion subcategory containing every $B_i$. Their subcategory is WGT by \cite[Theorem~6.4]{NP}.

It remains to consider two different involutions $s,t$ arising as $a$, with corresponding objects $A,B$ in the role of $T$. There cannot be a point with stabilizer generator $u$ different from $s,t$. Its degree-two constituents would have to be both $A$ and $B$, since their stabilizers differ. But \eqref{eq:six-pair} would then give $B=uA$, whose stabilizer is $u\langle s\rangle u^{-1}=\langle s\rangle$ because $P$ is abelian. Thus exactly the two generators $s,t$ occur at the points. At points of type $t$ the degree-two constituents are $A,tA$; at points of type $s$ they are $B,sB$. The group $P$ commutes with $A,B$ in the fusion ring, and $sA=A$, $tB=B$. The two-dimensional constituent of $A^2=\one\oplus s\oplus A'$ occurs at every point of type $t$, as follows by applying the row inequality to $A$. It is $A$ or $tA$. In the second case replace $A$ by $tA$. Its square is still $A^2$, and its stabilizer is still $\langle s\rangle$. After the analogous choice for $B$ we have
\[
                 A^2=\one\oplus s\oplus A,\qquad
                 B^2=\one\oplus t\oplus B.
\]

On points of type $t$ the diagonal of $N_A$ equals one. Since $sA=A$ and $s$ acts freely there, $Ax_j=x_j\oplus sx_j$. The $P$-orbit of $j$ stays of type $t$ because $P$ is abelian. By symmetry of $N_A$, it also preserves the set of points of type $s$. On the latter set $N_A$ has zero diagonal: its diagonal degree-two constituents $B,sB$ have stabilizer $\langle t\rangle$. There $N_A^2=2I+N_A$, so $N_A$ is a union of disjoint triangles. Indeed its diagonal squares give two distinct neighbors at every vertex and every adjacent pair has a common neighbor. The free involution $t$ on this set commutes with $N_A$ and exchanges triangles in pairs, as a free involution cannot preserve a set of three elements. Meanwhile $Bx_j=x_j\oplus tx_j$ at every point of type $s$ by the same diagonal argument. Consequently the indecomposable components of $\mathcal K=\langle P,A,B\rangle$ on this set consist of two triangles each. Every $B_j$ lies in $\mathcal K$ by \eqref{eq:six-pair}, so the restricted index of a six-point component is six. Therefore $\FPdim(\mathcal K)=36$, a solvable dimension, and Proposition~\ref{prop:adjoint} finishes the proof.
\end{proof}

\begin{theorem}\label{thm:six-generating}
If a connected summand of index six tensor-generates $\C$, then $\C$ is weakly group-theoretical.
\end{theorem}
\begin{proof}
Suppose otherwise. Corollaries~\ref{cor:six-residue} and~\ref{cor:six-degrees} give a simple $W$ of degree four and point stabilizers of order two or six. A stabilizer of order six is impossible: its $B_i$ is pointed, so the squared norm of row $i$ of $N_W$ would be $|G_i\cap G[W]|$, a divisor of six, whereas that row has four entries equal to one. Thus every stabilizer has order two. If a $B_i$ contains a degree-four simple, apply Proposition~\ref{prop:six-mixed}. Otherwise Proposition~\ref{prop:six-types} and Lemma~\ref{lem:six-doubled} leave just the shape with two distinct degree-two summands. Theorem~\ref{thm:six-distinct} handles it.
\end{proof}

\paragraph{An orbit which does not generate.}
\begin{question}\label{q:six}
If a connected summand has index six, generates a proper fusion subcategory of $\C$, and $G$ acts faithfully on its points with all stabilizers nontrivial, must $\C$ be weakly group-theoretical?
\end{question}

\section{Orbits of index seven}\label{sec:seven}
\begin{theorem}\label{thm:seven}
An orbit of index seven implies that $\C$ is group-theoretical. The simple dimensions of $\E$ belong to $\{1,r\}$ for one $r\in\{2,3,6,7\}$. In the cases $r=2,3,6$ with a noninvertible simple, $G$ acts freely transitively on the orbit and $\E_{\ad}$ is the representation category of $C_7\rtimes C_r$ with faithful action, with its ordinary fiber functor.
\end{theorem}

\begin{proof}
Corollary~\ref{cor:prime-max} treats a simple of degree seven or a point with $|G_i|=7$. Theorem~\ref{thm:second-degree} treats degree six. Henceforth $G$ acts freely by Proposition~\ref{prop:hereditary-index}, and all degrees are at most five.

First suppose there is a simple $X$ of degree two. As in the proof of Corollary~\ref{cor:prime-two}, $\mathcal D=\langle XX^*\rangle$ is nonpointed and is $\Rep(P)$ with its ordinary fiber functor for a finite subgroup $P\subset\mathrm{PSL}_2(\CC)$. Proposition~\ref{prop:hereditary-index} puts $B_i$ in $\mathcal D$ at every point. A connected separable algebra of dimension seven in $\Rep(P)$ is a transitive function algebra: $P$ permutes the matrix summands transitively, and their common size $a$ satisfies $a^2\mid 7$. This transitive action has degree seven. Among the finite subgroups of $\mathrm{PSL}_2(\CC)$ only cyclic and dihedral groups can have order divisible by seven, and $P$ is nonabelian. The image of a dihedral group in a transitive permutation action of degree seven is $C_7$ or $D_{14}$: its rotations must act transitively since they have index two, and the image of the rotations is then regular of order seven. The cyclic case would make $B_i$ pointed, contrary to freeness of $G$ and $d_{B_i}=7$.

Thus $\langle B_i\rangle$ is $\Rep(D_{14})$ with the ordinary fiber functor. Each such subcategory contains all the $B_j$ by Proposition~\ref{prop:hereditary-index}, so they are a single subcategory $\mathcal L$. The permutation representation on seven points contains the unit and each of the three degree-two simples $U_1,U_2,U_3$ once. Write $s$ for the sign of $D_{14}$. Since $sU_k=U_k$, freeness and the diagonal multiplicities give $N_{U_k}=I+N_s$ for all $k$.

Now suppose there is no simple of degree two. There is no degree-five simple either: its remaining contribution of two at any nonzero entry could only come from invertibles, and freeness permits at most one. Thus each $B_i$ contains the unit and two degree-three terms. These terms are distinct. Indeed if $B_i=\one\oplus2Z$, then $Z$ is self-dual, and row $i$ of $N_Z$ has entries two and one. Equation~\eqref{eq:squares} gives $[Z^2:Z]=2$. The remaining dimension three consists of invertibles since it includes the unit and there is no degree two. The three invertibles form the left stabilizer of $Z$ and act freely, which contradicts the presence of a unique multiplicity-two point in $Zx_i$.

For any degree-three $Y$, the right side of \eqref{eq:squares} is now at most three since $d_{YY^*}=9$. Each row of $N_Y$ therefore has three ones. Exactly two degree-three terms of $YY^*$ lie in $B_i$ at every $i$, counted with multiplicity. The remaining dimension three consists of the three elements of the left stabilizer $P_Y$. In particular all its nonlinear constituents occur in every $B_i$. If they are distinct we already have two common constituents. Otherwise write the repeated one as $U$, which is self-dual. Apply the argument to $U$. If the nonlinear part of $U^2$ were $2U$, the elements of $P_U$ and $U$ would span a nonpointed fusion subcategory with only one nonlinear simple. It would contain all $B_i$ by Proposition~\ref{prop:hereditary-index}, which is impossible. Thus two distinct common constituents $U,V$ exist, and $B_i=\one\oplus U\oplus V$ for every $i$.

Write $S_P=\sum_{g\in P}N_g$ for $P\subseteq G$ a subgroup. The common diagonal entries, the free action and $|P_U|=|P_V|=3$ give $N_U=S_{P_U}$ and $N_V=S_{P_V}$. If $P_U\ne P_V$, the identity $N_{UU^*}=3S_{P_U}$ rules out $V$ as a constituent of $UU^*$, because its matrix has support outside the $P_U$-orbits. The nonlinear part of $UU^*$ would be $2U$, making $U$ self-dual and giving the contradiction just proved. Hence $P_U=P_V=P$, say. The invertibles in $P$ and the objects $U,V$ span a fusion subcategory $\mathcal L$. Indeed their products are supported on the $P$-orbit blocks. An invertible with such support belongs to $P$ by freeness. A degree-four constituent cannot fit in a block of size three since its entries are at most one. A degree-three constituent has three ones in every row, hence has the whole block and a positive diagonal, so is $U$ or $V$. The set is also closed under duals since $B_i$ is self-dual. Thus $\FPdim(\mathcal L)=21$. The classification of semisimple Hopf algebras of dimension $pq$ \cite{EGpq} identifies $\mathcal L$, with its fiber functor, with $\Rep(C_7\rtimes C_3)$ for the faithful action.

It remains to prove transitivity in the two cases. In both, $B_i$ consists of $\one$ and a common set of distinct nonlinear simples $U_k$, all of the same degree $r$, with $N_{U_k}=S_P$ for a subgroup $P$ of order $r$ (for $r=2$ take $P=\langle s\rangle$). Every entry $(gi,i)$ is filled by $g$ and the $gU_k$, whose total degree is seven. A simple $Y$ of another degree $d>1$ therefore has support only between distinct $G$-orbits. For any $a\in P$, the common constituents give
\[
 (N_YN_Y^{\mathsf t})_{ai,i}\ \ge\
   \sum_k[YY^*:U_k]
   =(N_YN_Y^{\mathsf t})_{ii}-1\ \ge\ d-1.
\]
Thus rows $ai$ and $i$ of $N_Y$ have a common column. For nonidentity $a\in P$ and $r\nmid d$, we have $aY\ne Y$, since otherwise the columns would have sums divisible by $r$ under the free action of $a$. The common column consequently places two distinct degree-$d$ simples $Y,a^{-1}Y$ in one entry outside the $G$-orbits. For $r=3$ this excludes $d=4$. For $r=2$ it excludes $d=5$, and it also excludes $d=3$ since the remaining weight one would require an invertible outside the $G$-orbits. In the former case an entry outside the $G$-orbits can now use only degrees divisible by three, and in the latter only even degrees. Neither can sum to seven, so $G$ is transitive.

Every nonlinear simple is consequently a translate $U_k g$ (right translation follows by transporting the column in a fixed row). Thus $\E_{\ad}\subseteq\mathcal L$. Conversely $\E_{\ad}$ is nonpointed since some $U_k U_k^*$ has a nonlinear constituent. Proposition~\ref{prop:hereditary-index} then puts all the $B_i$ in $\E_{\ad}$. They generate $\mathcal L$ in the dihedral case and also in the case $r=3$ because $UU^*$ contains $P$. Hence $\E_{\ad}=\mathcal L$. Lemma~\ref{lem:fiber-neutral} now gives group-theoreticity.
\end{proof}

\section{Connected permutation algebras}\label{sec:connected}

\begin{theorem}[Minimum dimension at double transitivity]\label{thm:double}
Let $A$ be a connected permutation algebra of dimension $n\ge3$ with $\dim\End_\C(A)=2$. Then $D\ge n(n-1)$. At equality $\C$ is group-theoretical and $n$ is a prime power.
\end{theorem}
\begin{proof}
Write $A=\one\oplus V$, where $V$ is simple of dimension $d=n-1$. Suppose $D\le d(d+1)$, and put $b=D-d^2$. The squared dimensions of all simples other than $V$ sum to $b\le d$, and each such square is strictly less than $d$, since the unit contributes one. Hence $V$ is self-dual and the remaining simples span a fusion subcategory $\mathcal B$: a product of any two has dimension less than $d$. By rigidity $XV=VX=d_X V$ for $X\in\Irr(\mathcal B)$. Consequently
\[
 V^2=\bigoplus_{X\in\Irr(\mathcal B)} d_X X\,\oplus\, kV,
 \qquad d^2=b+kd .
\]
Thus $b=d$ and $k=d-1$. This proves the inequality. We give the algebra and bimodule argument for equality, following the double-coset argument of Izumi \cite[Lemma~3.3 and Theorem~3.5]{Izumi}.

Let $R$ be the $\mathcal B$-part of the internal matrix algebra $V^*V$. It is the internal end of $V^*$ in the rank-one $\mathcal B$-module subcategory it generates in $\C$. In particular $R$ is connected and separable, has dimension $d$, and $\mathcal B_R$ has the regular right module $R$ as its only simple. Evaluation makes $V$ a right $R$-module; write $V_R$ for it. Its internal end $J$ in $\C_R$ is a subalgebra of $VV^*$, by forgetting the right action on intertwiners. The module $V_R$ is simple because its underlying object is simple. The internal-end dimension formula gives
\[
 d_J=\frac{d_V^2}{d_R}=d
\]
(the weights of simple right $R$-modules are the dimensions of their underlying objects divided by $\sqrt{d_R}$; see \cite[Exercises~7.16.8--9]{EGNO}). Since $J$ contains $\one$, it cannot contain $V$. The whole $\mathcal B$-part of $VV^*$ already has dimension $d$, so $J$ equals this part as a subalgebra. Self-duality of $V$ identifies the internal matrix algebras of $V$ and $V^*$ and hence identifies $J$ with $R$. The action of $J$ on $V_R$ therefore makes $V$ an $R$-bimodule $\theta$ of normalized dimension $d_V/d_R=1$. In particular $\theta$ is invertible in the Morita dual $\mathcal T=\Bimod_\C(R)$.

Put $\mathcal S=\Bimod_{\mathcal B}(R)\subset\mathcal T$ and $I=R\otimes R$, the free bimodule on $\one$. For $X\in\Irr(\mathcal S)$ its underlying right module is $d_X$ copies of $R$ (here and below $d_X$ is the dimension in $\mathcal T$). Free bimodule adjunction gives $[I:X]=\dim\Hom_\C(\one,X)=d_X$. Thus $I$ is the regular object of $\mathcal S$. The same adjunction yields
\[
 \dim\Hom_{\mathcal T}(\theta,I\theta I)
 =\dim\Hom_\C(V,V)=1,
\]
since $I\theta I$ is the free $R$-bimodule on $V$. It follows that $\Hom(\theta,X\theta Y)=0$ for $X,Y\in\Irr(\mathcal S)$ unless $X=Y=\one$. Applying rigidity on both sides, all $X\theta Y$ are simple and pairwise distinct. Their underlying objects belong to the additive span of $V$, so they lie outside $\mathcal S$. Their squared dimensions sum to $d^2$ since $\FPdim(\mathcal S)=d$. Together with $\mathcal S$ they exhaust $\mathcal T$.

We show $\mathcal S$ is pointed. For a nonunit $a\in\Irr(\mathcal S)$, the simple $\theta^{-1}a\theta$ lies outside $\mathcal S$: otherwise $a\theta=\theta b$ for some $b\in\Irr(\mathcal S)$, contrary to uniqueness of the labels $X\theta Y$. Write $\theta^{-1}a\theta=b\theta c$. Then $a\theta=(\theta b\theta)c$. The simple $\theta b\theta$ lies outside $\mathcal S$, since otherwise the right side lies in $\mathcal S$. Write it as $e\theta f$. Now $a\theta=e\theta(fc)$; by uniqueness and semisimplicity $e=a$ and $fc=\one$. In particular $c$ is invertible. Taking duals gives $\theta^{-1}a^*\theta=c^*\theta^{-1}b^*$. Since the invertible $\theta^{-1}$ lies outside $\mathcal S$, it equals $h\theta k$ for invertible $h,k\in\mathcal S$. The same argument for $a^*$ shows that $kb^*$ is invertible. Hence $b$ and then $a$ are invertible. All simples of $\mathcal T$ are consequently invertible.

Write $P=\Inv(\mathcal T)$ and $L=\Inv(\mathcal S)$. Then $|L|=d$ and $P$ is the disjoint union of $L$ and $L\theta L$, the latter containing $d^2$ distinct elements. Hence $L\cap\theta L\theta^{-1}=1$ and $L$ acts regularly on $P/L$ away from the base point. The action of $P$ on $d+1$ points is sharply doubly transitive. Its Frobenius kernel acts regularly and is elementary abelian: conjugation by the complement is transitive on its nonidentity elements, so they all have the same prime order $p$. Cauchy's theorem makes the kernel a $p$-group, and its nontrivial center is invariant under the complement and hence is the whole kernel. Thus $d+1$ is a prime power. The pointed Morita partner $\mathcal T$ proves group-theoreticity.
\end{proof}

\begin{proposition}[Permutation algebras of degree at most four]\label{prop:degree-four-gt}
A tensor-generating permutation algebra of fiber dimension at most four gives a group-theoretical fusion category.
\end{proposition}
\begin{proof}
Adjoining fixed points reduces the assertion to degree four. Set $P=\mathrm{SO}_3(\CC)$ and let $L\subset P$ be its diagonal Klein four group. The Fourier presentation and cocycle calculation in \cite[Theorems~3.1 and~5.1]{BB} identify the algebraic four-point coefficient Hopf algebra with $\mathcal O(P)^\sigma$, where $\sigma$ comes from the nondegenerate twist supported on $L$. These identifications concern the polynomial matrix coefficients. Thus the reconstructed $H$ is a finite-dimensional quotient of $\mathcal O(P)^\sigma$.

We describe the finite tensor subcategory determined by this quotient. The twist fiber functor on $\Rep(P)$ has module category $\Rep_{\psi}(L)\simeq\Vec$, where $\psi$ is the nontrivial projective class on $L$. Indeed the twist is inflated from $L$, and its twisted algebra on $L$ is $M_2(\CC)$. The tensor category of finite-dimensional $\mathcal O(P)^\sigma$-modules is the category of module endofunctors of this fiber functor: the tensor constraints of an endofunctor define the action of each matrix coefficient, and their compatibility defines the action of products. This module category is geometrical, since it is defined by the finite subgroup $L$ and the class $\psi$. By the two-equivalence of \cite[Theorem~4.5]{GelakiAffine} and the description before \cite[Definition~5.4]{GelakiAffine}, it identifies, up to tensor reversal conventions, with the category of $(L,\psi)$-biequivariant coherent sheaves on $P$ of finite support, under convolution over $L$.

Inflation along $\mathcal O(P)^\sigma\twoheadrightarrow H$ embeds $\Rep(H)$ as a fusion subcategory closed under subobjects. A simple sheaf in its image is carried by a single double coset $LgL$ with reduced support. In fact the decomposition into orbits of the support is equivariant, and the ideal of the reduced orbit acts nilpotently; its image on the sheaf is an equivariant proper subobject and hence vanishes. Let $S$ be the union of the supports of all the simple images. It is finite and contains $L$, the support of the tensor unit. For two such sheaves of supports $U,W$, the fiber of their convolution at $z$ is a sum over middle $L$-orbits of pairs $(u,w)\in U\times W$ with $uw=z$. The middle action $(u,w)\mapsto(u\ell,\ell^{-1}w)$ is free, so each orbit contributes a copy of the tensor product of two nonzero fibers. Thus the support is exactly $UW$. It follows that $S$ is closed under multiplication, hence is a finite subgroup of $P$.

All the simple images, and therefore the whole subcategory, now lie in the finite category of $(L,\psi)$-biequivariant bundles on $S$. This is the dual of $\Vec_S$ with respect to the module category defined by $(L,\psi)$, so it is GT. Fusion subcategories of GT categories are GT \cite[Proposition~9.7.9(i)]{EGNO}. Thus $\Rep(H)$ is GT, and categorical Morita equivalence gives the assertion for $\C$.
\end{proof}

\begin{proposition}\label{prop:degree-five-orbitals}
Let $A$ be a connected tensor-generating permutation algebra of dimension five. If $\dim\End_\C(A)>2$, its coefficient Hopf algebra is the function algebra of $C_5$ or $D_{10}$ in its natural permutation action.
\end{proposition}
\begin{proof}
Put $\mathcal A=F(\End_\C(A))\subset M_5(\CC)$. Besides ordinary multiplication this algebra is closed under transpose by the Frobenius pairing, and under entrywise multiplication by the formula $m(S\otimes T)\Delta_A$. It contains the identity $I$ and the all-ones matrix $J$. As a unital algebra of functions on the ordered pairs, it has a basis of characteristic matrices of a partition. Its transpose permutes these matrices. Connectedness implies its diagonal subspace is $\CC I$, since an equivariant diagonal operator is determined by its value on the unit of $A$. Further, $RJ$ and $JR$ show that each characteristic matrix $R$ has constant row and column sums (apply $R$ and its transpose to the invariant vector); the two sums are equal. Thus $I$ is one class and the positive row sums of the off-diagonal classes add to four. If $\dim\mathcal A>2$ there is an off-diagonal class $R$ of valency one or two.

A valency-one matrix is a permutation with no fixed point. Its cycles have the same length, since the diagonal of each power is constant. Thus it is a five-cycle. A coaction commuting with its matrix is classical cyclic: in a Fourier basis $1,x,\ldots,x^4$ of $\CC^{C_5}$, with $x^5=1$, the eigenspaces of the cycle are distinct lines. The image of $x$ is $x\otimes a$ with $a^5=1$, so all coefficients generate a commutative algebra. Faithfulness and transitivity identify the permutation group with $C_5$.

Suppose $R$ has valency two. If $R\ne R^{\mathsf t}$, the two relations exhaust the off-diagonal pairs, defining a regular tournament. In every row the matrix obtained by multiplying $R$ and $R^2$ entrywise marks exactly one of the two outgoing neighbours: it marks the loser of their mutual contest. This is a valency-one permutation in $\mathcal A$, so the preceding argument applies. If $R=R^{\mathsf t}$, the simple undirected two-regular graph on five points is the pentagon. Number its vertices cyclically and use the same Fourier basis. Its two nonconstant eigenspaces are $\langle x,x^{-1}\rangle$ and $\langle x^2,x^{-2}\rangle$. The coaction has the form $\alpha(x)=x\otimes a+x^{-1}\otimes b$. The constant coefficient of $\alpha(x)^2$ gives $ab+ba=0$. Consequently the $x,x^{-1}$ coefficients of $\alpha(x)^3$ give $a^2b=b^2a=0$, since $x^3=x^{-2}$ belongs to the second eigenspace. The identity $\alpha(x)^5=1$ now gives $a^5+b^5=1$. Multiplying this identity by $ab$ and using the previous relations gives $ab=ba=0$. As $x$ generates the function algebra, the coefficients generate a commutative algebra. The resulting transitive subgroup of the automorphism group of the pentagon is $C_5$ or $D_{10}$.
\end{proof}

\begin{samepage}
\begin{proposition}\label{prop:degree-five-multiplicity}
Suppose $A=\one\oplus V$ is a connected tensor-generating permutation algebra of dimension five, with $V$ simple. Set $k=[V^2:V]$. Then $k=1,2$ or $3$, and the subgroup $\{g\in\Inv(\C):gV\simeq V\}$ has order $1,2$ or $4$, respectively. If $k=3$, the category with its fiber functor is $\Rep(\mathbb F_5\rtimes\mathbb F_5^\times)$ with the ordinary forgetful functor.
\end{proposition}
\end{samepage}
\begin{proof}
For $M$ a simple right $A$-module let $r_M(i)=\dim x_i(M)$ be the ordinary dimensions of its fibers at the five points. For each $i$ this is a nonnegative module dimension vector and takes value one on $A_A$. Indecomposability and Perron--Frobenius uniqueness show that these vectors are positive and independent of $i$. Write $r_M$ for the common value, so $d_M=5r_M$ for the underlying object. By free-module adjunction,
\[
 V A_A=A_A\oplus\bigoplus_{M\ne A_A} n_M M,\qquad
 \sum n_M r_M=3,\qquad
 \sum n_M^2=k.
\]
The norm identity follows from $\dim\End_A(V A_A)=\dim\Hom_\C(V,V A)=1+k$. As $V$ is self-dual and $d_{V^2}=16$, we have $k\le3$, so every nonzero $n_M$ is one. Thus the ranks of the other constituents form one of the three partitions $(3)$, $(2,1)$, $(1,1,1)$, with $k$ parts.

Every rank-one neighbour $M\ne A_A$ contains $V$ once upon forgetting its action. Dimension five leaves an invertible $g$ as its remaining constituent. Then $gA_A\to M$ is nonzero by adjunction, and $gA_A$ is simple, so $M\simeq gA_A$ and $gV\simeq V$. Conversely each $g$ fixing $V$ gives such a constituent, with $g=\one$ giving $A_A$ itself. The ranks count the stabilizer as claimed. At $k=3$ the square $V^2$ contains $3V$ and the four stabilizer invertibles, exhausting its dimension. Thus $V$ generates the near-group fusion rules of a group of order four and multiplicity three. Apply the marked-algebra argument in the proof of Theorem~\ref{thm:second-degree} to $A=\one\oplus V$, whose fiber $\CC^5$ has a character, to identify the category and its fiber functor.
\end{proof}

\begin{proposition}\label{prop:double-central}
Suppose $A=\one\oplus V$ is a connected tensor-generating permutation algebra of degree $n\ge3$, with $V$ simple. Every $g\in\Inv(\C)$ such that $gV\simeq V$ is a central grouplike in the reconstructed Hopf algebra $H$. If $g\ne\one$, the quotient $\bar H=H/(g-1)$ still acts transitively, and its permutation representation has endomorphism space of dimension greater than two. Weak group-theoreticity for $\bar H$ implies it for $\C$.
\end{proposition}
\begin{proof}
Assume $g\ne\one$. Use $a=A_A$ in the marked Morita context. Since $aa^*=A$ and $\dim\End(a^*a)=\dim\End(aa^*)=2$, the other internal end is $a^*a=\one\oplus V'$ for a simple of dimension $n-1$. As $Va=aV'$, the multiplicity of $V'$ in $a^*ga$ is that of $ga$ in $Va$. The latter is one by free-module adjunction and $gA=g\oplus V$. Since $a^*ga$ has dimension $n$, the remaining summand is an invertible $t$. Reciprocity yields $at\simeq ga$. Thus $gAg^{-1}$ and $A$ are isomorphic as internal end algebras, since the invertible right action preserves internal ends. On the fiber this is an automorphism of the ordinary algebra $\CC^n$, hence a permutation matrix $P$. Taking $g$ also to denote its grouplike coefficient in $H$, conjugation of $U=(u_{ij})$ by $g$ is conjugation by $P$ or its inverse, according to the chosen direction of this isomorphism.

Choose a nonzero morphism $g\to V\otimes V\subset A\otimes A$. Write its fiber as $\sum T_{ab}e_a\otimes e_b$. Its row and column sums vanish. Its diagonal vanishes because multiplication gives a morphism $g\to A$. The corresponding map on $F(V)$ is invertible by rigidity and simplicity of $gV\simeq V$, using the nondegenerate counting pairing on $F(V)$. Equivariance reads $UTU^{\mathsf t}=Tg$, hence
\[
 T_{ab}u_{ia}u_{jb}=T_{ij}u_{ia}g u_{jb}.
\]
It follows that the coordinate span of the support of $T$ in $F(A\otimes A)$ is a subcomodule. On this span the product counting functional $\epsilon\otimes\epsilon$ is a nonzero equivariant map to the unit, so semisimplicity supplies a nonzero invariant vector. The invariants of $A\otimes A$ are spanned by the constant matrix and the diagonal matrix, by double transitivity and self-duality. An invariant vector supported off the diagonal is therefore nonzero on every off-diagonal pair. In particular $T_{ab}\ne0$ whenever $a\ne b$.

Restrict $U,T,T^{\mathsf t}$ to the zero-sum subspace $F(V)$. Using $U^{\mathsf t}U=1$ gives $gU=T^{-1}UT$. Applying the Hopf antipode to $UT=T gU$ and transposing gives $Ug^{-1}=T^{\mathsf t}U(T^{\mathsf t})^{-1}$. Thus $gUg^{-1}$ is conjugation of $U$ by $T^{-1}T^{\mathsf t}$. Schur's lemma and the preceding algebra isomorphism give $T^{\mathsf t}=cTP^{\pm1}$ on $F(V)$ for a nonzero scalar $c$. Both sides annihilate the constants, so the equality holds on all of $F(A)$. Its diagonal and the support description force $P$ to fix each point. Thus $g$ commutes with all $u_{ij}$ and is central in $H$.

The quotient $\bar H$ has dimension $D/|\langle g\rangle|$. By exactness its coinvariants in $H$ are the central Hopf subalgebra $\CC\langle g\rangle$. The $\bar H$-invariants of $A$ form an $H$-subcomodule with coefficients in this subalgebra, and $A$ has just one invertible constituent, the unit. Hence the quotient coaction is transitive. The image of $T$ is now an invariant matrix linearly independent of the constant and diagonal matrices. Finally, $\Rep(H)$ is faithfully graded by the character group of $\langle g\rangle$ via the scalar action of the central subgroup, with neutral component $\Rep(\bar H)$. Closure under extensions and Morita invariance give the WGT assertion.
\end{proof}

\begin{corollary}\label{cor:no-five-middle}
In Proposition~\ref{prop:degree-five-multiplicity}, the value $k=2$ does not occur.
\end{corollary}
\begin{proof}
In that case the stabilizer of $V$ contains an involution $g$. By Proposition~\ref{prop:double-central}, its quotient acts transitively on five points and its permutation representation has endomorphism space of dimension greater than two. Hence $\dim\bar H\le10$ by Proposition~\ref{prop:degree-five-orbitals}. This gives $D\le20$, and the equality calculation in Theorem~\ref{thm:double} gives $[V^2:V]=3$, a contradiction.
\end{proof}

\paragraph{The group-theoretical cases in degree five.}
For $Q\le P$ write $\C(P,Q)$ for the category of $Q$-biequivariant bundles on $P$ under convolution over $Q$. It is Morita equivalent to $\Rep(P)$ via $\Rep(Q)$. By the reversal of a marked pair $(\mathcal L,B)$ we mean its other corner $\Bimod_{\mathcal L}(B)$ with the algebra $B\otimes B$ induced from the free right $B$-module.

\begin{lemma}\label{lem:five-class}
Let $\mathcal L$ be a group-theoretical fusion category generated by a connected separable algebra $B$ of dimension five. Up to reversal, the pair is $(\Rep(P),C(P/Q))$ for a faithful transitive permutation group $P$ on five letters, with point stabilizer $Q$.
\end{lemma}
\begin{proof}
Realize the two module categories of the marked Morita context over $\Vec_\Gamma^\omega$. By the subgroup description of indecomposable module categories over a pointed category \cite[Sections~7.4 and~9.7]{EGNO}, they correspond to subgroups $L,M\le\Gamma$ carrying trivializations of the restrictions of $\omega$. In the category of bimodules between the two subgroup algebras the marked simple $a$ is supported on a double coset $LgM$. Its fibers have common dimension $t$, the degree of an irreducible projective representation of $I=L\cap gMg^{-1}$. Its underlying graded vector space therefore has dimension $t|L||M|/|I|$. Free-module adjunction or the relative tensor product over the subgroup algebra of $M$ gives
\[
 d_{aa^*}
 =\frac{(t|L||M|/|I|)^2}{|M||L|}
 =[L:I]\,[gMg^{-1}:I]\,t^2.
\]
Here the factor $|M|$ comes from the free middle translation action in the relative tensor product and $|L|$ normalizes dimensions in the $L$-bimodule corner. As $aa^*=B$ has prime dimension five, $t=1$ and the two subgroups are nested with index five after conjugating $M$. Transport the module category so that $g=1$. The support of $aa^*$, and hence of every tensor power, lies in the larger subgroup. Every $L$-double coset supports a simple in the first corner. Thus tensor generation forces the larger subgroup to be all of $\Gamma$.

The trivialization on $\Gamma$ removes the associator cocycle. The residual projective class on the smaller subgroup $Q$ is also trivial because the marking has a one-dimensional fiber. We are left with the two corners $\Rep(\Gamma)$ and $\C(\Gamma,Q)$. On the first side the internal end of the marked character of $Q$ is $C(\Gamma/Q)$ with pointwise multiplication. Tensoring by a character on $\Rep(Q)$ is a $\Rep(\Gamma)$-module autoequivalence and just transports the reversed marking. Both corners are generated by their respective internal ends: the marked object and its dual generate the full Morita context, since modules and bimodules over $B$ are summands of free ones. Thus $C(\Gamma/Q)$ tensor-generates $\Rep(\Gamma)$, which means the coset action is faithful.
\end{proof}

\begin{lemma}\label{lem:fiber}
Every fiber functor on $\C(P,L)$ comes from a pair $(M,\psi)$, where $M\le P$ satisfies $LM=P$, and $\psi\in H^2(M,\CC^\times)$ restricts to a nondegenerate class on $L\cap M$. Conjugate pairs give isomorphic fiber functors.
\end{lemma}
\begin{proof}
The category $\C(P,L)$ is the dual of $\Vec_P$ with respect to the module category $\M(L,1)$ of modules over the group algebra of $L$, see \cite[Section~9.7]{EGNO}. By \cite[Theorem~7.12.16]{EGNO} its indecomposable module categories are the categories of module functors from $\M(L,1)$ to an indecomposable module category of $\Vec_P$, and the latter are the categories $\M(M,\psi)$ of modules over twisted group algebras, the pair $(M,\psi)$ being taken up to conjugation \cite[Example~7.4.10]{EGNO}. A simple object of such a functor category is a simple bimodule supported on a double coset $LgM$, and those supported on $LgM$ correspond to the irreducible projective representations of $L\cap gMg^{-1}$ with the cocycle transported from $\psi$. So the rank is one precisely when $P=LM$ and the twisted group algebra of $L\cap M$ is simple, see \cite{Ostrik}.
\end{proof}

A nondegenerate class exists only on a group of square order, and among the groups of order four only on $C_2^2$, where it is unique. The enumerations of subgroups needed below, and in Remark~\ref{rem:scope}, are done by the program \ghfile{code/fiber_functors.py}{\texttt{fiber\_functors.py}}. The \ghfile{code/fiber_functors.log}{enumeration results} record the subgroup totals, transitive classes and admissible factorizations.

\begin{theorem}[Degree five]\label{thm:five-list}
For a connected tensor-generating permutation algebra of degree five in a group-theoretical category, the reconstructed coefficient Hopf algebra is the function Hopf algebra of one of the following eight pairwise nonisomorphic examples. Each occurs.
\begin{enumerate}
\item the classical groups $C_5$, $D_{10}$, $C_5\rtimes C_4$, $A_5$, $S_5$;
\item the twist $S_5^\sigma$ of $S_5$ along $\langle(12),(34)\rangle$, of order $120$;
\item the bicrossed products $K(A_5,A_4,C_5)$ and $K(S_5,S_4,C_5)$, of orders $60$ and $120$.
\end{enumerate}
In particular a non-classical one has order $60$ or $120$.
\end{theorem}
\begin{proof}
The faithful transitive subgroups of $S_5$, up to conjugacy, are $C_5$, $D_{10}$, $C_5\rtimes C_4$, $A_5$ and $S_5$ (also enumerated by \ghfile{code/fiber_functors.py}{\texttt{fiber\_functors.py}}). Apply Lemma~\ref{lem:five-class}. For the first three groups $P=C_5\rtimes Q$, reversal gives the same marked pair up to equivalence. Indeed $Q$-biequivariant bundles on $P$ are $Q$-equivariant $C_5$-graded vector spaces by restricting to $C_5$. Convolution is graded tensor product, so this category is $\Rep(\widehat C_5\rtimes Q)$. The reversed algebra is the regularly graded group algebra $\CC[C_5]$ with its $Q$-action, equivalently the functions on $\widehat C_5$ with their affine permutation action. The affine actions on $C_5$ and its dual are isomorphic after inverting the elements of the cyclic complement. We therefore have the five ordinary pairs and only two further orientations to consider.

For an ordinary pair the reconstructed quantum group $K$ is the twist of $P$ by a pair $(M,\psi)$ with $\psi$ nondegenerate on $M$, by Lemma~\ref{lem:fiber} with $L=P$, and the fiber of $A$ is the function algebra of the five points twisted by $\psi$. The orders of the subgroups of $S_5$ are $1,2,3,4,5,6,8,10,12,20,24,60,120$, so $M$ is trivial or a Klein group. The first three groups contain no Klein group, $A_5$ contains one conjugacy class, with orbits of sizes $4,1$, and $S_5$ contains this class and the class of $\langle(12),(34)\rangle$, with orbits of sizes $2,2,1$. On an orbit of size four the twisted function algebra is the twisted group algebra of $C_2^2$, namely $M_2(\CC)$, and the fiber of $A$ is not commutative. So either $M=1$ and $K=P$, or $K=S_5^\sigma$.

For a reversed pair Lemma~\ref{lem:fiber} gives a subgroup $M$ with $LM=P$, hence of order $5|L\cap M|$, with $L\cap M$ trivial or a Klein group. The group $A_5$ has no subgroup of order $20$, and the subgroups of order $20$ of $S_5$ meet $S_4$ in a cyclic group. So $M=C_5$, whose cohomology vanishes, and $\C(P,L)$ has at most one fiber functor.

Conversely $S_5^\sigma$ and the two bicrossed products act faithfully and transitively on five points by Section~\ref{sec:examples} and Proposition~\ref{prop:bicrossed}. They are non-classical. The two examples of order $120$ can be distinguished without numerical block calculations. Put $M=\langle(12),(34)\rangle$. In the double-coset description of the twisted function algebra, a simple has degree $[M:M\cap gMg^{-1}]\dim\pi$. Degree one requires $g\in N_{S_5}(M)$. The unique nontrivial class in $H^2(M,\CC^\times)$ is invariant under automorphisms, so each such double coset contributes four characters. Thus the twist has exactly $|N_{S_5}(M)|=8$ one-dimensional representations; this normalizer fixes the fifth point and preserves the unordered pair of transposition supports, so its order is $2^2\cdot2$. The bicrossed product has $|N_{S_5}(C_5)|=20$ by Proposition~\ref{prop:bicrossed}. The order-$60$ example belongs to the reversed case, since the ordinary $A_5$ pair has no nonclassical five-point twist. Hence all eight examples occur and are pairwise nonisomorphic.
\end{proof}

In the compact setting, the index-five subfactor classification \cite{Five} supplies the exhaustiveness of the marked pairs. The principal graphs of the transitive quantum subgroups of $S_5^+$ were determined in \cite[Section~7]{BanicaHom}, where the question of the twists of $A_5$ and $S_5$ was left for further investigation. Among the group-theoretical categories, Theorem~\ref{thm:five-list} identifies all the possibilities. $S_5^\sigma$ has the same pair $(\C,A)$ as $S_5$ with another fiber functor, and the two bicrossed products have categories $\C(A_5,A_4)$ and $\C(S_5,S_4)$. The classification for arbitrary connected degree-five permutation algebras therefore reduces to proving group-theoreticity for this degree.

\begin{remark}\label{rem:scope}
Lemma~\ref{lem:fiber} also applies to the $24$-dimensional example of \cite[Theorem~7.4]{BBN} quoted in Section~\ref{sec:permutation}. Its function algebra is the bicrossed product $C(C_4)\rtimes S_3$ dual to that of $K(S_4,S_3,C_4)=S_4^\tau$, and its representation category is $\C(S_4,C_4)$, which is the category $\E$ of $S_4^\tau$. A subgroup $M$ with $C_4M=S_4$ has order $6|C_4\cap M|$, and $C_4\cap M$ must be trivial, so $M=S_3$, whose cohomology vanishes. Thus $\C(S_4,C_4)$ has a unique fiber functor, and is the representation category of no finite quantum permutation group. By contrast $\C(S_4,S_3)\simeq\Rep(S_4)$ has three fiber functors, giving $S_4$ twice and $S_4^\tau$.
\end{remark}

\section{Joining the orbit categories}\label{sec:joins}

For each orbit $O$, let $\C_O=\langle C(O)\rangle\subset\C$. In the coefficient algebra $H$ of the fiber functor this subcategory corresponds to the Hopf subalgebra $H_O$ spanned by its matrix coefficients. Every simple of $\C$ is a summand of a tensor word in the orbit categories, since $A=\bigoplus_O C(O)$ tensor-generates $\C$. This generation is enough under either of two additional hypotheses.

\begin{proposition}\label{prop:joins}
Suppose the orbit categories are WGT. Then $\C$ is WGT if the algebras $H_O$ of distinct orbits commute elementwise in $H$, or if $\C$ admits a braiding. With GT in place of WGT the same assertions hold. In particular, either hypothesis gives GT when all orbit sizes are at most four.
\end{proposition}
\begin{proof}
In the first case, multiplication gives a surjective Hopf map $\bigotimes_O H_O\to H$. Corestriction gives a dominant tensor functor from $\boxtimes_O\C_O$ to $\C$. Indeed the matrix coefficients of all images span $H$, so every simple matrix coalgebra occurs. In the braided case choose an order of the orbits and take the ordered tensor product functor from the same Deligne product. Its tensorator braids each factor of the second word past those factors of the first word which follow it in the chosen order. Coherence follows from the hexagon identities, and reordering arbitrary words proves dominance. WGT is preserved under Deligne products and dominant images by \cite[Proposition~4.1]{ENO}. For GT, the product of pointed Morita partners is pointed, and the assertion about images is \cite[Proposition~9.7.9(ii)]{EGNO}. If $|O|\le4$, Proposition~\ref{prop:degree-four-gt} applies to the tensor generator $C(O)$ of $\C_O$.
\end{proof}

A restriction on dimensions survives even when neither hypothesis holds. For an indecomposable semisimple module category, its positive dimension vector is taken up to an overall scalar. Its ratios are independent of this choice.

\begin{proposition}\label{prop:powers}
If every orbit has at most three points, the ratios of the dimensions of any two simples in any indecomposable semisimple $\C$-module category belong to $2^{\mathbb Z}$. In particular, every simple of $\C$ has dimension a nonnegative integral power of two. If every orbit has at most two points, $\C$ is pointed.
\end{proposition}
\begin{proof}
Each orbit category is pointed or is $\Rep(S_3)$, since the algebraic permutation Hopf algebra is commutative for $k\le3$ \cite[Introduction]{BBN}. Restrict the module category to one of the orbit categories and decompose it into indecomposable summands. For a pointed category each component has a transitive permutation action on its simples, so their dimensions coincide. For $\Rep(S_3)$ every component has the form $\Rep_\psi(L)$ for $L\le S_3$ and a scalar $2$-cocycle $\psi$ \cite[Corollary~7.12.20]{EGNO}. The ordinary dimensions of the simple projective representations form a positive dimension vector, since the module action is restriction followed by tensor product. Those dimensions are one or two, as the twisted group algebra has dimension $|L|\le6$. The dimension vector restricted from the original module category is proportional to this one on each indecomposable component, by Perron--Frobenius uniqueness. Thus the ratio across any one component belongs to $2^{\mathbb Z}$. The union of the component graphs is connected, because the orbit categories generate $\C$ and the given module category is indecomposable. Multiplying ratios along paths gives the first assertion. Apply this to the regular module category, with the unit of dimension one. If all the orbits have at most two points, the generating categories are pointed, so every tensor word in their simple objects is invertible.
\end{proof}

\paragraph{The five-point partition $3+2$.}
Every intransitive partition of five with no singleton is $3+2$. The two-point image supplies an invertible object $t$ of order two. The transitive three-point image is $C_3$ or $S_3$. In the first case the entire category is pointed. In the second put $\mathcal S=\Rep(S_3)\subset\C$, write $s$ for its sign object and $V$ for its two-dimensional simple, and set $W=tVt$ and $s'=tst$. We suppress tensor product signs between objects. Besides $sV=Vs=V$, we have $V^2=\one\oplus s\oplus V$ and the conjugate identities for $W$.

\begin{theorem}\label{thm:five-test}
If $s'=s$, the category $\C$ is GT. If $s'\ne s$, the products $VW$ and $WV$ are dual simple objects of dimension four. If they are isomorphic, $\C$ is solvable and $\FPdim(\C)$ is $36$ or $72$. Thus a five-point case outside these conclusions has two distinct dual four-dimensional simples and all its simple dimensions are powers of two.
\end{theorem}
\begin{proof}
In the first case regard $t$ and $s$ as grouplikes in the coefficient algebra $H$. Isomorphism of one-dimensional comodules is equality of grouplikes. Hence $s$ commutes with $t$, and it already commutes with the function Hopf algebra $C(S_3)$. Together $t$ and $C(S_3)$ generate $H$, so $s$ is central. The central Hopf subalgebra $\CC\langle s\rangle\simeq C(C_2)$ gives a quotient $H/(s-1)$. The image of $C(S_3)$ factors through $C(A_3)$ since the restriction to the even permutations kills precisely the ideal generated by $s-1$ there. The quotient is therefore generated by two cocommutative Hopf subalgebras and is a finite group algebra. The resulting abelian Hopf extension and its dual give GT for $\Rep(H^*)$ by \cite[Theorem~1.3(i)]{Natale}. Here exactness is the usual finite-dimensional correspondence between a normal Hopf subalgebra and the quotient by its augmentation ideal.

If $s'\ne s$, then $W\not\simeq V$, since the nontrivial invertible summand in $WW^*$ is $s'$. Rigidity gives
\[
 \dim\End(VW)=\dim\Hom(V^*V,WW^*)
 =\dim\Hom(\one\oplus s\oplus V,\one\oplus s'\oplus W)=1 .
\]
Both factors are self-dual, so $(VW)^*=WV$. Suppose $VW\simeq WV$. In the Grothendieck ring, $[s]=[V]^2-[V]-[\one]$ and likewise for $s'$. The two fusion subrings corresponding to $\mathcal S$ and $\mathcal S'=t\mathcal S t$ therefore commute elementwise. Put $\mathcal J=\langle\mathcal S,\mathcal S'\rangle$ and write $R_{\mathcal B}=\sum_{Y\in\Irr(\mathcal B)}\FPdim(Y)[Y]$ for a regular class. Products can be reordered, so $R_{\mathcal S}R_{\mathcal S'}$ is supported on every simple of $\mathcal J$. It is a simultaneous eigenvector of left multiplication by the simple generators, with eigenvalues their dimensions. Uniqueness of the positive eigenvector for the sum of the generator matrices (their fusion graph is connected) gives a scalar multiple of $R_{\mathcal J}$. Its unit coefficient is one since $\mathcal S\cap\mathcal S'=\Vec$. Taking dimensions gives $\FPdim(\mathcal J)=6^2$. Conjugation by $t$ interchanges the generating subcategories of $\mathcal J$. Every simple of $\C$ therefore belongs to $\mathcal J$ or to $\mathcal J t$. If they have a simple in common, writing it as $Yt$ with $Y\in\mathcal J$ shows $t$ is a summand of $Y^*(Yt)$ in $\mathcal J$. Otherwise the two sets are disjoint and translation by $t$ preserves dimensions. This gives total dimension $36$ or $72$. Both are supported on the primes $2$ and $3$, so \cite[Theorem~1.6]{ENO} gives solvability. Proposition~\ref{prop:powers} supplies the last assertion.
\end{proof}

The fusion test can apply when the sign test fails. Take $H=C(S_3\times S_3)\rtimes\CC C_2$, with the involution $t$ interchanging the two coordinate algebras and $\Delta(t)=t\otimes t$. The first coordinate algebra and $t$ generate $H$ and supply the faithful $3+2$ action. Conjugation by $t$ sends its sign to the second sign, whereas $V$ and $W$ are the standard representations of the two different factors of $S_3\times S_3$ and their classes commute.

A connected orbit algebra gives a Morita equivalence $\C\sim\Bimod_\C(C(O))$. The remaining problem is to obtain a nilpotent Morita partner from the orbit algebras when they jointly tensor-generate and the hypotheses of Proposition~\ref{prop:joins} do not apply.

\begin{question}\label{q:threetwo}
Suppose $A$ has two connected summands with fibers $\CC^3$ and $\CC^2$. In the case $s'\ne s$ and $VW\not\simeq WV$ of Theorem~\ref{thm:five-test}, must $\C$ be weakly group-theoretical?
\end{question}

\section{Restriction to the symmetric group}\label{sec:hex}

Let $n\ge4$. Suppose there is a tensor functor
\[
 R:\C\longrightarrow\Rep(S_n)
\]
compatible with $F$ and carrying $A$ to the ordinary permutation algebra $C(\{1,\ldots,n\})$. It is dominant since the permutation representation tensor-generates $\Rep(S_n)$. We assume $R$ is not an equivalence. This condition is expressed by a surjective map $H\twoheadrightarrow C(S_n)$ on coefficients, whose composite with the universal algebraic permutation coaction is the usual action. We identify the fiber spaces by these tensor isomorphisms. In the historical compact setting these data arise from a finite intermediate $S_n\subsetneq K\subsetneq S_n^+$. Maximality is known there for $n\le5$; the possible existence of a finite intermediate for $n\ge6$ is discussed in \cite[Question~6.12]{Hex}.

The extra requirement on $R$ is substantial. For instance the two generating transpositions $s,t$ of $S_3$ give two copies of the two-point permutation algebra in $\Vec_{S_3}$. In coefficients, their blocks have diagonal entries $(1+a)/2$ and off-diagonal entries $(1-a)/2$ for $a=s,t$. They generate $\CC S_3$. In the compact example, adjoining the ordinary $S_4$ to this group dual gives all of $S_4^+$, by degree-four maximality \cite[Theorem~1.1]{BB}. Its representation category has infinitely many simple objects \cite[Theorem~4.1]{BanicaFusion}.

\subsection{What the first four tensor powers detect}

Let $\mathcal P_n$ denote the rigid semisimple tensor category of finite-dimensional comodules of the universal algebraic permutation Hopf algebra, with its generating permutation algebra. The universal property gives a concrete tensor functor $\mathcal P_n\to\C$. Write $I_{\mathcal L}(k)=\Hom_{\mathcal L}(\one,A^{\otimes k})$, using $A$ also for the corresponding generator in either outside category. Inside the same vector space,
\[
 I_{\mathcal P_n}(k)\subseteq I_{\C}(k)\subseteq I_{\Rep(S_n)}(k).
\]
The two outside spaces agree through $k=3$. At $k=4$ they have dimensions $14$ and $15$. For the first assertion and the free dimension use the fusion rules of the universal permutation category \cite[Theorem~4.1]{BanicaFusion}; the classical dimensions count equality patterns on tuples. If $I_\C(4)$ had dimension $15$, self-duality of $A$ would give the entire classical endomorphism algebra of $A^{\otimes2}$, including its flip. The flip intertwines the tensor square precisely when all coefficients of $A$ commute. Then $H$ would be a function algebra of a subgroup of $S_n$ containing $S_n$, contradicting the hypothesis on $R$. Thus $I_\C(k)=I_{\mathcal P_n}(k)$ for $k\le4$. In particular the simple summands in degrees at most two of $\mathcal P_n$ remain simple and inequivalent in $\C$, since the endomorphism algebra of the tensor square does not grow. With $d=n-1$ we obtain
\[
 A=\one\oplus V,\qquad V^2=\one\oplus V\oplus W,\qquad d_V=d,\quad d_W=d^2-d-1.
\]

\begin{proposition}\label{prop:hex-nobraiding}
Under the hypotheses on $R$, if $n\ge5$ then $\C$ admits no braiding.
\end{proposition}
\begin{proof}
Use the spherical structure on $\C$ induced by the usual double-dual isomorphism on vector spaces: the square of the antipode of $H$ is the identity. Its trace is the ordinary trace on fibers and its dimensions are $d_X$. A braiding would endow this spherical category with its associated ribbon twist \cite[Proposition~8.10.12]{EGNO}. The braided embedding $X\mapsto(X,c_{X,-})$ into $Z(\C)$ preserves the pivotal structure and hence the twist. The center is modular, so its twists have finite order \cite[Corollaries~8.18.2 and~8.20.14]{EGNO}. Write $\theta_X$ for the scalar on a simple $X$. On the summand $Y$ of the multiplicity-free square $V^2$, balancing gives $c_{V,V}^2=\theta_Y/\theta_V^2$, so the inverse crossing acts there by a scalar $\lambda_Y$ of absolute value one. Its ribbon trace is $\theta_V^{-1}d$ \cite[Exercise~8.10.15]{EGNO}. Thus
\[
 d=\left|\lambda_{\one}+d\lambda_V+(d^2-d-1)\lambda_W\right|
 \ge d^2-2d-2,
\]
an impossibility for $d\ge4$.
\end{proof}

\begin{corollary}\label{cor:simple-exotic}
If $n\ge5$ and $\C$ is simple, then $\C$ is not weakly group-theoretical. Its Drinfeld center is a nonpointed simple integral modular category of dimension $D^2$.
\end{corollary}
\begin{proof}
The object $V$ witnesses nonpointedness. A simple nonpointed WGT category is equivalent to the representation category of a finite nonabelian simple group \cite[Proposition~9.11]{ENO}. This would supply a symmetric braiding. Simplicity of the center now follows from \cite[Theorem~5.1]{LPR}. Its dimensions are integral since the forgetful functor preserves Frobenius--Perron dimensions, and its modularity and dimension are given by \cite[Corollary~8.20.14 and Theorem~7.16.6]{EGNO}. Dominance of the forgetful functor excludes a pointed center.
\end{proof}

\paragraph{Normal restriction.}
A normal tensor functor lifts, in every object, the maximal trivial subobject of its image. For a fiber-compatible restriction to $\Rep(L)$, this means that the $L$-fixed subspace comes from a subobject of $\C$.

\begin{proposition}\label{prop:hex-normal}
The restriction $R$ is not normal. For $n\ge5$, neither is its composite with restriction to $A_n$.
\end{proposition}
\begin{proof}
Write $R(V)$ for the standard representation. The unit and standard summands of its square lie in $\mathrm{Sym}^2 R(V)$, by the invariant symmetric bilinear form and projected pointwise multiplication. Their multiplicities are one by agreement through degree three. Thus $R(W)$ has symmetric and alternating parts of dimensions $a=(d+1)(d-2)/2$ and $b=d(d-1)/2$, respectively. Both are nonzero and $b=a+1$. The increase by one in $\dim\End(A^{\otimes2})$ gives $\End_{S_n}(R(W))=\CC e\oplus\CC(1-e)$, with $e$ the idempotent of rank $a$.

If this subalgebra of $F(W\otimes W^*)$ came from a subobject, it would be stable under the coefficient coaction. Write the image of $e$ as $e\otimes p+(1-e)\otimes q$, where $p,q$ are idempotents. The ordinary trace on $F(W\otimes W^*)$ is a morphism by the spherical structure above. Consequently $a(1-p)=bq$. Since two nonzero idempotents can be proportional only with scalar one, $p=1$ and $q=0$. This would make $e$ an endomorphism of the simple $W$. For $n\ge6$ the groups $A_n$ and $S_n$ have the same orbits on tuples of length at most four, because parity can be changed on two unused labels. Their endomorphism algebras on $R(W)$ therefore agree.

For $n=5$, the restriction to $A_5$ is $R(W)|_{A_5}=U_5\oplus U_3\oplus U'_3$, with pairwise inequivalent irreducibles of the indicated dimensions. If its fixed endomorphism algebra lifted, it would have fiber $\CC^3$. Its coaction is magic by \cite[Theorem~3.8]{Bichon} and preserves the matrix trace. With the rank-five idempotent first, its coefficients $(v_{ij})$ therefore satisfy
\[
 \sum_i v_{ij}=1,\qquad
 5v_{1j}+3v_{2j}+3v_{3j}=w_j1,\qquad (w_1,w_2,w_3)=(5,3,3).
\]
Subtracting three times the first identity gives $v_{1j}=\delta_{1j}$. The row and column sums then make the rank-five idempotent fixed, again contradicting simplicity of $W$.
\end{proof}

In coefficient language, a normal ordinary subgroup $L$ is contained in $S_n$ (all characters of $H$ permute the points), is normal in $S_n$, and has normal restriction. Thus for $n\ge5$ there is no nontrivial such subgroup. The same conclusion holds for a normal quotient coaction of $H$ with values in a group algebra $\CC\Gamma$. Indeed its fixed vectors in $A$ lift to a subobject by normality. From $A=\one\oplus V$ they are either all of $A$, in which case the quotient is trivial by tensor generation, or the scalars. In the latter case the induced grading on $\CC^n$ has scalar neutral component. A nonzero homogeneous element $x$ of degree $g$ is invertible: $x^{|g|}$ is a scalar, which is nonzero since $\CC^n$ is reduced. Homogeneous elements commute and their products are nonzero, so all degrees occurring in $A$ commute. They generate $\Gamma$, making the quotient classical. This contradicts the ordinary subgroup conclusion. In particular an abelian Hopf extension with coordinate algebra $H$ is excluded: its group algebra quotient is normal, and if that quotient is trivial then $H$ is commutative. A cocycle twist of a function algebra is likewise excluded, since its comodule category would admit a symmetric braiding.

\subsection{Higher tensor powers and dimension bounds}

Write $D=n!I$ with $I\in\mathbb Z$, by freeness of the finite-dimensional Hopf algebra $H^*$ over $\CC S_n$. Say that $\C$ agrees through degree $t$ if $I_{\C}(k)=I_{\mathcal P_n}(k)$ for $k\le t$.

\begin{proposition}\label{prop:hex-frob}
If $\C$ is weakly group-theoretical and agrees through degree $2b$,
then
\[
 \mathop{\rm lcm}_{1\le j\le b}
       \frac{d_j}{\gcd(d_j,n!)}\quad\text{divides }I,
\qquad d_0=1,\quad d_1=n-1,\quad d_{j+1}=(n-2)d_j-d_{j-1}\quad(j\ge1).
\]
\end{proposition}
\begin{proof}
For $\mathcal P_n$ the simple objects $r_j$ satisfy $A=\one\oplus r_1$ and
$r_1r_j=r_{j-1}+r_j+r_{j+1}$ for $j\ge1$ \cite[Thm.~4.1]{BanicaFusion}.
Their dimensions obey the recurrence displayed above and $r_j$ occurs in
$A^{\otimes j}$. Rigidity identifies $\End(A^{\otimes j})$ with the
fixed-vector space in degree $2j$. Equality of these spaces under restriction
implies that $r_j$ stays simple for $j\le b$. The strong Frobenius property
of weakly group-theoretical categories, applied to the regular module category,
gives that $D/d_j$ is an algebraic integer \cite[Thm.~1.5]{ENO}. Being rational,
it is an integer. Removing the common factors of $d_j$ and $n!$ gives the claim.
\end{proof}

The same argument locates the proper fusion subcategory whose existence follows under WGT from Corollary~\ref{cor:simple-exotic} for $n\ge5$. For $1\le j\le b$, the inclusion
$r_1\subset r_j\otimes r_j^*$ in the $SO(3)$ fusion rules survives restriction.
Since $\one\oplus r_1=A$ generates $\C$, a proper fusion subcategory
contains none of $r_1,\ldots,r_b$. These exhaust the nontrivial simples appearing
in $A^{\otimes k}$ for $k\le b$. Thus every nontrivial simple in such a
subcategory must first occur strictly beyond the powers detected by degree
$2b$.

The odd degrees give a further test, through the modules of the permutation algebra.

\begin{proposition}\label{prop:hex-mod}
If $\C$ is weakly group-theoretical and agrees through degree $2b+1$, then
\[
 n\,e_j^2\quad\text{divides }D^2\quad(1\le j\le b),
\qquad e_0=1,\quad e_1=n-2,\quad e_{j+1}=(n-2)e_j-e_{j-1}\quad(j\ge1).
\]
\end{proposition}
\begin{proof}
Work in $\M=\Mod_\C(A)$, which is indecomposable, and recall that $\Hom_A(Y\otimes A,x)=\Hom_\C(Y,x)$ for $Y$ in $\C$ and $x$ in $\M$. For the regular object $R_{\C}=\sum_Yd_YY$ this gives $R_{\C}\otimes A\simeq\bigoplus_x\dim F(x)\,x$, the sum being over the simple modules, and comparing dimensions gives $nD=\sum_x(\dim F(x))^2$. The vector $(\dim F(x))_x$ is a positive eigenvector for the action of every object of $\C$. Hence the dimensions in $\M$, normalized as in \cite[Definition~1.4]{ENO}, are $\dim F(x)/\sqrt n$.

For $i,j\le b$ the space $\Hom_A(r_i\otimes A,r_j\otimes A)=\Hom_\C(r_i,r_j\otimes A)$ is cut out of $I_\C(i+j+1)$ by projections existing in degree at most $2b$, so its dimension is the same as for $\mathcal P_n$, namely the multiplicity of $r_i$ in $r_j\oplus r_jr_1$. This is $2$ for $i=j\ge1$, it is $1$ for $|i-j|=1$ and for $i=j=0$, and $0$ otherwise. Thus $x_0=A$ is a simple module, and inductively $r_j\otimes A=x_{j-1}\oplus x_j$ with $x_j$ a new simple module: the module $r_j\otimes A$ is a sum of two distinct simple modules, it has exactly one of them in common with $r_{j-1}\otimes A=x_{j-2}\oplus x_{j-1}$, and none with $r_{j-2}\otimes A$. Taking dimensions gives $\dim F(x_j)=n\,e_j$ with $e_j=d_j-e_{j-1}$, and the recurrence for the $e_j$ follows from that of the $d_j$.

The strong Frobenius property \cite[Thm.~1.5]{ENO}, applied to the module category $\M$, gives that $D/(\sqrt n\,e_j)$ is an algebraic integer. Its square is rational, hence an integer.
\end{proof}

\begin{proposition}[Agreement of tensor invariants]\label{prop:hex-planar-agreement}
Under the hypotheses on $R$, the spaces $I_{\C}(k)$ and $I_{\mathcal P_n}(k)$ agree through degree five for $n\ge5$ and through degree seven for $n\ge6$.
\end{proposition}
\begin{proof}
Write $P(k)$ and $NC(k)$ for the spans of all partition tensors and of the noncrossing partition tensors in $(\CC^n)^{\otimes k}$. Then $NC(k)\subseteq I_{\C}(k)\subseteq P(k)$. The finite-set multiplication, comultiplication, unit and counting counit of Section~\ref{sec:permutation} give the noncrossing partition maps in $\C$. In particular, summing out a leg, merging adjacent legs and contracting consecutive legs of two tensors are morphisms in $\C$. Cyclic rotation uses the cup and cap of the counting pairing. Thus the contractions of \cite[Lemma~7.4]{Hex} act on our invariant tensors by the same complex multilinear maps, with each closed loop contributing $n$.

Agreement through degree four was proved above. At the first degree of disagreement, subtract the noncrossing terms from a partition expansion of an invariant tensor. The remaining crossing coefficients satisfy the equations in \cite[Sections~7--9]{Hex} because contractions to lower degrees land in $NC$. At degree five the linear system is invertible for $n\ge5$ by \cite[Proposition~7.5]{Hex}. At degree six, for $n\ge6$, the quadrics bound the space of crossing classes by one dimension. If it were a line, contractions back to degree six would preserve it, and the resulting cubic equations exclude such a line \cite[Corollary~8.6 and Proposition~8.7]{Hex}. At degree seven the quadrics span all quadratic forms on the candidate space for $n\ge7$. For $n=6$ they do so modulo the crossing part of the unique relation among the partition tensors. That part represents a noncrossing tensor, so its class also vanishes \cite[Propositions~9.2--9.4]{Hex}.
\end{proof}

\begin{proposition}[Degree eight on seven points]\label{prop:seven-eight}
Under the hypotheses on $R$, if $n=7$ then $\C$ agrees through degree eight.
Consequently
\[
 I\ge667,\qquad D\ge3{,}361{,}680.
\]
These inequalities do not require weak group-theoreticity.
\end{proposition}
\begin{proof}
We adapt the partition-contraction method of Claude and Teo
\cite[Theorem~9.9 and Proposition~9.12]{Hex}; their closing computation
starts at $n=8$. Proposition~\ref{prop:hex-planar-agreement} already gives
agreement through degree seven. Write $\Pi_8$ for the set of partitions of eight points. It has $4140$
elements, of which $1430$ are noncrossing. At $n=7$ the corresponding
tensors $\xi_\pi$ have the single relation
\[
 \sum_{\pi\in\Pi_8}\mu(0,\pi)\xi_\pi=0,
 \qquad
 \mu(0,\pi)=\prod_{B\in\pi}(-1)^{|B|-1}(|B|-1)!,
\]
the M\"obius expansion of the all-distinct indicator
\cite[Lemma~7.1]{Hex}. Let $r$ be its crossing part and let $\rho$ rotate
the eight legs. For the orbit $\mathcal O$ of
$\{\{1,3\},\{2,4\},\{5\},\{6\},\{7\},\{8\}\}$, put
$\ell(x)=\sum_{\pi\in\mathcal O}x_\pi$ on crossing coordinates.
The eight coordinates of $r$ in this orbit all equal one, so
$\ell(r)=8$. Thus $\ell(x)=0$ chooses a unique representative of every
crossing class modulo $\CC r$, compatibly with rotation. It removes
precisely one rotation-fixed direction. The exact half-turn theorem
\cite[Theorem~9.9]{Hex} applies by the same categorical contraction
argument as in Proposition~\ref{prop:hex-planar-agreement}, and gives
$(\rho^4-1)x=0$ for every such candidate.
Indeed, the theorem first gives $(\rho^4-1)x\in\CC r$; applying the
rotation-invariant functional $\ell$ and using $\ell(r)=8$ makes
this multiple zero.

We now describe the homogeneous system before choosing any modular
coordinates. Let $\Lambda=\mathbb Z_{(p)}$, with $p=1048433$, and use one
variable $x_\pi$ for each of the $2710$ crossing partitions. Impose
$\ell(x)=0$, $(\rho^4-1)x=0$, and the linear equations saying that every
leg-sum and adjacent merge has zero crossing part. Add the crossing coordinates of all ribbon contractions of two copies
of $x$ to at most seven legs, and of all two-ribbon contractions of
three copies through an eight-leg intermediate to at most seven legs,
together with all simultaneous cyclic translates of these equations. All coefficients are integers:
each removed loop contributes $7$. In a triple contraction, keep every
partition term in the intermediate eight-leg tensor, and project to the
crossing part only in the final output. Each final output has at most
seven legs, where the partition tensors are independent. These are
therefore necessary equations for every hypothetical new invariant.
Let $J$ be their homogeneous ideal and
\[
 \mathcal X=\operatorname{Proj}
       \bigl(\Lambda[x_\pi]/J\bigr)
       \subseteq\mathbb P^{2709}_\Lambda.
\]

The accompanying script \ghfile{code/degree8_n7.py}{\texttt{degree8\_n7.py}}, adapted from the
published \texttt{tyson.py} of \cite{Hex}, checks emptiness of the special fibre
using exact arithmetic modulo $p$. The \ghfile{code/degree8_n7.out}{original computation log},
a \ghfile{audit/round21/degree8_n7.out}{fresh full run}, and
\ghfile{code/README_degree8.txt}{provenance and reproduction notes}
accompany the script. Since $p\equiv1\pmod8$, the rotation splits over
$\mathbb F_p$. The normalized linear solution space has dimensions
$(13,10,12,10)$ in sectors $0,2,4,6$, respectively. Fourier projection
of a contraction equation is valid because all its cyclic translates
were included. The successive checks are
\[
 45\longrightarrow25\longrightarrow13\longrightarrow0.
\]
First, the quadrics multiplied by linear forms contain the cubes of
all $20$ coordinates in sectors $2$ and $6$. On the resulting
$25$-coordinate space, $80$ triple configurations, together with the
quadrics, contain the cubes of the $12$ sector-$4$ coordinates. On the
last $13$ coordinates, all $128$ triple configurations leave a
degree-three quotient of dimension $67$. The quartic Macaulay matrix,
formed from the quadrics times quadratic monomials and the cubic
relations times linear forms, has rank
$\binom{16}{4}=1820$, its full column count. These tests exclude every
nonzero common zero over $\overline{\mathbb F}_p$: the successive cube
memberships force the corresponding coordinates to vanish, and the
last full-rank test forces every quartic monomial to vanish. In
particular the geometric special fibre of $\mathcal X$ is empty.

We now lift emptiness of this projective zero locus: $\mathcal X$ is proper over
$\operatorname{Spec}\Lambda$, so its image is closed \cite[Tags 01WC and 01W0]{Stacks}. A nonempty generic
fibre would put the generic point in that image, and hence also the
closed point, contradicting the empty special fibre. Thus its generic
fibre, and its base change to $\CC$, are empty. This argument lifts
emptiness of the homogeneous system; it makes no claim that the
individual modular ideal memberships lift. Degree-eight agreement
follows.

Finally, agreement through degree eight preserves the distinct simple
objects $r_0,\ldots,r_4$ in the first four powers of $A$. Their dimensions
are
\[
 (d_0,d_1,d_2,d_3,d_4)=(1,6,29,139,666).
\]
Write $A^{\otimes k}=\bigoplus_{j=0}^k m_{kj}r_j$ for $k\le4$ and
$f_j=\dim\Hom_{S_7}(\one,R(r_j))$. Here $m_{kk}=1$ and
$m_{k0}=C_k$, the $k$th Catalan number. The numbers of $S_7$-orbits on
tuples of lengths $0,\ldots,4$ are $1,1,2,5,15$, whereas the Catalan
numbers are $1,1,2,5,14$. The equations
$\sum_jm_{kj}f_j=\dim I_{\Rep(S_7)}(k)$ give
$(f_0,f_1,f_2,f_3,f_4)=(1,0,0,0,1)$.
By Frobenius reciprocity, the unit induced along $R$ contains both
$\one$ and $r_4$. Its dimension is $I$, so
$I\ge1+666=667$ and $D=7!I\ge3{,}361{,}680$.
\end{proof}

Under WGT, Propositions~\ref{prop:hex-frob} and~\ref{prop:hex-mod} give the following divisors of $I=D/n!$. Proposition~\ref{prop:hex-planar-agreement} gives the required agreement for the degree-six and degree-seven columns, and Proposition~\ref{prop:seven-eight} gives it for the degree-eight entry at $n=7$. The degree-eight entry at $n=8$ remains conditional on agreement through that degree. The program \ghfile{code/divisibility.py}{\texttt{divisibility.py}} computes the divisors one prime at a time. Its \ghfile{code/divisibility.log}{recorded output} gives the arithmetic behind the table.
\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
 & & & & \multicolumn{3}{c}{divisor of $I$, through degree}\\
\cmidrule(l){5-7}
$n$ & $d_2$ & $d_3$ & $e_3$ & six & seven & eight\\
\midrule
6&19&71&$56=2^3\cdot7$&$1{,}349$&$9{,}443$&\\
7&29&139&$115=5\cdot23$&$4{,}031$&$92{,}713$&$3{,}430{,}381$\\
8&41&239&$204=2^2\cdot3\cdot17$&$9{,}799$&$166{,}583$&$33{,}150{,}017$\\
\bottomrule
\end{tabular}
\end{center}
Degree six uses $d_2,d_3$, and degree seven adds the prime factor of $e_3$ not dividing $n!$, namely $7$, $23$, $17$. For $n=6$, a WGT category satisfying the hypotheses on $R$ therefore has dimension divisible by $720\cdot9443=6{,}798{,}960$. At $n=7$, degree eight adds the factor $37$ from $d_4=666=2\cdot3^2\cdot37$, giving $3{,}430{,}381\mid I$ under WGT. At $n=8$, degree eight would add the factor $199$ from $d_4=1393=7\cdot199$. 
The latter degree-eight input is computational in \cite[Prop.~9.12 and Cor.~9.13]{Hex}; its modular ideal memberships alone do not lift automatically to characteristic zero. We retain the $n=8$ entry as a conditional divisibility statement. The order tests of \cite{Hex} are the lower bounds in Theorem~6.14 ($I\ge31$, and $I\ge32$ for $n\ge7$) and Proposition~6.15, the latter giving $I\ge1394$ at $n=8$
with this same additional input.

\subsection{Fusion subcategories and simplicity}\label{sec:simplicity}

Assume $n\ge5$. A fusion category is simple if its only full fusion subcategories are $\Vec$ and itself. The functor $R$ is dominant. In coefficient terms a fusion subcategory of $\C$ gives a Hopf subalgebra of $H$, whereas $R$ gives a quotient of $H$.

\begin{proposition}[Restriction obstruction]\label{prop:simple-restr}
If $\C$ is simple, every nonunit simple $X$ restricts projectively faithfully to $S_n$. In particular
\begin{equation}\label{eq:simple-degree}
 d_X\ \ge\ n-1+[R(X):\one]+[R(X):\mathrm{sgn}],
 \qquad \min_{X\in\Irr(\C),\,X\ne\one}d_X=n-1 .
\end{equation}
\end{proposition}
\begin{proof}
The category contains the noninvertible $V$. Any nontrivial invertible would generate a proper pointed subcategory. Thus $d_X>1$. Since $\one$ occurs once in $XX^*$, the latter has a nonunit constituent and tensor-generates by simplicity. An element acting as a scalar on $R(X)$ acts trivially on $R(XX^*)$ and all objects it generates, including the faithful permutation representation $R(A)$. Consequently the element is the identity. In particular $R(X)$ has a nonlinear constituent. Every nonlinear irreducible representation of $S_n$ has degree at least $n-1$ for $n\ge5$ \cite[Lemma~3.1(1)]{RasalaBound}. The object $V$ realizes the stated minimum.
\end{proof}

\begin{proposition}[The induced unit generates]\label{prop:coset-gen}
Suppose $n\ge5$. For every subgroup $L\le S_n$, take the left adjoint to the composite restriction $\C\to\Rep(L)$. Its value at $\one$ tensor-generates $\C$.
\end{proposition}
\begin{proof}
Set $J=H^*$ and $T=\CC L\subset J$. The induced unit identifies with $J\otimes_T\CC$. By \cite[Proposition~2.4.1 and Theorem~4.2.1]{Burciu}, its left kernel is the largest left normal coideal subalgebra of $J$ contained in $T$, and its tensor powers contain all simples of the quotient by that kernel. Every left coideal subalgebra of $\CC L$ is a subgroup algebra: slicing the coproduct of $\sum a_g g$ by coefficient functionals isolates each $g$ with $a_g\ne0$. The occurring grouplikes are closed under multiplication and form a finite group. Thus the left kernel is a normal Hopf subalgebra $\CC L_0$ of $J$ (the antipode exchanges left and right normality). The corresponding restriction to $L_0$ is normal: the normalized integral of a normal Hopf subalgebra is central and acts as projection onto invariant vectors. Proposition~\ref{prop:hex-normal} and the ensuing normal-subgroup obstruction give $L_0=1$. The tensor powers therefore exhaust $\C$.
\end{proof}

In particular $I=D/n!\ge n+1$. Indeed, writing $B$ for the unit induced from $S_n$, we have $d_B=I>1$ and $[B:\one]=1$. Adjunction gives $[R(B):\one]=\dim\End_{\C}(B)\ge2$. The restriction $R(B)$ is faithful since $B$ generates and $R(A)$ is faithful. It therefore also has a nonlinear constituent of degree at least $n-1$.

\paragraph{Fusion graphs and dimension bounds.}
If every nonunit vertex $X$ of the fusion graph of $V$ has a loop, then $\C$ is simple: $[VX:X]=[XX^*:V]$, and $V$ tensor-generates. Likewise a proper fusion subcategory $\mathcal B$ contains no pair of vertices joined by an edge. More generally, agreement through degree $2b$ gives
\begin{equation}\label{eq:proper-dimension}
 \left(\sum_{i=0}^{\lfloor b/2\rfloor} d_i^2\right)\FPdim(\mathcal B)\le D .
\end{equation}
Indeed, put $k=\lfloor b/2\rfloor$. For $i,j\le k$, the product $r_j^*r_i$ decomposes into $r_{|i-j|},\ldots,r_{i+j}$ by restriction of the fusion rules of $\mathcal P_n$. All these objects remain simple because $i+j\le b$. As observed after Proposition~\ref{prop:hex-frob}, every $r_l$ with $1\le l\le b$ tensor-generates $\C$. Hence for $X,Y\in\Irr(\mathcal B)$,
\[
 \dim\Hom(r_i X,r_jY)=\dim\Hom(r_j^*r_i,YX^*)=\delta_{ij}\delta_{XY}.
\]
The $r_iX$ for $0\le i\le k$ and $X\in\Irr(\mathcal B)$ are pairwise distinct simples, and their squared dimensions sum to the left-hand side. Degree four already gives the factor $1+(n-1)^2$.

\paragraph{A Tannakian subcategory.}
\begin{lemma}\label{lem:tannakian}
Let $\D\ne\Vec$ be a weakly group-theoretical fusion category with $\D_{\ad}=\D$. There is a fusion subcategory $\mathcal B\subseteq\D$ tensor equivalent to $\Rep(P)$ for some nontrivial finite group $P$.
\end{lemma}
\begin{proof}
By \cite[Proposition~4.2]{ENO}, after deleting the trivial steps from the sequence of centers there, $Z(\D)$ contains a Tannakian subcategory $\mathcal T=\Rep(G)$, with $G\ne1$. Let $\Phi:\mathcal T\to\D$ be the restriction of the forgetful functor. If all objects of $\mathcal T$ mapped to multiples of $\one$, \cite[Proposition~2.9(i)]{ENO} would give a faithful $G$-grading of $\D$. Since $\D_{\ad}=\D$, every faithful grading is trivial. Thus the direct summands of the images form a nontrivial fusion subcategory $\mathcal B$.

The half-braiding on a pair of image objects is natural in the second variable for all morphisms of $\D$. Symmetry on $\mathcal T$ makes it the inverse of the half-braiding in the opposite direction, so it is natural for arbitrary morphisms in the first variable as well. Restriction to direct summands now gives a symmetric braiding on $\mathcal B$ and makes $\Phi:\mathcal T\to\mathcal B$ a dominant symmetric tensor functor. If $X$ is a representation of degree $a$, the exterior power $\bigwedge^{a+1}\Phi(X)$ vanishes, since the antisymmetrizer is the image of that on $X^{\otimes(a+1)}$. Thus every simple of $\mathcal B$ has a vanishing exterior power. By the super-Tannakian description of symmetric fusion categories \cite[Section~9.9]{EGNO}, this forces every simple to be even: the exterior powers of a nonzero purely odd super vector space are its symmetric powers as ordinary vector spaces and never vanish. Hence $\mathcal B$ is Tannakian.
\end{proof}

\begin{proposition}\label{prop:tannakian}
Suppose $n\ge5$. If $\C$ is weakly group-theoretical, it has a nontrivial proper fusion subcategory tensor equivalent to $\Rep(P)$ for a finite group $P$, with
\[
 \bigl(1+(n-1)^2\bigr)|P|\le D .
\]
Its coefficient Hopf algebra for the restricted fiber functor is a cocycle deformation of $C(P)$.
\end{proposition}
\begin{proof}
The inclusion $V\subset VV^*$ and tensor generation by $V$ imply $\C_{\ad}=\C$. Apply Lemma~\ref{lem:tannakian}. The resulting subcategory is proper by Proposition~\ref{prop:hex-nobraiding}, and its dimension satisfies \eqref{eq:proper-dimension}. To see the assertion on its coefficients, a fiber functor on $\Rep(P)$ and the usual forgetful functor have the same dimensions on simples. Semisimplicity therefore gives a natural isomorphism of the underlying linear functors. Under this identification the tensor constraint of the given fiber functor is an invertible element of $\CC P\otimes\CC P$ satisfying the twist equation by coherence. Dualizing the corresponding Drinfeld twist gives the asserted cocycle deformation.
\end{proof}

The same argument yields a conclusion for any tensor-generating permutation algebra $A$ with $\dim\End(A)=2$, $A$ connected, and $n\ge3$. Indeed $A=\one\oplus V$ with $V$ simple and self-dual. The five partition tensors on three points belong to $\Hom(\one,A^{\otimes3})$ and are independent for $n\ge3$. Expanding $A^{\otimes3}$ gives $[V^2:V]\ge1$. Thus $\C_{\ad}=\C$, and under WGT it contains a nontrivial fusion subcategory tensor equivalent to $\Rep(P)$, which in this generality can equal $\C$. For instance, the natural action of $A_5$ on five points and the action of its cocycle deformation on four points \cite[Theorem~1.1 and Lemma~6.4]{BB} both have the simple fusion category $\Rep(A_5)$. Every nontrivial irreducible is faithful and tensor-generates.

\begin{question}\label{q:finite}
For $n\ge6$, can a fusion category with a tensor-generating permutation algebra admit a fiber-compatible dominant tensor functor $R:\C\to\Rep(S_n)$ carrying that algebra to the ordinary permutation algebra, with $R$ not an equivalence? If so, can $\C$ be simple?
\end{question}

Here the orbit has index $(n-1)!I$, and each point stabilizer in the invertibles of $\E$ is $S_{n-1}$. Its $(n-1)!$ invertibles occur in the internal algebra of the point, leaving total dimension $(n-1)!(I-1)$ for the other constituents. A simple category satisfying these conditions would answer the WGT question negatively by Corollary~\ref{cor:simple-exotic}.

\paragraph{Two converse questions.}
The \emph{objectwise converse}, asserting that every simple integral non-WGT
category arises from a finite strict intermediate, cannot hold nonvacuously.
Indeed, if such a category $\C$ arises, it admits no braiding, while
$Z(\C)$ is nonpointed, simple, integral and modular by
Corollary~\ref{cor:simple-exotic} and \cite[Theorem~5.1]{LPR}.
The center is also non-WGT: otherwise \cite[Proposition~9.11]{ENO} would
identify it with $\Rep(G)$ for a finite nonabelian simple group $G$,
whose braidings are symmetric, contradicting modularity
(see also \cite[Theorem~5.8]{LPR}).
Since $Z(\C)$ is braided, Proposition~\ref{prop:hex-nobraiding} prevents
it from arising as such an intermediate. Thus, if any simple integral
non-WGT category exists, either it already lies outside this construction
or its center does.

The \emph{existential converse} remains a separate open question: if simple
integral non-WGT categories exist, must at least one arise from a finite
strict intermediate? This asks for more than a non-braided example, a fiber
functor, or even a faithful quantum permutation action. For the \emph{same} action, the acting quantum group must contain the full
classical $S_n$ as a subgroup; categorically,
it must admit the fiber-compatible restriction $R$ of
Question~\ref{q:finite}, taking the generating algebra to the ordinary
$n$-point permutation algebra. In particular $n!\mid D$, independently
of WGT. The categorical formulation is algebraic: it reconstructs a
finite-dimensional cosemisimple quotient of the universal algebraic
permutation Hopf algebra, with a quotient onto $C(S_n)$ compatible with
the specified action. The compact formulation additionally requires a compatible Hopf
$C^*$-algebra structure with self-adjoint magic coefficients. This is a possible
route to constructing simple non-WGT categories; it is not a reduction
of the general WGT problem.

\section{What a counterexample would require}\label{sec:counterexample}
Suppose that $(\C,F,A)$ has least dimension among counterexamples. Its dimension is at least $120$ \cite{Dong}. Theorems~\ref{thm:fourfull}, \ref{thm:five} and~\ref{thm:seven}, together with Corollary~\ref{cor:gt3}, show that each orbit has index six or at least eight. An orbit of index six must generate a proper fusion subcategory of $\C$. On such an orbit $G=\Inv(\E)$ acts faithfully and every point has nontrivial stabilizer, by Theorem~\ref{thm:six-kernel} and Corollary~\ref{cor:six-free-global}. In particular a connected counterexample of degree $n$ must have $D\ge8n$.

There is also an obstruction independent of the size of the index. Every proper fusion subcategory of $\E$ is WGT, yet the internal ends of every jointly generating family of orbits must generate $\E=\E_{\ad}$ (Corollary~\ref{cor:minimal-permutation}). The four-point example following Proposition~\ref{prop:one-end} shows why dimension induction can stop at this equality.

A normal Hopf subalgebra need not be available even when both fiber-dual categories are nonpointed. Let $P=D_6\times D_{10}$ act on the disjoint union of the vertices of a triangle and a pentagon, each factor acting on its own polygon. Let $L=C_2\times C_2$ be generated by a reflection in each factor, and twist $\CC P$ by the nontrivial class on $\widehat L$. On $\widehat L$ the cocycle $((a,b),(c,d))\mapsto(-1)^{bc}$ is trivial on either coordinate axis. Within each polygon the occurring characters lie on a single axis, and products between the two function algebras vanish. Their twisted direct sum is therefore still a function algebra. Faithfulness of the permutation representation gives tensor generation before and after twisting. Galindo and Natale prove that the resulting Hopf algebra is simple and isomorphic to its dual up to opposite coproduct \cite[Theorem~4.5 and Section~4.2]{GN}. Both fiber-dual categories have higher-dimensional simple objects. Both have trivial universal grading, since a nontrivial universal grading would supply a nontrivial central function Hopf subalgebra. Nevertheless the tensor category of representations of the twist is equivalent to $\Rep(P)$ and hence is group-theoretical.

It remains to show that the permutation algebra forces a nilpotent Morita partner when this reduction yields the entire dual category, or to construct a category for which no such partner exists.

\end{document}